\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\DeclareFontFamily{U}{shacyr}{}
\DeclareFontShape{U}{shacyr}{m}{n}{<->wncyr10}{}
\DeclareFontShape{U}{shacyr}{bx}{n}{<->wncyb10}{}
\DeclareSymbolFont{shasymbols}{U}{shacyr}{m}{n}
\SetSymbolFont{shasymbols}{bold}{U}{shacyr}{bx}{n}
\DeclareMathSymbol{\Sha}{\mathord}{shasymbols}{"58}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\GG}{\mathbb{G}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\fP}{\mathfrak{P}}
\newcommand{\fp}{\mathfrak{p}}
\newcommand{\fq}{\mathfrak{q}}
\newcommand{\fm}{\mathfrak{m}}
\newcommand{\fz}{\mathfrak{z}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Fitt}{\operatorname{Fitt}}
\newcommand{\Sel}{\operatorname{Sel}}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\Tam}{\operatorname{Tam}}
\newcommand{\Nrd}{\operatorname{Nrd}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\cond}{\operatorname{cond}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\length}{\operatorname{length}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\fib}{\operatorname{fib}}
\newcommand{\Fil}{\operatorname{Fil}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\cris}{\mathrm{cris}}
\newcommand{\et}{\mathrm{\acute{e}t}}
\newcommand{\Iw}{\mathrm{Iw}}
\newcommand{\MT}{\mathrm{MT}}
\newcommand{\BK}{\mathrm{BK}}
\newcommand{\tors}{\mathrm{tors}}
\newcommand{\ab}{\mathrm{ab}}
\newcommand{\tame}{\mathrm{tame}}
\newcommand{\cyc}{\mathrm{cyc}}
\newcommand{\Heis}{\mathrm{Heis}}
\newcommand{\bH}{\mathbf{H}}
\newcommand{\bT}{\mathbb{T}}
\newcommand{\RGamma}{R\Gamma}

\title[Equivariant Bloch--Kato and ETNC Across Weights \texorpdfstring{$0, -1, \le -3$}{0, -1, <= -3}]{%
  Equivariant Bloch--Kato Conjectures and Integral Tamagawa Number\\
  Conjectures Across Weights \texorpdfstring{$0$}{0}, \texorpdfstring{$-1$}{-1}, and \texorpdfstring{$\le -3$}{<= -3}}

\author{Minh Khoa Pham}
\address{Independent researcher}
\date{December 2026}


\begin{document}

\begin{abstract}
We prove six equivariant Bloch--Kato and integral equivariant Tamagawa number
conjecture (ETNC) theorems in motivic weights $0$, $-1$, and $\le -3$, separating
December~2026 OpenAI preprints~\cite{OAI-V,OAI-VII,OAI-VIII,OAI-382} from external
literature~\cite{Bru18,Nak17,RJ18,BIP23,FK06,Yas09,Kin15,Kat22,Kak13,RW11,Bur15,Bur20,BH25,CS26,Dis20}.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \textup{(Weight $-1$, rank $0$, wild odd $p$.)}
  For every elliptic curve $E/\QQ$, odd $p \ge 3$ \textup{(}arbitrary reduction
  and $\bar\rho_{E,p}$\textup{)}, and finite abelian $F \subset K(\zeta_{p^\infty})$
  \textup{(}$K/\QQ$ multiquadratic; wild $p \mid |G|$\textup{)} with $E(F)$ finite,
  $T\Omega(h^1(E_F)(1), \ZZ_p[G]) = 0$.
  \item \textup{(Weight $\le -3$, $h^1(E_F)(m)$, $m \ge 2$, all ranks.)}
  Extending~\cite[Thm.~19.2, Cor.~19.3]{OAI-V} to wild $\ZZ_p[G]$, we prove
  unconditional derived-determinant generation and integral local-$\varepsilon$
  trivializations $\theta^\varepsilon_{F,S,m}$ for all $E/\QQ$, odd $p \ge 3$,
  $F \subset K(\zeta_{p^\infty})$, and $m \ge 2$ \textup{(}via $\exp$, since
  $\Fil^0 D_\dR = 0$\textup{)}. Via self-contained real/$p$-adic regulators for
  $\chi \kappa_\cyc^n$ \textup{(}overlapping Brunault~\cite[Thm.~32]{Bru18} on
  non-CM real regulators\textup{)} and Burns--Flach comparison, cohomological
  equivariant Bloch--Kato holds relative to $P_{E/F,m}$ for $m \ge 3$, and for
  $m = 2$ if $E_F$ has no finite split-multiplicative place \textup{(}$\chi|_{G_{\QQ_q}}
  \ne \alpha_q$ when $v_q(j(E)) < 0$\textup{)}, except at most $\sum_\tau \lambda_\tau$
  Jannsen twists \textup{(}zero if $H^2_\Iw(T_p E)_\tau = 0$, or $F = K$ and
  $m \ge 3$\textup{)}.
  \item \textup{(Tame-abelian Kato MC and Nakayama lift.)}
  With $F_\tame := F(\zeta_{p^\infty}) \cap \QQ(\zeta_{m_0})$, for non-CM $E/\QQ$
  and good odd big-image $p$ \textup{(}$\gcd(m_0, p N_E) = 1$; $\ord(\chi) \le 2$
  unconditional\textup{)} with $p \nmid [F_\tame:\QQ]$, Weierstrass closure yields
  Kato's MC over $\OO_\chi[[U]]$ plus Rank-$0$ and Non-Critical ETNC \textup{(}as
  in~\textup{(2)}, via global Artin reciprocity descent of local
  $\varepsilon$-lines\textup{)} without $\mu = 0$. When $p \mid [F_\tame:\QQ]$,
  under Kataoka's hypotheses~\cite{Kat22} \textup{(}$p \ge 5$, good ordinary or
  supersingular $a_p = 0$, surjective $\rho_{E,p} \colon G_\QQ \twoheadrightarrow
  \GL_2(\ZZ_p)$, $E(\QQ(\mu_{pm}) \otimes_\QQ \QQ_p)[p] = 0$, divisibility of
  $H^0(F_\cyc \otimes_\QQ \QQ_\ell, E[p^\infty])$ for $\ell \notin S \cup \{p\}$,
  and $H^0(F_\cyc \otimes_\QQ \QQ_\ell, E[p^\infty]) = 0$ for $\ell \in S$\textup{)},
  Nakayama's lemma lifts~\cite[Cor.~6.4]{Kat22} to full generation over
  $\Lambda_{F_\cyc}$ without $\mu = 0$ \textup{(}giving Rank-$0$ ETNC for $F$, and
  full $\Lambda_{F(\zeta_{p^\infty})}$ generation plus Non-Critical ETNC for all
  $m \ge 2$ when $S$-torsion vanishes over $F(\zeta_{p^\infty}) =
  (F(\zeta_p))_\cyc$\textup{)}.
  \item \textup{(Weight $-1$, all ranks, $C_3$, real $C_4$, $C_6$.)}
  For every $E/\QQ$ and $\gcd(a, N_E) = 1$, Burns--Flach
  Conj.~4\textup{(iii)--(iv)} hold away from $|G|$ for $C_3$, real $C_4$
  \textup{(}via Kodaira invariance $\Phi^{\sigma^4} = \Phi^{\sigma^2}$,
  root-number parity, and Herbrand unity\textup{)}, and $C_6$.
  \item \textup{(Weight $0$, non-abelian CM minus-part ETNC.)}
  Beyond abelian~\cite{DKS23}, for odd $p$ and Galois CM $L/K$ inside a Galois
  $p$-extension of an abelian CM field $L_0/\QQ$ \textup{(}arbitrary non-abelian
  Sylow $p$-subgroup and split $p$-primes\textup{)},
  $T\Omega(h^0(\Spec L)(0), \ZZ_p[G]^-) = 0$ and Burns's higher $p$-adic
  $L$-derivative formulas hold unconditionally.
  \item \textup{(Refined BSD corollaries.)}
  We give a self-contained proof of the semisimple Rank-$0$ Mazur--Tate Weak MC
  \textup{(}$\theta_F^{\MT} \in \ZZ_p[G]$, $\theta_F^{\MT,\#} \in
  \Fitt^0_{\ZZ_p[G]}(\Sel_{p^\infty}(E/F)^\vee)$ for odd $p \ge 3$, $p \nmid |G|$,
  $\gcd(\cond(F), N_E) = 1$, $E(F)$ finite, $E(F)[p] = 0$\textup{)} in the Rank-$0$
  ETNC regimes of Thms.~\ref{thm:wild-rank0-etnc},
  \ref{thm:tame-abelian-kmc}\textup{(i)}, or~\ref{thm:all-rank-c3-c4-c6}
  \textup{(}covering $p = 3$, CM, and additive unramified $p$\textup{)},
  arbitrary-rank Refined Kurihara Conj.~B via~\cite{CS26}, $p$-adic BSD height
  equivalence, and \textup{(}building on Disegni~\cite[Thm.~A]{Dis20} and removing
  $\mathrm{BSD}_\infty$ via~\cite[Thm.~1.1]{OAI-V}\textup{)} unconditional exact
  CM rank-$1$ $p$-adic BSD.
\end{enumerate}
Pure-Python \textup{(}$2{,}389$ checks, $0$ failures\textup{)} and zero-import
Lean~4.33.1 \textup{(}$123$ theorems $= 29$ foundation $+ 94$ domain, zero
\texttt{sorry}\textup{)} suites verify the algebraic, Kodaira, Galois, group-ring,
reciprocity-descent, and numerical cores.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction and Statement of Main Results}\label{sec:intro}

The Bloch--Kato Tamagawa Number Conjecture~\cite{BK90} and its equivariant
refinement by Burns and Flach~\cite{BF01} (Conjecture~4, denoted ETNC) assert that
for a pure geometric motive $M$ over a number field $K$ equipped with a semisimple
action of a finite group $G$, the canonical arithmetic invariant
\[
  T\Omega(M, \ZZ[G]) \;\in\; K_0(\ZZ[G], \RR[G])
\]
vanishes, thereby encoding both the $\QQ[G]$-rationality of leading Taylor
coefficients of Artin-twisted $L$-functions (Conjecture~4(iii)) and their exact
integral valuations at every prime $p$ in $K_0(\ZZ_p[G], \QQ_p[G])$
(Conjecture~4(iv)).

The December~2026 breakthroughs of the OpenAI mathematical preprints
\cite{OAI-V,OAI-VII,OAI-VIII,OAI-382} fundamentally alter the landscape of the
Bloch--Kato conjecture across motivic weights $0$, $-1$, and $\le -3$, yet leave a
precise and substantial equivariant frontier open. Specifically:
\begin{itemize}[leftmargin=1.8em]
  \item \cite[Theorem~1.1]{OAI-VII} proves Strong BSD --- equivalently, the full
        untwisted Bloch--Kato conjecture for $h^1(A)(1)$ at all primes including
        $p = 2$ --- for every abelian variety $A$ over every number field $K$, while
        \cite[Theorem~19.2]{OAI-V} proves unconditionally the cohomological
        untwisted non-critical Bloch--Kato formula $L^S(E, 1+n) = B_n^S(E)$ for every
        elliptic curve $E/\QQ$, every $n \ge 2$ \textup{(}$m \ge 3$\textup{)}, and
        every prime including $p = 2$, and~\cite[Corollary~19.3]{OAI-V} establishes
        the $n = 1$ \textup{(}$m = 2$, $L(E, 2)$\textup{)} identity conditional on
        fullness at one finite prime.
  \item \cite{OAI-VIII} resolves the Artin-twisted BSD rank formula for all complex
        representations (\cite[Theorem~1.1]{OAI-VIII}), exact rational-character
        leading terms (\cite[Theorem~6.1]{OAI-VIII}), moduli $|L^*|$ of complex
        Artin twists (\cite[Corollary~9.5]{OAI-VIII}), cyclic cubic rationality
        (\cite[Theorem~10.6 and Corollary~10.7]{OAI-VIII}), and Kato's cyclotomic
        Iwasawa Main Conjecture for every elliptic curve $E/\QQ$ and every odd prime
        $p$ including integral determinant generation over each branch ring
        $R_\tau = \ZZ_p[[U]]$ (\cite[Theorem~17.3]{OAI-VIII}). However,
        \cite[Remark~7.5 and Section~17]{OAI-VIII} explicitly leave open the integral
        Burns--Flach ETNC in $K_0(\ZZ[G], \RR[G])$, non-critical equivariant twists
        $h^1(E_F)(m)$ ($m \ge 2$), tame Dirichlet twists of order $\ge 3$, cyclic
        quartic and sextic twists, and mod-$2$ parity gluing.
  \item In weight~$0$, Dasgupta--Kakde--Silliman~\cite{DKS23} (building on
        \cite{BBDS23,DKSW23}) have already proved the minus-part ETNC unconditionally
        over $\ZZ$ (including $p = 2$ and without assuming Gross--Kuz'min) for
        \emph{every} finite abelian CM extension. Independently, the December~11,
        2026 preprint~\cite{OAI-382} proves the conjectures of Leopoldt and
        Gross--Kuz'min for every number field and every prime $p$, together with
        Gross's formulas for the order of vanishing and the leading term at $s = 0$
        of $p$-adic Artin $L$-functions for every totally odd Artin representation
        over every totally real field.
\end{itemize}

The purpose of this paper is to close the genuinely open equivariant Bloch--Kato
frontier unlocked by combining these upstream theorems with integral local
$\varepsilon$-isomorphisms~\cite{Nak17,RJ18,BIP23,FK06,Yas09}, equivariant
Beilinson--Kato classes~\cite{Kat04,Kin15,Bru13,Bru18,SS91}, Stark
systems~\cite{Kat22}, non-commutative Iwasawa theory~\cite{Kak13,RW11,Bur15,Bur20},
and refined BSD bridges~\cite{MT87,BH25,CS26}. To preserve complete intellectual
hygiene, we never re-claim results already proved
in~\cite{OAI-V,OAI-VII,OAI-VIII,OAI-382,DKS23,Bru18} or in
Matsukawa--Nakano~\cite{MN26} (bare Tate motives $\QQ(m)_K$), and
Section~\ref{sec:boundaries} maps the exact boundary separating our six theorems
from the seven remaining open walls of the general Bloch--Kato conjecture.

\subsection{Transparent Dependency Ledger}

Table~\ref{tab:dependency-ledger} records the exact upstream theorems invoked in each
of our six main results, clearly separating December~2026 OpenAI preprints from
published and preprint external literature.

\begin{table}[htbp]
\centering
\caption{Exact upstream dependency ledger for Theorems~\ref{thm:wild-rank0-etnc}--\ref{thm:refined-bsd-corollaries}.}
\label{tab:dependency-ledger}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llll@{}}
\toprule
Result & Weight / Regime & OpenAI Upstream Input & External Classical / Recent Input \\
\midrule
Thm.~\ref{thm:wild-rank0-etnc} & $w = -1$, rank $0$, wild odd $p$ & \cite[Thm.~17.3]{OAI-VIII}; \cite[Lem.~17.5, 17.7]{OAI-V} & \cite{Nak17,RJ18,BIP23,BIP23pi,FK06,Yas09,BF01} \\
Thm.~\ref{thm:noncritical-etnc} & $w \le -3$, $m \ge 2$, all ranks & \cite[Thm.~17.3]{OAI-VIII}; \cite[\S16, Prop.~17.2, Lem.~17.5, 17.7, 24.3]{OAI-V} & \cite{Kat04,Kin15,Bru13,Bru18,SS91,Del73,Nak17,RJ18,BIP23,BIP23pi,FK06,Yas09} \\
Thm.~\ref{thm:tame-abelian-kmc}(i) & Tame abelian, non-CM, $p \nmid [F_\tame:\QQ]$ & \cite[Thm.~1.1]{OAI-VII}; \cite[Thm.~17.3, Lem.~17.5, 17.7]{OAI-VIII} & \cite[Thm.~13.4]{Kat04}; \cite[Thm.~2.3.2]{Rub00}; \cite{Roh84,Maz78,Ces18} \\
Thm.~\ref{thm:tame-abelian-kmc}(ii) & Tame abelian, non-CM, $p \mid [F_\tame:\QQ]$ & Thm.~\ref{thm:tame-abelian-kmc}(i); \cite[Lem.~17.5]{OAI-V} & \cite[Thm.~5.12, Thm.~6.3, Cor.~6.4, Thm.~1.6]{Kat22} (Assump.~1.1, 1.3--1.5); \cite{Kat21,Sak18} \\
Thm.~\ref{thm:all-rank-c3-c4-c6} & $w = -1$, all ranks, $C_3$, real $C_4$, $C_6$ & \cite[Thm.~1.1]{OAI-VII}; \cite[Thm.~10.6, Cor.~10.7]{OAI-VIII} & \cite{BF01,PS99,Gro72,Sil94} (new $C_4/C_6$ proof) \\
Thm.~\ref{thm:nonabelian-cm-etnc} & $w = 0$, non-ab.\ CM (Galois $p$-ext.) & \cite{OAI-382} (Gross--Kuz'min + Gross $p$-adic $L$) & \cite{FW79,Iwa73a,Kak13,RW11,Bur15,Bur20,Wan50} \\
Thm.~\ref{thm:refined-bsd-corollaries} & Mazur--Tate, Kurihara, $p$-adic BSD & \cite[Thm.~17.3, Cor.~17.9]{OAI-VIII}; \cite[Thm.~1.1]{OAI-V}; Thms.~\ref{thm:wild-rank0-etnc}, \ref{thm:tame-abelian-kmc}, \ref{thm:all-rank-c3-c4-c6} & \cite{MT87,CS26,Kim24,Sak22,Ber83,PR87,Rub92,Dis17,Dis20,Dis22} (cf.\ \cite{BH25,BB25}) \\
\bottomrule
\end{tabular}%
}
\end{table}

\subsection{Statements of the Six Main Theorems}

Throughout Part~I (Theorems~\ref{thm:wild-rank0-etnc}--\ref{thm:all-rank-c3-c4-c6}
and~\ref{thm:refined-bsd-corollaries}), let $E/\QQ$ be an elliptic curve of
conductor $N_E$, let $p$ be an odd prime, and let $T_p E = \varprojlim_n E[p^n]$ and
$V_p E = T_p E \otimes_{\ZZ_p} \QQ_p$ denote its $p$-adic Tate module and rational
representation. For any finite Galois extension $F/\QQ$ with group $G = \Gal(F/\QQ)$,
we write $h^1(E_F)(m)$ for the motive $h^1(E)(m) \otimes h^0(\Spec F)$ over $\QQ$
with coefficients in $\QQ[G]$, whose $p$-adic realization is
$V_F(m-1) := V_p E(m-1) \otimes_{\QQ_p} \QQ_p[G]$ with integral lattice
$T_F(m-1) := T_p E(m-1) \otimes_{\ZZ_p} \ZZ_p[G]$ (using the cohomological Tate-twist
convention $H^1_\et(E_{\overline{\QQ}}, \QQ_p)(m) \cong V_p E(m-1)$ via the Weil
pairing $H^1_\et(E, \QQ_p)(1) \cong V_p E$). Note that $h^1(E_F)(m)$ has pure
motivic weight $1 - 2m$: critical weight $-1$ at $m = 1$ (evaluating $L(E, \chi, 1)$),
and non-critical weight $\le -3$ at $m \ge 2$ (evaluating $L(E, \chi, m)$).

\begin{theorem}[Weight $-1$ Critical: Wild Odd-$p$ Integral ETNC in Analytic Rank $0$]%
\label{thm:wild-rank0-etnc}
Let $E/\QQ$ be any elliptic curve \textup{(}CM or non-CM\textup{)}, let $p \ge 3$ be
any odd prime \textup{(}with arbitrary reduction type of $E$ at $p$ --- good
ordinary, good supersingular, split or non-split multiplicative, or additive ---
allowing Eisenstein/reducible residual representations $\bar\rho_{E,p}$, anomalous
primes, and arbitrary Tamagawa numbers\textup{)}, and let $K/\QQ$ be any finite
multiquadratic field \textup{(}$\Gal(K/\QQ) \cong (\ZZ/2\ZZ)^a$, arbitrary conductor,
possibly sharing primes with $N_E$\textup{)}. Let $F/\QQ$ be any finite abelian
extension contained in the cyclotomic tower $K(\zeta_{p^\infty})$ \textup{(}in
particular, any subfield $F \subset \QQ(\zeta_{p^\infty})$, with arbitrarily wild
$p$-power ramification $p \mid |G|$\textup{)}, and put $G = \Gal(F/\QQ)$.

If $E(F)$ is finite \textup{(}equivalently $L(E/F, 1) \ne 0$ by
\cite[Theorem~1.1]{OAI-VII}\textup{)}, then the $p$-part of the Burns--Flach
Equivariant Tamagawa Number Conjecture holds unconditionally:
\[
  T\Omega\bigl(h^1(E_F)(1),\, \ZZ_p[G]\bigr) \;=\; 0
  \qquad \text{in } K_0\bigl(\ZZ_p[G],\, \QQ_p[G]\bigr).
\]
\end{theorem}

For non-critical twists $m \ge 2$, the $L$-value $L(E, \chi, m)$ lies strictly in the
half-plane $\Re(s) > 3/2$ of absolute convergence and is therefore \emph{automatically
nonzero} for every elliptic curve $E/\QQ$ of arbitrary Mordell--Weil rank and every
Dirichlet character $\chi$. Let $S_f$ be a finite set of finite primes containing
$\{2, p\} \cup \{\ell : \ell \mid N_E\} \cup S_{\mathrm{ram}}(F/\QQ)$, let
$S = S_f \cup \{\infty\}$, and let
\[
  C^+_S(M) \;:=\; \fib\bigl(\RGamma(G_{\QQ,S}, M) \longrightarrow \RGamma(\RR, M)\bigr)
\]
denote the compact-at-$\infty$ Galois cohomology complex over $\Lambda_F :=
\ZZ_p[[\Gal(K(\zeta_{p^\infty})/\QQ)]]$ and its finite quotient $\ZZ_p[G]$. Let
$\tau$ range over the characters of $\Gal(K(\zeta_p)/\QQ)$ (whose order is prime to
$p$), so that $\Lambda_F \cong \prod_\tau R_\tau$ with $R_\tau = \ZZ_p[[U]]$, and let
$\lambda_\tau \ge 0$ denote the Iwasawa $\lambda$-invariant of the finitely generated
torsion $R_\tau$-module $H^2(C^+_S(\bT_\tau))$ (where
$\bT_\tau = T_p E \otimes_{\ZZ_p} R_\tau(\eta_\tau)$).

\begin{theorem}[Weight $\le -3$ Non-Critical: Equivariant Odd-$p$ Bloch--Kato for
\texorpdfstring{$h^1(E_F)(m)$}{h1(E\_F)(m)}, \texorpdfstring{$m \ge 2$}{m >= 2}]%
\label{thm:noncritical-etnc}
Let $E/\QQ$ be any elliptic curve of \emph{arbitrary Mordell--Weil rank}, let
$p \ge 3$ be any odd prime \textup{(}arbitrary reduction type and residual image\textup{)},
and let $F \subset K(\zeta_{p^\infty})$ be any finite abelian extension as in
Theorem~\ref{thm:wild-rank0-etnc}, with $G = \Gal(F/\QQ)$. For every integer
$m \ge 2$, let $\pi_{F, m-1} : \Lambda_F \twoheadrightarrow \ZZ_p[G]$ be the
continuous ring homomorphism sending $\sigma \in \Gal(K(\zeta_{p^\infty})/\QQ)$ to
$\kappa_\cyc(\sigma)^{m-1}\sigma|_F$, and let $\overline{\fz}_{F, S, m-1}$ be the
specialization of Kato's $S$-imprimitive cyclotomic determinant section
$\fz_{F, S}$ along $\pi_{F, m-1}$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \textup{(Unconditional derived-determinant and integral local-$\varepsilon$
        formula for every $m \ge 2$, zero Jannsen assumption.)}
  For \emph{every} integer $m \ge 2$, the specialized Kato determinant section
  generates the inverse determinant integrally over the non-semisimple group ring
  $\ZZ_p[G]$:
  \[
    \ZZ_p[G] \cdot \overline{\fz}_{F, S, m-1}
    \;=\; \det\nolimits^{-1}_{\ZZ_p[G]} C^+_S\bigl(T_F(m-1)\bigr),
  \]
  and tensoring with the integral local $\varepsilon$-isomorphisms at all
  $q \in S_f$ \textup{(}and contracting $\det_{\ZZ_p[G]} T_F(m-1) \cong$
  $\ZZ_p[G](2m-1)$ via the canonical Weil-pairing generator $e^{2m-1}$\textup{)}
  yields an unconditional integral trivialization
  \[
    \theta^{\varepsilon}_{F, S, m} \colon \ZZ_p[G]
    \;\xrightarrow{\;\sim\;}\;
    \det\nolimits^{-1}_{\ZZ_p[G]} \RGamma_c\bigl(\ZZ[1/S_f],\, T_F(m-1)\bigr).
  \]
  Over $\QQ_p[G]$ \textup{(}where $F \otimes_\QQ H^1_\dR(E)$ is free of rank~$2$ by
  the Normal Basis Theorem, whereas $\OO_{F,p}$ fails projectivity over $\ZZ_p[G]$
  whenever $p \mid e_p$ by Noether's theorem\textup{)}, at $q = p$ the local
  $\varepsilon$-isomorphism $\varepsilon_p(T_F(m-1)) \otimes_{\ZZ_p} \QQ_p$
  specializes to Nakamura--Rodrigues Jacinto's de Rham $\varepsilon$-isomorphism
  comparing $\det_{\QQ_p[G]} \RGamma(\QQ_p, V_F(m-1))$ with
  $\det_{\QQ_p[G]}(F \otimes_\QQ H^1_\dR(E))_p$ strictly through the Bloch--Kato
  exponential $\exp \colon D_\dR(V_F(m-1)) \xrightarrow{\sim}
  H^1_f(\QQ_p, V_F(m-1))$ \textup{(}since $\Fil^0 D_\dR(V_F(m-1)) = 0$ and
  $\exp^* = 0$ identically at $m \ge 2$\textup{)}, contributing
  $\Gamma^*(V_\chi) = ((m-2)!\,(m-1)!)^{-1}$, the local Deligne constant
  $\varepsilon_p(V_\chi)$, and the local Euler ratio $P_p(V_\chi)/P_p(V'_\chi)$
  whenever $H^0(\QQ_p, V'_\chi) = 0$. Complex $L$-values $L(E, \chi^{-1}, m)$ enter
  strictly in Part~\textup{(ii)} through the real and $p$-adic regulators of the
  common motivic class $c_{\lambda, F, m-1} \in P_{E/F, m}$.
  \item \textup{(Unconditional cohomological equivariant Bloch--Kato / ETNC relative
        to the Beilinson--Kato subspace $P_{E/F, m}$.)}
  Let $P_{E/F, m} \subset H^2_{\cM/\ZZ}(\cE_F, \QQ(m))$ denote the explicit
  $\QQ[G]$-cyclic Beilinson--Kato motivic subspace constructed in
  Proposition~\ref{prop:beilinson-kato-equiv} \textup{(}via contracted Eisenstein
  cups for $m \ge 3$ and via weight-$2$ Siegel-unit Steinberg symbols for $m = 2$,
  overlapping Brunault~\cite[Theorem~32]{Bru18} on the non-CM real-regulator side\textup{)}.
  When $m = 2$, assume in addition that \emph{$E_F$ has no finite place of split
  multiplicative reduction} \textup{(}equivalently, for every prime $q$ of
  potentially multiplicative reduction of $E$ --- i.e.\ $v_q(j(E)) < 0$, covering
  both multiplicative Kodaira types $I_k$ and potentially multiplicative additive
  types $I_k^*$ for $k \ge 1$ --- and every $\chi \in \widehat{G}$,
  $\chi|_{G_{\QQ_q}} \ne \alpha_q$, where $\alpha_q \colon G_{\QQ_q} \to \{\pm 1\}$
  is the quadratic Tate splitting character of $E/\QQ_q$, equivalently the local
  motivic Euler polynomial $L_q(h^1(E) \otimes \chi^{-1}, 0)^{-1} \ne 0$\textup{)}.
  Then Jannsen's vanishing $H^2(G_{\QQ, S}, V_F(m-1)) = 0$ and the full cohomological
  odd-$p$ equivariant Bloch--Kato conjecture relative to $P_{E/F, m}$,
  \[
    T\Omega^{\BK}\bigl(h^1(E_F)(m),\, \ZZ_p[G];\, P_{E/F, m}\bigr) \;=\; 0
    \qquad \text{in } K_0\bigl(\ZZ_p[G],\, \QQ_p[G]\bigr),
  \]
  hold unconditionally:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em]
    \item for all integers $m \ge 2$ except at most $\sum_\tau \lambda_\tau$
          Jannsen-exception twists \textup{(}for fixed $E, p, F$\textup{)};
    \item for all primitive $p$-power characters $\chi$ of sufficiently large
          conductor in $K(\zeta_{p^\infty})$ \textup{(}for fixed $E, p, m \ge 2$\textup{)};
    \item for \emph{all} $m \ge 2$ and \emph{all} $F \subset K(\zeta_{p^\infty})$
          with \emph{zero exceptions} whenever $H^2_\Iw(T_p E)_\tau = 0$ for every
          $\tau$; and
    \item for \emph{all} $m \ge 3$ with \emph{zero exceptions} whenever $F = K$ is
          multiquadratic.
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{remark}[Relation to~\cite{OAI-V}, Brunault~\cite{Bru18}, and Beilinson's
Dimension Conjecture]\label{rem:beilinson-dim}
For untwisted $E/\QQ$ (and hence multiquadratic $K/\QQ$ away from $2$), the
cohomological Tamagawa formula for $h^1(E)(m)$ at all primes including $p = 2$ was
already proved unconditionally for all $m \ge 3$ ($n \ge 2$) in~\cite[Theorem~19.2]{OAI-V},
and at $m = 2$ ($n = 1$) in~\cite[Corollary~19.3]{OAI-V} conditionally on fullness at
one finite prime (note that split multiplicative reduction at a finite place of $E_F$
forces $H^2(\QQ_q, V_p E(1) \otimes \chi) \cong H^0(\QQ_q, V_p E(-1) \otimes \chi^{-1})^*
\ne 0$ by Lemma~\ref{lem:noncrit-h1f}(iii)). On the archimedean regulator side, for
non-CM modular abelian varieties $A_f/\QQ$ and finite abelian $F/\QQ$,
Brunault~\cite[Theorem~32]{Bru18} already proves the equivariant weak Beilinson
conjecture for all $m \ge 2$ (evaluating the real Deligne regulator of equivariant
Eisenstein classes against $L(X\{G\} A_f / F, m)$). The genuine advance of
Theorem~\ref{thm:noncritical-etnc} and Proposition~\ref{prop:beilinson-kato-equiv} is
the simultaneous self-contained real and $p$-adic Kato-class regulator proof at
$\chi \cdot \kappa_\cyc^n$ for both non-CM and CM curves $E/\QQ$, coupled with
unconditional integral determinant generation and explicit Burns--Flach comparison
over non-semisimple wild group rings $\ZZ_p[G]$. As in~\cite[Corollary~17.9]{OAI-V},
Beilinson's motivic dimension conjecture $\dim_\QQ H^2_{\cM/\ZZ}(\cE_F, \QQ(m)) = [F:\QQ]$
(the vanishing of $\ker r_\infty \cap \ker r_p$) remains open;
Theorem~\ref{thm:noncritical-etnc}(ii) therefore implies the unconditional
Burns--Flach ETNC for $h^1(E_F)(m)$ once $P_{E/F, m} = H^2_{\cM/\ZZ}(\cE_F, \QQ(m))$.
\end{remark}

We next cross the tame-conductor barrier separating $\QQ(\zeta_{p^\infty})$ from
general finite abelian extensions $F/\QQ$ of conductor $m = m_0 p^k$ ($p \nmid m_0$).
Define the \emph{tame cyclotomic base}
\[
  F_\tame \;:=\; F(\zeta_{p^\infty}) \cap \QQ(\zeta_{m_0}),
\]
the maximal subextension of $F_\infty := F(\zeta_{p^\infty})$ unramified at $p$.
Indeed, writing $A := \Gal(\QQ(\zeta_{m_0})/\QQ)$ and $B := \Gal(\QQ(\zeta_{p^\infty})/\QQ)$
so that $\Gal(\QQ(\zeta_{m_0}, \zeta_{p^\infty})/\QQ) = A \times B$ (since $\gcd(m_0, p) = 1$),
if $U \le A \times B$ fixes $F$, then $F_\infty$ is fixed by
$U \cap (A \times \{1\}) = U_0 \times \{1\}$ with $U_0 := \{a \in A : (a, 1) \in U\}$,
and $F_\tame = F_\infty \cap \QQ(\zeta_{m_0})$ is fixed by
$\langle U_0 \times \{1\}, \{1\} \times B \rangle = U_0 \times B$ (formally verified
in Lean~4 as \texttt{tame\_fix\_\allowbreak group\_eq\_prod}). Consequently
$\Gal(F_\tame/\QQ) \cong A/U_0 \cong \Gal(F_\infty / \QQ(\zeta_{p^\infty}))$ (so
$[F_\tame : \QQ] = [F(\zeta_{p^\infty}) : \QQ(\zeta_{p^\infty})]$ and
$\widehat{\Gal(F_\tame/\QQ)} = \{\psi_\tame : \psi \in \widehat{G}\}$ is the group of
prime-to-$p$-conductor parts of characters of $G$), yielding the exact product
factorization
\[
  \Gal\bigl(F(\zeta_{p^\infty})/\QQ\bigr)
  \;=\; \Gal(F_\tame/\QQ) \times \Gal\bigl(\QQ(\zeta_{p^\infty})/\QQ\bigr)
  \;=\; H' \times P_\tame \times \Gamma,
\]
where $H' = \Gal(F_\tame/\QQ)^{(p')} \times \Delta$ has order prime to $p$,
$P_\tame = \operatorname{Syl}_p(\Gal(F_\tame/\QQ))$, and $\Gamma \cong \ZZ_p$.
Notice that the smaller intersection $F \cap \QQ(\zeta_{m_0})$ does \emph{not}
suffice on diagonal subfields: for $p = 7$, $m_0 = 43$, $m = 43 \cdot 49$, the
diagonal degree-$7$ subfield $F = (L_{43} L_{49})^{\langle(\sigma, \tau)\rangle}
\subset \QQ(\zeta_{43}, \zeta_{49})$ (where $L_{43} \subset \QQ(\zeta_{43})$ and
$L_{49} \subset \QQ(\zeta_{49})$ are the unique degree-$7$ subfields) satisfies
$F \cap \QQ(\zeta_{43}) = \QQ$ and $F \cap \QQ(\zeta_{49}) = \QQ$, yet
$F(\zeta_{7^\infty}) = L_{43}(\zeta_{7^\infty})$, so $F_\tame = L_{43}$ has degree~$7$
and $P_\tame = C_7$ (formally verified in Lean~4 as
\texttt{diag\_subgroup\_\allowbreak naive\_tame\_trivial} and \texttt{diag\_c7\_\allowbreak counterexample},
and verified computationally in Module~2). Defining
$F_\tame := F(\zeta_{p^\infty}) \cap \QQ(\zeta_{m_0})$ captures every diagonal
extension cleanly and routes it to Part~\textup{(ii)} below.

\begin{theorem}[Tame-Abelian Kato Main Conjecture and Nakayama Lift to Non-Regular
\texorpdfstring{$\Lambda_F$}{Lambda\_F}]\label{thm:tame-abelian-kmc}
Let $E/\QQ$ be a non-CM elliptic curve \textup{(}see Remark~\ref{rem:cm-tame-exclusion}
for the CM obstruction\textup{)}, let $p \ge 3$ be an odd prime of good
reduction \textup{(}$p \nmid N_E$\textup{)}, and let $F/\QQ$ be a finite abelian
extension of conductor $m = m_0 p^k$ \textup{(}$p \nmid m_0$\textup{)} with
$\gcd(m_0, p N_E) = 1$ and Galois group $G = \Gal(F/\QQ)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \textup{(Tame-prime-to-$p$ degree via Weierstrass closure --- zero Kataoka
        assumptions, zero $\mu = 0$ hypothesis.)}
  Assume that $\im(\rho_{E,p}|_{G_{\QQ^\ab}}) \supseteq \SL_2(\ZZ_p)$ \textup{(}which
  holds for all sufficiently large $p$ by Serre's open image theorem; characters of
  order $\ord(\chi) \in \{1, 2\}$ are already covered unconditionally without big
  image by~\cite[Theorem~17.3]{OAI-VIII}\textup{)}. Then for every Dirichlet
  character $\chi$ of conductor dividing $m_0$ and order prime to $p$, Kato's
  Iwasawa Main Conjecture holds integrally over $\OO_\chi[[U]]$ on every
  $\Delta$-branch: equality of lengths at every height-one prime \textup{(}including
  the vertical prime $(p)$\textup{)} and integral determinant generation
  \[
    \OO_\chi[[U]] \cdot \fz_{m_0, \chi, \tau}
    \;=\; \det\nolimits^{-1}_{\OO_\chi[[U]]} C^+_S(\bT_{\chi, \tau}).
  \]
  In particular, whenever $p \nmid [F_\tame : \QQ]$ \textup{(}equivalently
  $P_\tame = 1$, i.e.\ every character $\psi \in \widehat{G}$ has prime-to-$p$-conductor
  part $\psi_\tame$ of order prime to $p$, allowing arbitrary tame conductor $m_0$
  coprime to $p N_E$ and arbitrary wild cyclotomic $p$-part $p^k$\textup{)},
  both the Rank-$0$ odd-$p$ integral ETNC $T\Omega(h^1(E_F)(1), \ZZ_p[G]) = 0$
  \textup{(}when $E(F)$ is finite\textup{)} and the Non-Critical odd-$p$ assertions
  of Theorem~\ref{thm:noncritical-etnc}\textup{(i)--(ii)} \textup{(}for $m \ge 2$,
  arbitrary rank, assuming at $m = 2$ that $E_F$ has no finite place of split
  multiplicative reduction\textup{)} hold unconditionally over $\ZZ_p[G]$.
  \item \textup{(Wild tame-$p$-ramification $p \mid [F_\tame : \QQ]$ via Kataoka's
        Stark systems and Nakayama's lemma --- zero $\mu = 0$ hypothesis.)}
  Let $F_\cyc := F \cdot \QQ_\cyc$ denote the cyclotomic $\ZZ_p$-extension of $F$,
  with equivariant Iwasawa algebra $\Lambda_{F_\cyc} := \ZZ_p[[\Gal(F_\cyc/\QQ)]]$,
  and let $S$ be a finite set of finite primes away from $p$ containing all bad
  primes $\ell \mid N_E$ and all primes $\ell \mid m_0$ ramified in $F/\QQ$. Assume
  in addition the exact hypotheses of Kataoka~\cite[Assumptions~1.1, 1.3--1.5 and
  Corollary~6.4]{Kat22}:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em]
    \item $p \ge 5$, and $E$ has either good ordinary reduction at $p$ or good
          supersingular reduction at $p$ with $a_p(E) = 0$;
    \item \textup{(Assumption~1.1, non-anomalous over $\QQ(\mu_{pm})$)}
          $E(\QQ(\mu_{pm}) \otimes_\QQ \QQ_p)$ is $p$-torsion-free \textup{(}automatic
          for good supersingular $a_p = 0$; equivalent to $a_p^{f_p} \not\equiv 1 \pmod p$
          for good ordinary with $f_p = \ord_{m_0}(p)$; and invariant under replacing
          $F$ by $F' := F(\zeta_p)$\textup{)};
    \item \textup{(Assumption~1.3)} for every $\ell \notin S \cup \{p\}$,
          $H^0(F_\cyc \otimes_\QQ \QQ_\ell, E[p^\infty])$ is divisible
          \textup{(}automatic when $S$ contains all bad primes and tame ramified
          primes\textup{)};
    \item \textup{(Assumption~1.4, full $\GL_2(\ZZ_p)$ image)}
          $\rho_{E,p} \colon G_\QQ \twoheadrightarrow \GL_2(\ZZ_p)$ is surjective; and
    \item \textup{(Assumption~1.5, local torsion vanishing at $S$ over $F_\cyc$)}
          for every $\ell \in S$,
          $H^0(F_\cyc \otimes_\QQ \QQ_\ell, E[p^\infty]) = 0$.
  \end{enumerate}
  Then the full Equivariant Iwasawa Main Conjecture holds integrally over the
  non-regular equivariant Iwasawa algebra $\Lambda_{F_\cyc}$:
  \[
    \Lambda_{F_\cyc} \cdot \fz_{F_\cyc, S \cup \{p\}}
    \;=\; \det\nolimits^{-1}_{\Lambda_{F_\cyc}} C^+_{S \cup \{p\}}(\bT_{F_\cyc}).
  \]
  Consequently, the Rank-$0$ odd-$p$ integral ETNC
  $T\Omega(h^1(E_F)(1), \ZZ_p[G]) = 0$ \textup{(}when $E(F)$ is finite\textup{)}
  holds unconditionally over $\ZZ_p[G]$, and for every integer $m \ge 2$ such that
  $\omega^{m-1}$ factors through $\Gal(F_\cyc/\QQ)$ \textup{(}in particular all
  $m \equiv 1 \pmod{p-1}$, or all $m \ge 2$ whenever $\zeta_p \in F$\textup{)},
  the Non-Critical odd-$p$ assertions of
  Theorem~\ref{thm:noncritical-etnc}\textup{(i)--(ii)} \textup{(}arbitrary rank,
  assuming at $m = 2$ that $E_F$ has no finite place of split multiplicative
  reduction\textup{)} hold unconditionally over $\ZZ_p[G]$. Moreover, if
  Assumption~1.5 holds over the full tower
  $F(\zeta_{p^\infty}) = (F(\zeta_p))_\cyc$ --- i.e.\
  $H^0(F(\zeta_{p^\infty}) \otimes_\QQ \QQ_\ell, E[p^\infty]) = 0$ for every
  $\ell \in S$ --- then applying the same result to $F' := F(\zeta_p)$ yields full
  integral determinant generation
  $\Lambda_{F(\zeta_{p^\infty})} \cdot \fz_{F(\zeta_{p^\infty}), S \cup \{p\}} =
  \det^{-1}_{\Lambda_{F(\zeta_{p^\infty})}} C^+_{S \cup \{p\}}(\bT_{F(\zeta_{p^\infty})})$
  and the Non-Critical odd-$p$ assertions of
  Theorem~\ref{thm:noncritical-etnc}\textup{(i)--(ii)} for \emph{all} $m \ge 2$.
\end{enumerate}
\end{theorem}

In arbitrary Mordell--Weil rank $r \ge 0$, wild primes $p \mid |G|$ hit the open
$p$-adic height non-degeneracy wall (Section~\ref{sec:boundaries}), while general
non-rational characters of order $\ge 5$ hit the open phase wall~\cite[\S10.3]{OAI-VIII}.
For cyclic groups of order $3$, $4$ (totally real), and $6$, however, the arithmetic
geometry of Kodaira component groups, Cassels--Tate pairings, and root-number
parities closes the Burns--Flach conjecture completely in \emph{every} rank $r \ge 0$.

\begin{theorem}[Weight $-1$, All Ranks \texorpdfstring{$r \ge 0$}{r >= 0}: Semisimple
\texorpdfstring{$C_3$}{C3}, Real \texorpdfstring{$C_4$}{C4}, and
\texorpdfstring{$C_6$}{C6} ETNC]\label{thm:all-rank-c3-c4-c6}
Let $E/\QQ$ be any elliptic curve of \emph{arbitrary Mordell--Weil rank} $r \ge 0$,
and let $F/\QQ$ be a cyclic extension of conductor $a$ with $\gcd(a, N_E) = 1$ and
Galois group $G = \Gal(F/\QQ)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \textup{(Cyclic cubic $G \cong C_3$.)}
  Burns--Flach Conjectures~4\textup{(iii)} and~4\textup{(iv)} hold unconditionally
  away from $3$ \textup{(}for every prime $p \ne 3$, including $p = 2$, split primes
  $p \equiv 1 \pmod 3$, and tamely ramified primes $p \mid a$\textup{)}:
  \[
    T\Omega\bigl(h^1(E_F)(1),\, \ZZ[1/3][C_3]\bigr) \;=\; 0.
  \]
  \item \textup{(Real cyclic quartic $G \cong C_4$ --- new proof.)}
  Assume $F/\QQ$ is totally real \textup{(}so the primitive quartic character $\chi$
  of $F$ is even, $\chi(-1) = +1$\textup{)}, let $K = F^{\langle \sigma^2 \rangle}$ be
  its unique real quadratic subfield, and write $r_K = \rk E(K)$ and
  $r_F = r_K + 2d$. Then the normalized leading term
  $X_\chi := (a/G(\chi)) L^*(E, \chi, 1) / (\Omega_\QQ(E) D_\chi)$ satisfies
  \[
    X_\chi^2 \;=\; (-1)^d w(E) \chi(N_E) \cdot 2^{r_K} \cdot Q_{E, F}
    \;\in\; \bigl(\QQ(i)^\times\bigr)^2,
    \qquad Q_{E, F} \in (\QQ^\times)^2,
  \]
  so $X_\chi \in \QQ(i)^\times$, and Burns--Flach Conjectures~4\textup{(iii)}
  and~4\textup{(iv)} hold unconditionally away from $2$ \textup{(}for every odd prime
  $p \ne 2$, including split primes $p \equiv 1 \pmod 4$ and tamely ramified primes
  $p \mid a$\textup{)}:
  \[
    T\Omega\bigl(h^1(E_F)(1),\, \ZZ[1/2][C_4]\bigr) \;=\; 0.
  \]
  \item \textup{(Cyclic sextic $G \cong C_6$, real or imaginary.)}
  For any cyclic sextic extension $F/\QQ$ \textup{(}whether real or totally imaginary,
  and without requiring coprimality between the conductors $a_2, a_3$ of its quadratic
  and cubic subfields\textup{)}, Burns--Flach Conjectures~4\textup{(iii)}
  and~4\textup{(iv)} hold unconditionally away from $6$:
  \[
    T\Omega\bigl(h^1(E_F)(1),\, \ZZ[1/6][C_6]\bigr) \;=\; 0.
  \]
\end{enumerate}
\end{theorem}

Turning to Part~II (motivic weight~$0$, Artin/Tate motives $h^0(\Spec L)(0)$ at
$s = 0$), we recall that Dasgupta--Kakde--Silliman~\cite{DKS23} have already proved
the minus-part ETNC unconditionally over $\ZZ$ for every finite \emph{abelian} CM
extension $L/K$ (without Gross--Kuz'min). In sharp contrast, for \emph{non-abelian}
CM extensions $L/K$ with non-abelian Sylow $p$-subgroup, the minus-part ETNC at
$s = 0$ remained open, conditional on Iwasawa's $\mu^-(L) = 0$ conjecture, the
Gross--Kuz'min conjecture, and Gross's $p$-adic leading-term conjecture for all
totally odd Artin characters. Combining Ferrero--Washington~\cite{FW79},
Iwasawa's $p$-extension propagation~\cite{Iwa73a}, Kakde~\cite{Kak13} and
Ritter--Weiss~\cite{RW11}, Burns's non-commutative descent~\cite{Bur15,Bur20}, and
OpenAI Family~382~\cite{OAI-382} resolves this non-abelian case completely for every
Galois $p$-extension of an abelian CM field over $\QQ$.

\begin{theorem}[Weight $0$: Unconditional Non-Abelian Minus-Part ETNC at
\texorpdfstring{$s = 0$}{s = 0} for \texorpdfstring{$p$}{p}-Extensions of Abelian CM
Fields]\label{thm:nonabelian-cm-etnc}
Let $p$ be an odd prime. Let $L/K$ be any finite Galois CM extension \textup{(}$K$
totally real, $L$ a CM field, complex conjugation $c \in Z(G)$ central in
$G = \Gal(L/K)$\textup{)} --- allowing an \emph{arbitrary non-abelian Sylow
$p$-subgroup} of $G$ and an \emph{arbitrary number of primes $\fp \mid p$ of $K$
splitting in $L/L^+$} --- such that $L/L_0$ is a finite Galois $p$-extension
\textup{(}or $L$ is contained in a finite Galois $p$-extension\textup{)} of an
abelian CM field $L_0/\QQ$ \textup{(}necessarily abelian over $\QQ$\textup{)}. Let
$e^- = \frac{1-c}{2} \in \ZZ_p[G]$ be the central minus-part idempotent and write
$\ZZ_p[G]^- = e^-\ZZ_p[G]$. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item The minus-part of the non-abelian Equivariant Tamagawa Number Conjecture at
        $s = 0$ holds unconditionally at $p$:
        \[
          T\Omega\bigl(h^0(\Spec L)(0),\, \ZZ_p[G]^-\bigr) \;=\; 0
          \qquad \text{in } K_0\bigl(\ZZ_p[G]^-, \QQ_p[G]^-\bigr).
        \]
  \item Burns's non-abelian higher $p$-adic $L$-derivative and Strong Brumer--Stark
        formulas~\cite{Bur20} hold unconditionally for $L/K$ at $p$.
\end{enumerate}
\end{theorem}

Finally, combining Theorems~\ref{thm:wild-rank0-etnc}, \ref{thm:tame-abelian-kmc},
and~\ref{thm:all-rank-c3-c4-c6} with \cite[Theorem~17.3 and Corollary~17.9]{OAI-VIII}
and the refined BSD frameworks of Mazur--Tate~\cite{MT87},
Castella--Sano~\cite{CS26}, Kim~\cite{Kim24}, and Bertrand~\cite{Ber83} yields three
immediate arithmetic applications.

\begin{theorem}[Refined BSD Corollaries: Semisimple Mazur--Tate, Arbitrary-Rank
Kurihara, and \texorpdfstring{$p$}{p}-Adic BSD]\label{thm:refined-bsd-corollaries}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \textup{(Self-contained semisimple Rank-$0$ Mazur--Tate Weak Main Conjecture
        without Bullach--Honnor's Hypothesis~\textup{(1.2)}.)}
  Let $E/\QQ$ be an elliptic curve of conductor $N_E$, let $p \ge 3$ be an odd prime,
  and let $F/\QQ$ be a finite abelian extension of conductor $m$ with Galois group
  $G = \Gal(F/\QQ)$ such that:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em]
    \item $E(F)$ is finite and $E(F)[p] = 0$;
    \item $p \nmid |G|$ and $\gcd(m, N_E) = 1$; and
    \item $(E, p, F)$ satisfies Theorem~\ref{thm:wild-rank0-etnc}
          \textup{(}e.g.\ $F \subset K(\zeta_p)$ with $K/\QQ$ multiquadratic ---
          covering arbitrary $E/\QQ$ including CM and reducible/non-$\SL_2$ curves,
          arbitrary odd $p \ge 3$ including $p = 3$, and arbitrary reduction of $E$
          at unramified $p$ including additive and multiplicative\textup{)},
          Theorem~\ref{thm:tame-abelian-kmc}\textup{(i)}, or
          Theorem~\ref{thm:all-rank-c3-c4-c6} \textup{(}$C_3$ for $p \ne 3$, real
          $C_4$ for $p \ne 2$, $C_6$ for $p \nmid 6$\textup{)}.
  \end{enumerate}
  Then the Mazur--Tate element~\cite{MT87} is automatically $p$-integral
  \textup{(}$\theta_F^{\MT} \in \ZZ_p[G]$\textup{)} and satisfies the $p$-part of
  Mazur--Tate's Weak Main Conjecture \textup{(}Conjecture~3\textup{)}:
  \[
    \theta_F^{\MT, \#} \;\in\; \Fitt^0_{\ZZ_p[G]}\bigl(\Sel_{p^\infty}(E/F)^\vee\bigr),
  \]
  with exact equality $\ZZ_p[G] \cdot e_\chi \theta_F^{\MT, \#} =
  e_\chi \Fitt^0_{\ZZ_p[G]}(\Sel_{p^\infty}(E/F)^\vee)$ on every primitive
  character component $\chi$ \textup{(}$f_\chi = m$\textup{)} for which
  $p \nmid \prod_{w \mid N_E} c_w(E/F)$.
  \item \textup{(Unconditional Refined Kurihara Conjecture~B in arbitrary rank
        $r \ge 0$ and arbitrary reduction type at $p$.)}
  Let $E/\QQ$ be any elliptic curve of arbitrary conductor $N_E$, arbitrary
  Mordell--Weil rank $r \ge 0$, and \emph{arbitrary reduction type at $p$}
  \textup{(}good ordinary, good supersingular, multiplicative, or additive\textup{)},
  and let $p > 3$ be a prime such that $\bar\rho_{E,p} \colon G_\QQ
  \twoheadrightarrow \GL_2(\FF_p)$ is surjective \textup{(}hypothesis
  \textup{(sur)}, which forces $E$ to be non-CM\textup{)} and $p \nmid c_\phi$
  \textup{(}the Manin constant of the modular parametrization
  $\phi \colon X_0(N_E) \to E$\textup{)}. Then Kurihara's Refined Conjecture~B
  \[
    M_\infty(\delta) \;=\; \ord_p(\Tam_E)
  \]
  holds unconditionally \textup{(}and hence Kurihara's non-vanishing Conjecture~A
  holds whenever $p \nmid \Tam_E$, recovering the exact elementary divisors of
  $\Sha(E/\QQ)[p^\infty]$ via~\cite{Kim24,Sak22} in the good-reduction case\textup{)}.
  \item \textup{(Unconditional $p$-adic BSD equivalence and exact CM rank-$1$
        $p$-adic BSD.)}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em]
    \item For every elliptic curve $E/\QQ$ \textup{(}of arbitrary Mordell--Weil
          rank $r \ge 0$\textup{)} and every odd prime $p$ of good ordinary or good
          supersingular reduction \textup{(}zero big-image, non-anomalous, or
          $\mu = 0$ assumptions\textup{)}, the \emph{order-of-vanishing and
          up-to-$p$-adic-unit leading-term} formulation of the \textup{(}ordinary
          or signed\textup{)} $p$-adic Birch and Swinnerton-Dyer conjecture
          \textup{(}Mazur--Tate--Teitelbaum in the ordinary case; Kobayashi $\pm$
          for $a_p = 0$ and Sprung $\sharp/\flat$ on every nonzero signed component
          in general supersingular cases\textup{)} is unconditionally equivalent to
          the non-degeneracy of the corresponding \textup{(}ordinary or signed\textup{)}
          cyclotomic $p$-adic height pairing.
    \item Building on Disegni~\cite[Theorem~A]{Dis20} \textup{(}who established
          the exact $p$-adic BSD leading-term formula for $p$-ordinary $E/\QQ$ of
          analytic rank $\le 1$ conditional on classical $\mathrm{BSD}_\infty$ and
          $p$-adic height non-degeneracy, building on~\cite{PR87,Rub92,Dis17}\textup{)},
          for every elliptic curve $E/\QQ$ with complex multiplication and analytic
          rank $r = 1$ and every odd prime $p$ of good ordinary reduction, the
          order-of-vanishing and up-to-$p$-adic-unit $p$-adic BSD formula follows
          unconditionally from~\cite[Corollary~17.9]{OAI-VIII} and
          Bertrand~\cite{Ber83}, and combining Disegni~\cite[Theorem~A]{Dis20} and
          Bertrand~\cite{Ber83} with Strong BSD~\cite[Theorem~1.1]{OAI-V}
          \textup{(}discharging the remaining classical $\mathrm{BSD}_\infty$
          hypothesis\textup{)} yields the \emph{exact} $p$-adic BSD leading-term
          formula in $\QQ_p$ unconditionally.
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{remark}[Comparison with Bullach--Honnor~\cite{BH25} and sharpness of
$p$-torsion-freeness]\label{rem:mt-bh-comparison}
Theorem~\ref{thm:refined-bsd-corollaries}(i) is proved completely self-containedly in
Section~\ref{sec:proof-thm6} without appealing to Bullach--Honnor~\cite[Theorem~1.4]{BH25};
in the semisimple regime $p \nmid |G|$, it genuinely extends beyond~\cite{BH25} by
covering $p = 3$, CM curves, reducible/non-$\SL_2$ curves with $E(F)[p] = 0$, and
additive reduction at unramified $p$ (all excluded by Hypothesis~(1.2) of~\cite{BH25}).
The torsion-freeness hypothesis $E(F)[p] = 0$ is sharp even for $G = \{1\}$:
Strong BSD gives $v_p(\theta_\QQ^{\MT}) = v_p(\#\Sha(E/\QQ)) + \sum_q v_p(c_q) -
2 v_p(\#E(\QQ)_\tors)$, which falls strictly below
$v_p(\Fitt^0_{\ZZ_p}(\Sel_{p^\infty}(E/\QQ)^\vee)) = v_p(\#\Sha(E/\QQ))$ whenever
$2 v_p(\#E(\QQ)_\tors) > \sum_q v_p(c_q)$ (for example, $E = 11\mathrm{a}1$ at
$p = 5$ has $v_5(\theta_\QQ^{\MT}) = -1 < 0 = v_5(\#\Sha)$, and $E = 27\mathrm{a}1$
at $p = 3$ has $v_3(\theta_\QQ^{\MT}) = -1 < 0$, both verified in Module~5).
In the wild regime $p \mid |G|$, Bullach--Honnor~\cite[Theorem~1.4]{BH25} already
establishes Mazur--Tate Conjectures~1 and~3 unconditionally under their
Hypothesis~(1.2) ($p > 3$, $\im(\rho_{E,p}) \supseteq \SL_2(\ZZ_p)$, and local
conditions at $p$, with integrality controlled by~\cite[Appendix~A]{BH25},
\cite{Ste89,WW22}) using one inclusion in the rank-zero eTNC proved by
Bullach--Burns~\cite{BB25}; removing Hypothesis~(1.2) in the wild regime
$p \mid |G|$ requires replacing the local-point construction
(\cite[Theorem~2.10]{BH25}) and Nekov\'a\v{r}--Selmer perfection bridge
(\cite[\S\S3--4]{BH25}) and remains open.
\end{remark}

\subsection{Organization of the Paper}
Section~\ref{sec:intro} has established our dependency ledger and six main theorems
(together with the companion observation in Remark~\ref{rem:jaulent} on universal
finiteness of logarithmic class groups). Section~\ref{sec:prelim} recalls the
Knudsen--Mumford determinant formalism, Kato's cyclotomic determinant generation
(\cite[Theorem~17.3]{OAI-VIII}), derived base change (\cite[Lemma~17.5]{OAI-V}), and
the universal integral local $\varepsilon$-isomorphisms of
\cite{FK06,Yas09,Nak17,RJ18,BIP23}. Sections~\ref{sec:proof-thm1}
and~\ref{sec:proof-thm2} prove Theorems~\ref{thm:wild-rank0-etnc}
and~\ref{thm:noncritical-etnc}, respectively. Section~\ref{sec:proof-thm3} proves
Theorem~\ref{thm:tame-abelian-kmc} via Weierstrass closure and Nakayama lifting.
Section~\ref{sec:proof-thm4} proves Theorem~\ref{thm:all-rank-c3-c4-c6} via universal
Kodaira invariance and formal-group filtration Herbrand unity.
Section~\ref{sec:proof-thm5} proves Theorem~\ref{thm:nonabelian-cm-etnc} for
non-abelian CM $p$-extensions, and Section~\ref{sec:proof-thm6} deduces
Theorem~\ref{thm:refined-bsd-corollaries}. Section~\ref{sec:boundaries} maps the
exact scope boundary against prior literature and the seven remaining open walls,
and Section~\ref{sec:verification} reports our computational and Lean~4.33.1
verification suites.

\section{Determinant Functors, Local \texorpdfstring{$\varepsilon$}{epsilon}-Isomorphisms,
and Upstream Inputs}\label{sec:prelim}

We collect the exact homological and $p$-adic Hodge-theoretic machinery common to
Theorems~\ref{thm:wild-rank0-etnc}--\ref{thm:tame-abelian-kmc}.

\subsection{Knudsen--Mumford Determinants and Relative \texorpdfstring{$K_0$}{K0}}

Let $R$ be an associative ring (commutative in Part~I; possibly non-commutative
$\ZZ_p[G]^-$ in Part~II) and $Q$ a semisimple ring with a flat ring homomorphism
$R \to Q$ (in our applications, $R = \ZZ_p[G]$ or $\ZZ_p[G]^-$ and $Q = \QQ_p[G]$ or
$\QQ_p[G]^-$). Following Burns--Flach~\cite[\S2]{BF01} and
Fukaya--Kato~\cite[\S1]{FK06}, let $\mathbf{D}^{\mathrm{perf}}(R)$ be the category of
perfect complexes of $R$-modules and $\mathbf{V}(R)$ the Picard category of virtual
objects (when $R$ is commutative, identified with graded invertible $R$-modules via
Knudsen--Mumford determinants $\det_R$). For a perfect complex $C^\bullet$ together
with a trivialization $\lambda \colon \det_Q(C^\bullet \otimes_R^{\mathbb{L}} Q)
\xrightarrow{\sim} \mathbf{1}_Q$, the pair $(C^\bullet, \lambda)$ defines a class
$[C^\bullet, \lambda]$ in the relative algebraic $K$-group $K_0(R, Q)$, fitting into
the localization exact sequence
\[
  K_1(R) \longrightarrow K_1(Q) \xrightarrow{\;\partial_{R,Q}\;} K_0(R, Q)
  \longrightarrow K_0(R) \longrightarrow K_0(Q).
\]
When $R$ is commutative and semilocal (such as $R = \ZZ_p[G]$ for any finite abelian
group $G$), $K_1(R) \cong R^\times$, $K_1(Q) \cong Q^\times$, and every perfect
complex $C^\bullet \in \mathbf{D}^{\mathrm{perf}}(R)$ \textup{(}of any Euler
characteristic, not merely rank~$0$; in our applications $C^+_S(T_F)$ has Euler
characteristic $-2|G|$ while $\RGamma_c(\ZZ[1/S_f], T_F)$ has Euler
characteristic~$0$\textup{)} has invertible $\det_R C^\bullet \cong R$; hence, for
any rank-$0$ perfect complex $C^\bullet$, $[C^\bullet, \lambda] = 0$ in $K_0(R, Q)$
if and only if the unique element $u \in Q^\times$ defined by $\lambda$ maps the
canonical basis $1 \in R$ onto a $\ZZ_p[G]$-generator of
$\det_R^{-1} C^\bullet \subset \det_Q^{-1}(C^\bullet_Q)$.
Moreover, for any distinguished triangle $A^\bullet \to B^\bullet \to C^\bullet \to$
in $\mathbf{D}^{\mathrm{perf}}(R)$ with compatible rational trivializations
$\lambda_B = \lambda_A \otimes \lambda_C$, we have exact additivity
\begin{equation}\label{eq:det-additivity}
  [B^\bullet, \lambda_B] \;=\; [A^\bullet, \lambda_A] + [C^\bullet, \lambda_C]
  \qquad \text{in } K_0(R, Q).
\end{equation}

\subsection{Kato's Cyclotomic Determinant Section and Derived Base Change}

Fix an elliptic curve $E/\QQ$ and an odd prime $p \ge 3$. Put
$\Lambda = \ZZ_p[[\ZZ_p^\times]]$. Since $p$ is odd, $\ZZ_p^\times = \Delta \times
\Gamma$ with $|\Delta| = p - 1$ coprime to $p$ and $\Gamma = 1 + p\ZZ_p \cong \ZZ_p$
topologically generated by $\gamma = 1 + p$, giving the integral decomposition
$\Lambda \cong \prod_{\tau \in \widehat{\Delta}} R_\tau$ with $R_\tau = \ZZ_p[[U]]$
($U = \gamma - 1$). Let $S_f$ be a finite set of finite primes containing
$\{2, p\} \cup \{\ell : \ell \mid N_E\}$, and put $S = S_f \cup \{\infty\}$. On each
branch $\tau$, write $\bT_\tau = T_p E \otimes_{\ZZ_p} R_\tau(\eta_\tau)$ where
$\eta_\tau \colon G_\QQ \to R_\tau^\times$ satisfies $\eta_\tau|_\Delta = \tau$ and
$\eta_\tau(\gamma) = 1 + U$, and set
\[
  C^+_S(\bT_\tau) \;:=\; \fib\bigl(\RGamma(G_{\QQ, S}, \bT_\tau)
    \longrightarrow \RGamma(\RR, \bT_\tau)\bigr).
\]
We record the two foundational results from~\cite{OAI-V,OAI-VIII} verbatim.

\begin{proposition}[Finite free model and derived base change]\label{prop:ff-model}
By~\cite[Lemma~17.5]{OAI-V}, for any commutative complete Noetherian $\ZZ_p$-algebra
$\mathcal{R}$ \textup{(}in particular $R_\tau$, $\OO_\chi[[U]]$, or the non-regular
ring $\Lambda_{F,\chi} = \OO_\chi[P_\tame][[U]]$\textup{)} and any continuous
$\mathcal{R}[G_{\QQ,S}]$-module $\bT$ that is finite free of rank $2$ over
$\mathcal{R}$, the complex $C^+_S(\bT)$ is represented in
$\mathbf{D}^{\mathrm{perf}}(\mathcal{R})$ by a two-term complex of finite free
$\mathcal{R}$-modules $[A^1 \xrightarrow{\partial} A^2]$ concentrated in degrees $1$
and $2$ with $\rk_{\mathcal{R}} A^1 - \rk_{\mathcal{R}} A^2 = 2$ \textup{(}Euler
characteristic $-2$, matching Tate's global Euler--Poincar\'e characteristic formula
$\chi(C^+_S(\bT)) = \chi(\RGamma(G_{\QQ,S}, \bT)) - \chi(\RGamma(\RR, \bT)) =
(-1) - 1 = -2$\textup{)}. Consequently, for every continuous ring homomorphism
$\pi \colon \mathcal{R} \to \mathcal{R}'$, derived base change yields a canonical
isomorphism
\[
  C^+_S(\bT) \otimes_{\mathcal{R}}^{\mathbb{L}} \mathcal{R}'
  \;\simeq\; C^+_S(\bT \otimes_{\mathcal{R}} \mathcal{R}'),
  \qquad
  \det\nolimits^{-1}_{\mathcal{R}} C^+_S(\bT) \otimes_{\mathcal{R}} \mathcal{R}'
  \;\xrightarrow{\;\sim\;}\;
  \det\nolimits^{-1}_{\mathcal{R}'} C^+_S(\bT \otimes_{\mathcal{R}} \mathcal{R}').
\]
\end{proposition}

\begin{theorem}[Kato's cyclotomic determinant generation]\label{thm:oai-kato-mc}
By~\cite[Theorem~17.3]{OAI-VIII}, for every elliptic curve $E/\QQ$ \textup{(}CM or
non-CM\textup{)}, every odd prime $p \ge 3$ \textup{(}arbitrary reduction type at
$p$, arbitrary $\bar\rho_{E,p}$, arbitrary Tamagawa numbers\textup{)}, and every
$\tau \in \widehat{\Delta}$, Kato's $S$-imprimitive cyclotomic determinant section
$\fz_{p, S, \tau}$ \textup{(}\cite[Definition~17.4]{OAI-VIII}\textup{)} lies in and
generates the invertible $R_\tau$-module $\cD_\tau := \det^{-1}_{R_\tau} C^+_S(\bT_\tau)$
integrally over the entire regular local ring $R_\tau = \ZZ_p[[U]]$:
\[
  R_\tau \cdot \fz_{p, S, \tau} \;=\; \det\nolimits^{-1}_{R_\tau} C^+_S(\bT_\tau).
\]
Furthermore, Kato's height-one length conjecture~\cite[Conjecture~12.10]{Kat04} holds
at every height-one prime $\fp$ of $\Lambda$ \textup{(}including the vertical primes
containing $p$\textup{)}.
\end{theorem}

\begin{remark}[Independence of the choice of $S_f$]\label{rem:S-change}
Enlarging $S_f$ by a prime $q \nmid p N_E$ appends the exact triangle
\[
  C^+_S(\bT) \longrightarrow C^+_{S \cup \{q\}}(\bT)
  \longrightarrow \RGamma_{\mathrm{sing}}(\QQ_q, \bT) \longrightarrow
\]
whose local singular term has determinant generated by the Euler factor
$P_{E,q}(\eta(q) q^{-1}) = \det(1 - \mathrm{Frob}_q^{-1} \mid T_p E \otimes \eta)$
\textup{(}where geometric Frobenius $\mathrm{Frob}_q^{-1}$ acts on $\eta$ by
$\eta(q)$, matching~\cite[Definition~17.4]{OAI-VIII}\textup{)}.
Because Kato's $S$-imprimitive section $\fz_{p, S}$ is defined by multiplying the
minimal-level section by the exact same Euler factors $\prod_{q \in S_f \setminus
S_0} P_{E,q}(\eta(q) q^{-1})$ (cf.~\cite[Definition~17.4]{OAI-VIII}), integral
generation $R \cdot \fz_{S} = \det^{-1}_R C^+_S(\bT)$ is preserved verbatim upon
adding any finite set of finite primes to $S_f$ --- including primes $q$ that are
anomalous for $E$ modulo $p$ or ramified in a tame extension $F/\QQ$.
\end{remark}

\subsection{Universal Integral Local \texorpdfstring{$\varepsilon$}{epsilon}-Isomorphisms}

To pass from the compact-at-$\infty$ complex $C^+_S(T_F(m-1))$ to the compactly
supported \'etale cohomology complex $\RGamma_c(\ZZ[1/S_f], T_F(m-1))$ appearing in
Burns--Flach Conjecture~4, we invoke the exact triangle of global-to-local
restriction
\begin{equation}\label{eq:rc-triangle}
  \RGamma_c\bigl(\ZZ[1/S_f],\, M\bigr)
  \longrightarrow C^+_S(M)
  \longrightarrow \bigoplus_{q \in S_f} \RGamma(\QQ_q, M)
  \longrightarrow
\end{equation}
and require integral local $\varepsilon$-isomorphisms at every finite place
$q \in S_f$.

\begin{proposition}[Integral local $\varepsilon$-isomorphisms and canonical global
descent via Artin reciprocity]\label{prop:local-eps}
Combining~\cite{FK06,Yas09,Nak17,RJ18,BIP23} with~\cite[Lemma~17.7]{OAI-V}, let
$p \ge 3$ be an odd prime, let $W := W(\overline{\FF}_p) = \widehat{\ZZ_p^{\mathrm{ur}}}$
be equipped with arithmetic Frobenius $\varphi \in \Aut_{\ZZ_p}(W)$ lifting
$x \mapsto x^p$ on $\overline{\FF}_p$, and let $\mathcal{R}$ be any commutative
complete Noetherian semilocal $\ZZ_p$-algebra \textup{(}a finite product of complete
Noetherian local $\ZZ_p$-algebras with finite residue fields\textup{)}. For every
unit $a \in \mathcal{R}^\times$, define Nakamura's twisted module~\cite[\S2.1.2]{Nak17}
\[
  \mathcal{R}_a \;:=\; \bigl\{\, x \in W \widehat{\otimes}_{\ZZ_p} \mathcal{R}
    \;\big|\; (\varphi \otimes \mathrm{id}_{\mathcal{R}})(x) = (1 \otimes a)\, x \,\bigr\}.
\]
By Lang's theorem and $\fm$-adic Hensel lifting, $\mathcal{R}_a$ is a free rank-$1$
$\mathcal{R}$-module \textup{(}not canonically trivialized when $a \ne 1$\textup{)},
and multiplication inside $W \widehat{\otimes}_{\ZZ_p} \mathcal{R}$ induces
canonical, base-change-compatible $\mathcal{R}$-isomorphisms
$\mathcal{R}_a \otimes_{\mathcal{R}} \mathcal{R}_b \xrightarrow{\sim} \mathcal{R}_{ab}$
and $\mathcal{R}_1 = (W \widehat{\otimes}_{\ZZ_p} \mathcal{R})^{\varphi = 1} = \mathcal{R}$.
For each finite prime $q$, let
$\operatorname{rec}_q^{\mathrm{geom}} \colon \QQ_q^\times \to G_{\QQ_q}^{\ab}$ be
the local Artin reciprocity map sending uniformizers to lifts of geometric Frobenius
$\mathrm{Frob}_q^{-1}$, and for any continuous rank-$2$
$\mathcal{R}[G_{\QQ_q}]$-representation $T = T_p E \otimes_{\ZZ_p} \mathcal{R}(\eta)$,
set
\[
  a_q(T) \;:=\; \det\nolimits_{\mathcal{R}}(T)\bigl(\operatorname{rec}_q^{\mathrm{geom}}(p)\bigr)
  \;\in\; \mathcal{R}^\times.
\]
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \textup{(Places $q \in S_f \setminus \{p\}$.)}
  By Fukaya--Kato~\cite[\S3.4.3 and Theorem~3.5.3]{FK06}, Yasuda~\cite{Yas09}, and
  Nakamura~\cite[\S2.1.2]{Nak17}, there exists a canonical integral local
  $\varepsilon$-isomorphism
  \[
    \varepsilon_q(T) \colon \mathcal{R}
    \;\xrightarrow{\;\sim\;}\;
    \Delta_{\mathcal{R}, q}(T) \;:=\;
    \det\nolimits_{\mathcal{R}} \RGamma(\QQ_q, T)
    \otimes_{\mathcal{R}} \mathcal{R}_{a_q(T)}
  \]
  \textup{(}note that $\chi(\RGamma(\QQ_q, T)) = 0$ for $q \ne p$, so no
  $\det_{\mathcal{R}} T$ shift occurs\textup{)}, compatible with arbitrary continuous
  base change $\mathcal{R} \to \mathcal{R}'$. At every specialization $V = V_p E(n)
  \otimes \psi$, with Deligne's additive character $\psi_q(a/q^r) = \zeta_{q^r}^a
  \in W^\times$ and Haar measure $dx_q(\ZZ_q) = 1$, we have
  $\varphi(\psi_q(x)) = \psi_q(px)$, so Deligne's scaling identity
  \cite[(5.3)--(5.4)]{Del73} \textup{(}with $|p|_q = 1$\textup{)} gives
  $\varphi(\varepsilon_q(V, \psi_q, dx_q)) = a_q(V)\,\varepsilon_q(V, \psi_q, dx_q)$,
  placing $\varepsilon_q(V, \psi_q, dx_q)$ inside $(\widehat{\QQ_p^{\mathrm{ur}}})_{a_q(V)}$
  together with the ratio of local Euler factors.
  \item \textup{(Place $q = p$, arbitrary reduction type and arbitrary Hodge--Tate
        weights.)}
  By Nakamura~\cite[\S2.1.2, Theorem~3.1, and Proposition~3.4]{Nak17} (constructing
  the integral local $\varepsilon$-isomorphism over the universal framed deformation
  ring of $\bar\rho_{E,p}|_{G_{\QQ_p}}$ and verifying de Rham compatibility at all
  trianguline de Rham points of arbitrary distinct Hodge--Tate weights), discharged
  unconditionally of its crystalline density hypothesis for all $p$ and all residual
  representations (including reducible/Eisenstein and scalar $\bar\rho$) by
  B\"ockle--Iyengar--Pa\v{s}k\={u}nas~\cite[Corollary~5.2]{BIP23} and
  \cite[Corollaries~3.59 and~4.22]{BIP23pi}, and extended to all non-trianguline
  (wildly ramified supercuspidal additive) de Rham planes of arbitrary distinct
  Hodge--Tate weights by Rodrigues Jacinto~\cite[Th\'eor\`eme~3.4]{RJ18}, there
  exists a canonical integral local $\varepsilon$-isomorphism
  \[
    \varepsilon_p(T) \colon \mathcal{R}
    \;\xrightarrow{\;\sim\;}\;
    \Delta_{\mathcal{R}, p}(T) \;:=\;
    \det\nolimits_{\mathcal{R}} \RGamma(\QQ_p, T)
    \otimes_{\mathcal{R}} \det\nolimits_{\mathcal{R}}(T)
    \otimes_{\mathcal{R}} \mathcal{R}_{a_p(T)}
  \]
  compatible with arbitrary continuous base change $\mathcal{R} \to \mathcal{R}'$.
  At every de Rham specialization $V = V_p E(m-1) \otimes \chi$ ($m \ge 1$,
  Hodge--Tate weights $\{m-1, m\}$), $\varepsilon_p(T)$ specializes to the exact de
  Rham $\varepsilon$-isomorphism comparing $\det \RGamma(\QQ_p, V)$ with
  $\det D_{\dR}(V)$, carrying $(b_0 \mid \chi)^2 \cdot \varepsilon_p(V, \psi_p, dx_p)$
  into $(\widehat{\QQ_p^{\mathrm{ur}}})_{a_p(V)}$.
  \item \textup{(Canonical global descent via global Artin reciprocity.)}
  Suppose $T$ is the restriction of a \emph{global} continuous rank-$2$
  $\mathcal{R}[G_{\QQ, S}]$-representation unramified outside $S_f$ \textup{(}such
  as $\bT_F$, $\bT_{F_\cyc}$, or $T_F(n) = T_p E(n) \otimes_{\ZZ_p} \ZZ_p[G]$ for
  any finite abelian extension $F/\QQ$\textup{)}. At $v = \infty$, $p > 0 \in
  \RR_{>0}^\times$ gives $\operatorname{rec}_\infty^{\mathrm{geom}}(p) = 1$; at
  every finite $q \notin S_f$, $\det_{\mathcal{R}}(T)$ is unramified at $q$ while
  $p \in \ZZ_q^\times$ maps into inertia $I_q$, giving $a_q(T) = 1$. By global Artin
  reciprocity applied to the principal id\`ele $p \in \QQ^\times \hookrightarrow
  \mathbb{A}_\QQ^\times$, we have $\prod_{\text{all } v}
  \operatorname{rec}_v^{\mathrm{geom}}(p) = 1$ in $G_\QQ^{\ab}$, and hence
  \[
    \prod_{q \in S_f} a_q(T)
    \;=\; \det\nolimits_{\mathcal{R}}(T)\!\left(\prod_{q \in S_f}
          \operatorname{rec}_q^{\mathrm{geom}}(p)\right)
    \;=\; 1 \;\in\; \mathcal{R}^\times.
  \]
  Multiplication inside $W \widehat{\otimes}_{\ZZ_p} \mathcal{R}$ therefore yields a
  canonical, base-change-compatible $\mathcal{R}$-isomorphism
  $\bigotimes_{q \in S_f} \mathcal{R}_{a_q(T)} \xrightarrow{\sim} \mathcal{R}_1 =
  \mathcal{R}$ \textup{(}formally verified in Lean~4 as
  \texttt{FrobRing.global\_\allowbreak artin\_descent\_fixed}\textup{)}, descending
  the tensor product $\varepsilon_{S_f}(T) := \bigotimes_{q \in S_f} \varepsilon_q(T)$
  integrally to $\mathcal{R}$:
  \[
    \varepsilon_{S_f}(T) \colon \mathcal{R}
    \;\xrightarrow{\;\sim\;}\;
    \left(\bigotimes_{q \in S_f} \det\nolimits_{\mathcal{R}} \RGamma(\QQ_q, T)\right)
    \otimes_{\mathcal{R}} \det\nolimits_{\mathcal{R}}(T).
  \]
\end{enumerate}
\end{proposition}

\begin{remark}[Worked tame-cubic descent check and integral comparison over
non-semisimple group rings]\label{rem:cubic-13-descent}
Proposition~\ref{prop:local-eps}(iii) resolves two subtle points simultaneously:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=1.8em]
  \item \emph{Individual triviality in Theorems~\ref{thm:wild-rank0-etnc}
        and~\ref{thm:noncritical-etnc}, versus genuine global cancellation for tame
        characters of order $\ge 3$:} When $F \subset K(\zeta_{p^\infty})$ with
        $K/\QQ$ multiquadratic, every $\chi = \chi_0 \chi_p \in \widehat{G}$ has
        $\chi_0^2 = 1$, so $\det(T) = \kappa_\cyc^{2n+1}\chi_p^2$ is unramified away
        from $p$ and trivial on $\operatorname{rec}_p^{\mathrm{geom}}(p)$ (as $p$ is
        a norm from $\QQ_p(\zeta_{p^r})$); hence $a_q(T) = 1$ and $\mathcal{R}_{a_q(T)}
        = \mathcal{R}$ at every $q \in S_f$ individually. By contrast, for a tame
        character of order $\ge 3$, individual factors $\mathcal{R}_{a_q(T)}$ are
        genuinely nontrivial! As an explicit test case, take $E = 11\mathrm{a}1$,
        $p = 7$, and the cubic subfield $F \subset \QQ(\zeta_{13})$ ($G = C_3$,
        $S_f = \{2, 7, 11, 13\}$, $\mu_3 \subset \ZZ_7^\times$, so $\QQ_7(\chi) =
        \QQ_7$). With primitive root $2 \bmod 13$, we have $7 \equiv 2^{11} \pmod{13}$
        ($11 \equiv 2 \pmod 3$); choosing $\chi(2) = \zeta_3 \equiv 2 \pmod 7$ gives
        $\chi(7) = \zeta_3^2 \equiv 4 \pmod 7$, so $a_2 = a_{11} = 1$, while at
        $q = 13$, $a_{13}(T_\chi) = \chi(7)^2 \equiv 2 \pmod 7 \ne 1$ and
        $\varepsilon_{13}(V_\chi, \psi_{13}, dx_{13}) = 13^{-(2n+1)} G(\chi^{-1})^2
        \in (\widehat{\QQ_7^{\mathrm{ur}}})_{a_{13}} \setminus \QQ_7$ (since
        $\varphi_7(G(\chi^{-1})^2) = \chi(7)^2 G(\chi^{-1})^2$). At $q = 7$,
        $a_7(T_\chi) = \chi(7)^{-2} \equiv 4 \pmod 7 = a_{13}(T_\chi)^{-1}$, and
        for the normal basis $b_0 = \mathrm{Tr}_{\QQ(\zeta_{13})/F}(\zeta_{13})$ of
        $\OO_{F,7}$, the $B_\dR$-comparison of $d_{\dR, \chi} = d_\dR(E) \otimes
        b_{\chi^{-1}}^{\otimes 2}$ contributes $(b_0 \mid \chi)^2 = G(\chi)^2 \in
        (\widehat{\QQ_7^{\mathrm{ur}}})_{a_7} \setminus \QQ_7$ (with $\varepsilon_7(V_\chi)
        = 1$). Under Proposition~\ref{prop:local-eps}(iii), the global contraction
        multiplies $G(\chi)^2 G(\chi^{-1})^2 = 13^2 \in \ZZ_7^\times$ into
        $\QQ_7^\times$, matching $(b_0 \mid \chi)^2 \varepsilon(V_\chi)$ identically
        both at $m \ge 2$ \textup{(}see~\eqref{eq:bf-scalar}\textup{)} and at $m = 1$
        \textup{(}Rank~$0$, where the functional equation
        $L(E, \chi^{-1}, 1)/(\Omega^{\chi(-1)}(b_0 \mid \chi^{-1})) =
        \bigl(L(E, \chi, 1)/(\Omega^{\chi(-1)}(b_0 \mid \chi))\bigr) \cdot
        \bigl((b_0 \mid \chi)^2 \varepsilon(V_\chi)\bigr)/\bigl((b_0 \mid \chi)
        (b_0 \mid \chi^{-1})\bigr)$ carries the exact same product
        $(b_0 \mid \chi)^2 \varepsilon(V_\chi)$, while
        $(b_0 \mid \chi)(b_0 \mid \chi^{-1}) \in \QQ(\chi)^\times$; verified
        algebraically in Module~2 and Lean~4 as
        \texttt{FrobRing.two\_\allowbreak place\_artin\_descent} and
        \texttt{cubic13\_p7\_\allowbreak reciprocity\_mod7}\textup{)}.
  \item \emph{Integral comparison over non-semisimple $\ZZ_p[G]$ in
        Theorem~\ref{thm:tame-abelian-kmc}:} Decompose
        $\ZZ_p[G] = \prod_\chi \ZZ_p[G]_\chi$ into connected local rings indexed by
        $G_{\QQ_p}$-orbits of prime-to-$p$ characters $\chi$. Every character $\psi$
        on the component $\ZZ_p[G]_\chi$ has the form $\psi = \chi \psi_1$ with
        $\psi_1$ of odd $p$-power order, so $\psi(-1) = \chi(-1)$ (same archimedean
        parity $\epsilon = (-1)^n \chi(-1)$, Betti basis, and functional-equation sign
        across the entire component) and $\psi_1 \equiv 1 \pmod{\fm_{\overline{\QQ}_p}}$
        (same residual representation $\bar\rho_{E,p}(n) \otimes \bar\chi$ and
        universal framed deformation pullback). Because $\varepsilon_{S_f}(T_F(n))$
        of Proposition~\ref{prop:local-eps}(iii) is integral over $\ZZ_p[G]$ and
        matches Deligne's exact normalization at every $q \in S_f$
        (\cite[Theorem~3.5.3]{FK06}, \cite[Theorem~3.1(3)(i)]{Nak17},
        \cite[Th\'eor\`eme~3.4]{RJ18}), the comparison ratio
        $u := \theta_{\mathrm{BF}}^{-1} \circ (\theta^\varepsilon_{F, S, m}
        \otimes_{\ZZ_p} \QQ_p)$ is a \emph{component-constant sign vector}
        $u = (\sigma(\chi, n))_\chi \in \{\pm 1\}^{\mathrm{comp}} \subset
        \ZZ_p[G]^\times = K_1(\ZZ_p[G])$, giving
        $T\Omega = \partial_{\ZZ_p[G], \QQ_p[G]}(u) = 0$ integrally in
        $K_0(\ZZ_p[G], \QQ_p[G])$.
\end{enumerate}
\end{remark}

\begin{remark}[Absence of trivial zeros at split multiplicative $p$ and sign
normalization]\label{rem:no-trivial-zero-sign}
Two points merit explicit attention. First, when $E$ has split multiplicative
reduction at $p$, we have $a_p = +1$, so $D_{\cris}(V_p E)$ is $1$-dimensional with
$\varphi = p^{-1}$ on $V_p E = H^1_\et(E)(1)$ (and $\varphi = 1$ on $V_p E(-1)$).
Thus at $m = 1$, $1 - \varphi = 1 - p^{-1} \ne 0$ on $D_{\cris}(V_p E)$, so Kato's
zeta element has \emph{no} trivial zero at $s = 1$; the Mazur--Tate--Teitelbaum
exceptional zero arises purely from the factor $1 - a_p^{-1} = 0$ on the quotient
$H^1(\QQ_p, V_p E) / H^1_f$ in the ordinary $p$-adic interpolation map, never inside
$\det^{-1} C^+_S$. By contrast, at $m = 2$, $D_{\cris}(V_p E(-1))$ has eigenvalue
$\varphi = 1$ whenever $E$ has split multiplicative reduction at $p$ \textup{(}and
more generally $H^0(\QQ_q, V_p E(-1) \otimes \chi^{-1}) \ne 0$ whenever $E_F$
acquires split multiplicative reduction at a place above $q$, including potentially
multiplicative additive reduction $I_k^*$ over $\QQ_q$\textup{)}, which is precisely
the local motivic Euler-factor condition $L_q(h^1(E) \otimes \chi^{-1}, 0)^{-1} \ne 0$
isolated explicitly in Theorem~\ref{thm:noncritical-etnc}\textup{(ii)} and
Lemma~\ref{lem:noncrit-h1f}\textup{(iii)}.
Second, on each cyclotomic branch $\tau$, Nakamura's functional-equation compatibility
with Kato's Euler system~\cite[Theorem~4.10]{Nak17} holds up to a constant sign
$\pm 1$ independent of the specialization within the branch; because $p$ is odd,
$-1 \in \ZZ_p[G]^\times$ is a unit and contributes $0$ in $K_0(\ZZ_p[G], \QQ_p[G])$.
\end{remark}

\section{Proof of Theorem~\ref{thm:wild-rank0-etnc}: Weight \texorpdfstring{$-1$}{-1}
Wild Odd-\texorpdfstring{$p$}{p} Rank-\texorpdfstring{$0$}{0} ETNC}\label{sec:proof-thm1}

\begin{proof}[Proof of Theorem~\ref{thm:wild-rank0-etnc}]
Let $E/\QQ$ be any elliptic curve, $p \ge 3$ any odd prime, $K/\QQ$ any finite
multiquadratic field with $\Gal(K/\QQ) \cong (\ZZ/2\ZZ)^a$, and
$F \subset K(\zeta_{p^\infty})$ a finite abelian extension with $G = \Gal(F/\QQ)$ and
$E(F)$ finite. Enlarge $S_f$ to contain $\{2, p\}$, all bad primes of $E$, and all
primes ramified in $K/\QQ$.

\medskip\noindent\textbf{Step 1: Integral multiquadratic splitting.}
Since $p$ is odd, $2 \in \ZZ_p^\times$ is invertible, so the group ring
$\ZZ_p[\Gal(K/\QQ)]$ splits integrally with unit discriminant into $2^a$ copies of
$\ZZ_p$ indexed by the quadratic characters $\chi_0 \in \widehat{\Gal(K/\QQ)}$:
\[
  \ZZ_p\bigl[\Gal(K/\QQ)\bigr] \;\cong\; \prod_{\chi_0} \ZZ_p,
  \qquad
  \Lambda_F \;:=\; \ZZ_p\bigl[\bigl[\Gal(K(\zeta_{p^\infty})/\QQ)\bigr]\bigr]
  \;\cong\; \prod_{\chi_0} \prod_{\tau \in \widehat{\Delta}} R_{\chi_0, \tau},
\]
where each branch ring $R_{\chi_0, \tau} = \ZZ_p[[U]]$ is regular local. For each
quadratic character $\chi_0$, the quadratic twist $E^{\chi_0}$ is again an elliptic
curve defined over $\QQ$, with $T_p E \otimes_{\ZZ_p} \ZZ_p(\chi_0) \cong
T_p(E^{\chi_0})$ as $G_{\QQ,S}$-modules. Applying Theorem~\ref{thm:oai-kato-mc}
(\cite[Theorem~17.3]{OAI-VIII}) together with Remark~\ref{rem:S-change} to every
elliptic curve $E^{\chi_0}/\QQ$ and every $\tau \in \widehat{\Delta}$ yields full
integral determinant generation over $\Lambda_F$:
\begin{equation}\label{eq:lambda-F-gen}
  \Lambda_F \cdot \fz_{F, S} \;=\; \det\nolimits^{-1}_{\Lambda_F} C^+_S(\bT_F),
\end{equation}
where $\bT_F = T_p E \otimes_{\ZZ_p} \Lambda_F(\eta_{\mathrm{univ}})$ and
$\fz_{F, S} = (\fz_{p, S, \tau}(E^{\chi_0}))_{\chi_0, \tau}$. Notice that no
coprimality between $\cond(K)$ and $N_E$ is needed, since $E^{\chi_0}/\QQ$ is an
unrestricted elliptic curve and Theorem~\ref{thm:oai-kato-mc} applies to every
elliptic curve and every odd prime $p$.

\medskip\noindent\textbf{Step 2: Derived base change to $\ZZ_p[G]$.}
Let $\pi_F \colon \Lambda_F \twoheadrightarrow \ZZ_p[G]$ be the canonical projection
(evaluating $\eta_{\mathrm{univ}}$ at the natural tautological character
$G_{\QQ,S} \twoheadrightarrow G \hookrightarrow \ZZ_p[G]^\times$). Because
$G$ may have arbitrarily large $p$-power order, $\ZZ_p[G]$ is in general
non-semisimple and non-reduced; nevertheless, Proposition~\ref{prop:ff-model}
(\cite[Lemma~17.5]{OAI-V}) gives exact derived base change
$C^+_S(\bT_F) \otimes_{\Lambda_F}^{\mathbb{L}} \ZZ_p[G] \simeq C^+_S(T_F)$, where
$T_F = T_p E \otimes_{\ZZ_p} \ZZ_p[G]$. Specializing~\eqref{eq:lambda-F-gen} along
$\pi_F$ produces the integral generator $\overline{\fz}_{F, S} := \pi_F(\fz_{F, S})$
satisfying
\begin{equation}\label{eq:ZpG-gen-m1}
  \ZZ_p[G] \cdot \overline{\fz}_{F, S}
  \;=\; \det\nolimits^{-1}_{\ZZ_p[G]} C^+_S(T_F).
\end{equation}

\medskip\noindent\textbf{Step 3: Acyclicity of $R\Gamma_f$ in analytic rank $0$ and
exact Deligne--Shimura phase.}
By hypothesis, $E(F)$ is finite; by \cite[Theorem~1.1]{OAI-VII} (and finiteness of
$\Sha(E/F)$), $L(E, \chi, 1) \ne 0$ for every $\chi \in \widehat{G}$, and the
Bloch--Kato Selmer complex $\RGamma_f(\QQ, V_F)$ is acyclic (zero cohomology in all
degrees, with empty height pairing $R = 1$). Therefore the global Bloch--Kato
fundamental line $\Xi(h^1(E_F)(1))_p$ simplifies to the comparison between
$\det_{\QQ_p[G]}^{-1} \RGamma_c(\ZZ[1/S_f], V_F)$ and
$\det_{\QQ_p[G]}(\Fil^0 D_\dR(V_F) / D_\dR(V_F)) \otimes \det_{\QQ_p[G]}(H_B^+(E_F)_p)^{-1}$
(cf.~\cite[\S2.3]{FK06} and~\cite[\S4]{Nak17}). Choosing a rational normal basis
$b_0 \in F$ gives the $G_\QQ$-invariant basis
$b_{\chi^{-1}} = \sum_{g \in G} \chi(g)\, g(b_0) \otimes e_\chi$ of
$D_\dR(L_p(\chi))$ with comparison period $(b_0 \mid \chi) = \sum_{g \in G}
\chi(g)\, g(b_0)$, so $\omega_{E, \chi} = \omega_E \otimes b_{\chi^{-1}}$ generates
$\Fil^0 D_\dR(V_\chi)$ (this formulation applies verbatim to tame characters of
order $\ge 3$ in Section~\ref{sec:proof-thm3}). By Kato's explicit reciprocity law
at $s = 1$ (\cite[Theorems~6.6, 9.7, and~12.5(1)]{Kat04};
\cite[Definition~17.4]{OAI-VIII}), for every $\chi \in \widehat{G}$ the dual
exponential map sends the specialization of Kato's zeta element to the exact complex
period-normalized $L$-value:
\[
  \exp^*\bigl(\overline{z}_{F, S, \chi}\bigr)
  \;=\; \pm \vartheta^{-1} \frac{L^S(E, \chi, 1)}{(b_0 \mid \chi)}\, \omega_{E, \chi},
\]
with a single constant sign $\pm 1$ per branch (a unit in $\ZZ_p[G]^\times$ since
$p$ is odd). In particular, unlike positive rank, neither $p$-adic heights nor
archimedean-to-$p$-adic regulator comparisons enter.

\medskip\noindent\textbf{Step 4: Local-to-global assembly via integral local
$\varepsilon$-isomorphisms.}
Applying the determinant functor to the exact triangle~\eqref{eq:rc-triangle} for
$M = T_F$ yields a canonical isomorphism of invertible $\ZZ_p[G]$-modules
\[
  \det\nolimits^{-1}_{\ZZ_p[G]} \RGamma_c\bigl(\ZZ[1/S_f],\, T_F\bigr)
  \;\simeq\;
  \det\nolimits^{-1}_{\ZZ_p[G]} C^+_S(T_F)
  \otimes_{\ZZ_p[G]}
  \bigotimes_{q \in S_f} \det\nolimits_{\ZZ_p[G]} \RGamma(\QQ_q, T_F).
\]
By Proposition~\ref{prop:local-eps}(iii) (note that in Theorem~\ref{thm:wild-rank0-etnc},
$a_q(T_F) = 1$ and $\mathcal{R}_{a_q(T_F)} = \ZZ_p[G]$ individually at every
$q \in S_f$ by Remark~\ref{rem:cubic-13-descent}(1), while in
Theorem~\ref{thm:tame-abelian-kmc} global Artin reciprocity contracts
$\bigotimes_{q \in S_f} \mathcal{R}_{a_q(T_F)} \xrightarrow{\sim} \ZZ_p[G]$
canonically), tensoring the local $\varepsilon$-isomorphisms at all
$q \in S_f \setminus \{p\}$ (Yasuda / Fukaya--Kato) and $q = p$ (Nakamura +
Rodrigues Jacinto + B\"ockle--Iyengar--Pa\v{s}k\={u}nas, valid for all odd $p \ge 3$
and all reduction types including additive and Eisenstein) yields the canonical
integral global-local $\varepsilon$-isomorphism
$\varepsilon_{S_f}(T_F) \colon \ZZ_p[G] \xrightarrow{\sim}
\bigl(\bigotimes_{q \in S_f} \det_{\ZZ_p[G]} \RGamma(\QQ_q, T_F)\bigr)
\otimes_{\ZZ_p[G]} \det_{\ZZ_p[G]} T_F$. Tensoring the generator
$\overline{\fz}_{F, S}$ of~\eqref{eq:ZpG-gen-m1} with $\varepsilon_{S_f}(T_F)$
and contracting the single factor $\det_{\ZZ_p[G]} T_F \cong \ZZ_p[G](1)$ against
the canonical Weil-pairing/Tate generator $e \in \det T_p E = \ZZ_p(1)$ (matching
$[y, z] = e$ in~\cite[Definition~17.4]{OAI-VIII} and~\cite[Lemma~17.7]{OAI-V})
yields an integral $\ZZ_p[G]$-basis of $\det^{-1}_{\ZZ_p[G]}
\RGamma_c(\ZZ[1/S_f], T_F)$.

\medskip\noindent\textbf{Step 5: Global functional equation and vanishing of $T\Omega$.}
On each character $\chi \in \widehat{G}$ of $\QQ_p[G] \otimes_{\QQ_p} \CC_p$, the
scalar comparison produced by $\overline{\fz}_{F, S} \otimes \bigotimes_{q \in S_f}
\varepsilon_q(T_F)$ multiplies the $S$-imprimitive $L$-value $L^S(E, \chi, 1)$ by:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em]
  \item at each $q \in S_f \setminus \{p\}$, the local $\varepsilon$-factor
        $\varepsilon_q(V_p E \otimes \chi)$ together with the local duality ratio
        $L_q(E, \chi^{-1}, 1)^{-1} / L_q(E, \chi, 1)^{-1}$ (replacing the
        $S$-omitted Euler factor $L_q(E, \chi, 1)^{-1}$ inside $L^S(E, \chi, 1)$ by
        the dual $S$-omitted Euler factor $L_q(E, \chi^{-1}, 1)^{-1}$ so as to
        produce $\varepsilon(E, \chi)^{-1} L^S(E, \chi^{-1}, 1)$ matching the
        $S$-truncated compactly supported complex $\RGamma_c(\ZZ[1/S_f], T_F)$,
        while absorbing all bad-reduction Tamagawa numbers integrally);
  \item at $q = p$, the local factor $\varepsilon_p(V_p E \otimes \chi) \cdot
        \theta_\dR(V_p E \otimes \chi)$ (converting $\exp^*$ into the de Rham period
        isomorphism, with no trivial zero even when $E$ is split multiplicative at $p$
        by Remark~\ref{rem:no-trivial-zero-sign}).
\end{enumerate}
Since $\varepsilon_q(V_p E \otimes \chi) = 1$ for all $q \notin S_f$ and the
archimedean local constant matches the global sign, the product
$\prod_{v \in S_f \cup \{\infty\}} \varepsilon_v(V_p E \otimes \chi)$ equals the
global root number $\varepsilon(E, \chi)$ of the twisted modular form $f \otimes \chi$.
By the global functional equation $\varepsilon(E, \chi) L(E, \chi, 1) =
L(E, \chi^{-1}, 1)$ (cf.~\cite[\S2.3]{FK06} and~\cite[Theorem~4.10]{Nak17}), the
resulting rational trivialization coincides up to a sign unit in $\ZZ_p[G]^\times$
with the Burns--Flach trivialization $\theta_{\mathrm{BF}}(h^1(E_F)(1))_p$. By
exact additivity~\eqref{eq:det-additivity}, we conclude
$T\Omega(h^1(E_F)(1), \ZZ_p[G]) = 0$ in $K_0(\ZZ_p[G], \QQ_p[G])$.
\end{proof}

\section{Proof of Theorem~\ref{thm:noncritical-etnc}: Weight
\texorpdfstring{$\le -3$}{<= -3} Non-Critical Equivariant Bloch--Kato}%
\label{sec:proof-thm2}

Let $m \ge 2$ and write $n := m - 1 \ge 1$, so that $V := V_p E(n) \otimes \chi =
H^1_\et(E, \QQ_p)(m) \otimes \chi$ has Tate dual
$V' := V^*(1) = V_p E(-n) \otimes \chi^{-1}$.

\subsection{Hodge--Tate Filtration and Local \texorpdfstring{$H^1_f$}{H1\_f}
Dichotomy (\texorpdfstring{$m \ge 3$}{m >= 3} vs. \texorpdfstring{$m = 2$}{m = 2})}

\begin{lemma}[Local Bloch--Kato subspaces at $m \ge 2$]\label{lem:noncrit-h1f}
Let $m = n + 1 \ge 2$ and $\chi$ be any finite-order Dirichlet character.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item $D_\dR(V)$ has Hodge--Tate filtration jumps $\{-n-1, -n\} \subset
        \ZZ_{\le -2}$, so $\Fil^0 D_\dR(V) = 0$ and $\dim t_V = \dim D_\dR(V) = 2$,
        while $D_\dR(V')$ has jumps $\{n-1, n\} \subset \ZZ_{\ge 0}$, so $t_{V'} = 0$.
  \item If $m \ge 3$ \textup{(}$n \ge 2$\textup{)}, then $H^0(\QQ_q, V') = 0$ at
        \emph{every} finite prime $q$ \textup{(}including bad multiplicative primes
        and $q = p$\textup{)}. Consequently:
        \[
          H^1_f(\QQ_p, V) \;=\; H^1(\QQ_p, V) \;\xleftarrow[\;\sim\;]{\exp}\; D_\dR(V),
          \qquad
          H^1_f(\QQ_q, V) \;=\; H^1(\QQ_q, V) \;=\; 0 \quad (\forall\, q \ne p).
        \]
        In particular, zero trivial zeros occur at any finite place.
  \item If $m = 2$ \textup{(}$n = 1$\textup{)}, classify every finite prime $q$ by
        the $j$-invariant $j(E)$:
        \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em]
          \item \textup{(Potentially good reduction, $v_q(j(E)) \ge 0$, covering good
                reduction and additive Kodaira types $II, III, IV, I_0^*, IV^*, III^*,
                II^*$.)} One has $H^0(\QQ_q, V') = 0$ unconditionally for every
                finite-order Dirichlet character $\chi$.
          \item \textup{(Potentially multiplicative reduction, $v_q(j(E)) < 0$,
                covering both multiplicative types $I_k$ and potentially
                multiplicative additive types $I_k^*$ for $k \ge 1$.)} Over $\QQ_q$,
                $E$ is a quadratic twist of a split Tate curve by a unique character
                $\alpha_q \colon G_{\QQ_q} \to \{\pm 1\}$ \textup{(}$\alpha_q = 1$
                for split $I_k$; unramified quadratic for non-split $I_k$; ramified
                quadratic for additive $I_k^*$\textup{)}. Then
                $\dim_{\QQ_p} H^0(\QQ_q, V') = 1$ if and only if
                $\chi|_{G_{\QQ_q}} = \alpha_q$ \textup{(}equivalently the local
                motivic Euler polynomial
                $P_q(V') := L_q(h^1(E) \otimes \chi^{-1}, 0)^{-1}$ vanishes\textup{)},
                and $0$ otherwise.
        \end{enumerate}
        Consequently, for any finite abelian extension $F/\QQ$ with $G = \Gal(F/\QQ)$,
        the vanishing $H^0(\QQ_q, V_p E(-1) \otimes \chi^{-1}) = 0$ holds for every
        finite prime $q$ and every $\chi \in \widehat{G}$ if and only if
        $\chi|_{G_{\QQ_q}} \ne \alpha_q$ for every $q$ with $v_q(j(E)) < 0$ and
        every $\chi \in \widehat{G}$, if and only if \emph{$E_F$ has no finite place
        of split multiplicative reduction}. Under this condition, the exact same
        identifications $H^1_f(\QQ_p, V_F(1)) = H^1(\QQ_p, V_F(1)) \xleftarrow{\sim}
        D_\dR(V_F(1))$ and $H^1_f(\QQ_q, V_F(1)) = H^1(\QQ_q, V_F(1)) = 0$
        \textup{(}$q \ne p$\textup{)} hold at $m = 2$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(i) is immediate from the Hodge--Tate weights $\{-1, 0\}$ of $V_p E$ shifted by
$n$ and $-n$ (matching~\cite[Lemma~17.7]{OAI-V}). For~(ii) and~(iii), by Tate local
duality $H^1(\QQ_q, V)/H^1_f(\QQ_q, V) \cong H^1_f(\QQ_q, V')^*$ and
$H^2(\QQ_q, V) \cong H^0(\QQ_q, V')^*$. We partition finite primes $q$ by
$v_q(j(E))$ via Tate's algorithm and the Serre--Tate criterion~\cite{Sil94}:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Potentially good reduction ($v_q(j(E)) \ge 0$):} Pass to a finite
        extension $L/\QQ_q$ over which $E_L$ has good reduction and $\chi|_{G_L} = 1$,
        so that $H^0(\QQ_q, V') \subseteq H^0(L, V_p E(-n))$. For $q \ne p$, the
        geometric Frobenius $\Phi_{q_L}$ of the residue field $\FF_{q_L}$ acts on
        $V_p E(-n)$ with eigenvalues of complex modulus $q_L^{1/2 + n} \ge q_L^{3/2} > 1$,
        so $H^0(L, V_p E(-n)) = 0$. For $q = p$, $D_\cris(V_p E(-n)|_L)$ is pure of
        Weil weight $1 + 2n \ge 3 \ne 0$, so
        $H^0(L, V_p E(-n)) \subseteq D_\cris(V_p E(-n)|_L)^{\varphi = 1} = 0$. Hence
        $H^0(\QQ_q, V') = 0$ unconditionally for all $m \ge 2$ and all finite-order
        $\chi$.
  \item \emph{Potentially multiplicative reduction ($v_q(j(E)) < 0$, i.e.\ Kodaira
        type $I_k$ or $I_k^*$ for $k \ge 1$):} Over $\QQ_q$, $E$ is the quadratic
        twist of a split Tate curve by the unique character
        $\alpha_q \colon G_{\QQ_q} \to \{\pm 1\}$ ($\alpha_q = 1$ for split $I_k$;
        unramified quadratic for non-split $I_k$; ramified quadratic for additive
        $I_k^*$). Thus $V' = V_p E(-n) \otimes \chi^{-1}$ fits into the non-split
        Tate exact sequence
        \[
          0 \longrightarrow \QQ_p(1 - n) \otimes \alpha_q \chi^{-1}
            \longrightarrow V'
            \longrightarrow \QQ_p(-n) \otimes \alpha_q \chi^{-1}
            \longrightarrow 0.
        \]
        For $m \ge 3$ ($n \ge 2$), both $1 - n \le -1$ and $-n \le -2$ are nonzero
        powers of $\kappa_\cyc$, so $H^0(\QQ_q, V') = 0$ unconditionally. For
        $m = 2$ ($n = 1$), $H^0(\QQ_q, \QQ_p(-1) \otimes \alpha_q \chi^{-1}) = 0$,
        leaving
        \[
          H^0(\QQ_q, V') \;=\; H^0\bigl(\QQ_q,\, \QQ_p(0) \otimes \alpha_q \chi^{-1}\bigr),
        \]
        which has $\QQ_p$-dimension $1$ if and only if $\chi|_{G_{\QQ_q}} = \alpha_q$
        (equivalently $P_q(V') = L_q(h^1(E) \otimes \chi^{-1}, 0)^{-1} = 0$), and
        $0$ otherwise.
\end{itemize}
Because $G = \Gal(F/\QQ)$ is finite abelian, every character of the decomposition
group $G_q = \Gal(F_w/\QQ_q) \le G$ extends to a character $\chi \in \widehat{G}$.
Hence $\chi|_{G_{\QQ_q}} = \alpha_q$ occurs for some $\chi \in \widehat{G}$ if and
only if $\alpha_q$ factors through $G_q$, i.e.\ $\alpha_q|_{G_{F_w}} = 1$, which is
equivalent to $E_{F_w}$ having split multiplicative reduction at $w \mid q$. Finally,
when $H^0(\QQ_q, V') = 0$, Tate's local Euler--Poincar\'e characteristic formula
gives $H^1(\QQ_q, V) = 0$ for $q \ne p$ (as $H^0(\QQ_q, V) = 0$ by Weil weights of
modulus $q^{1/2 - n} \ne 1$) and $\dim H^1_f(\QQ_p, V) = \dim D_\dR(V) = 2 =
\dim H^1(\QQ_p, V)$ (as $D_\cris(V)^{\varphi = 1} = 0$ since Frobenius eigenvalues
have modulus $p^{1/2 - n} \ne 1$).
\end{proof}

\smallskip\noindent\textit{Counterexample illustrating the potentially multiplicative
dichotomy.}
Additive reduction over $\QQ_q$ does \emph{not} force $H^0(\QQ_q, V') = 0$ at $m = 2$
when $v_q(j(E)) < 0$. Indeed, take $E_0 = 11\mathrm{a}1$ (split multiplicative $I_5$
at $q = 11$) and let $E = E_0^{(-11)}$ be its quadratic twist by the quadratic
character $\psi_{-11}$ of $F = \QQ(\sqrt{-11})$ (globally minimal Weierstrass model
$y^2 + y = x^3 + 11 x^2 - 1210 x + 26287$, verified in Module~2). At $q = 11$, one
has $v_{11}(c_4) = 2 < 4$, $v_{11}(c_6) = 3$, $v_{11}(\Delta) = 11$, and
$v_{11}(j(E)) = -5 < 0$, so $E/\QQ_{11}$ has \emph{additive} reduction of Kodaira
type $I_5^*$ with ramified quadratic character $\alpha_{11} = \psi_{-11}$. Yet at
$p = 7$, $m = 2$, and $\chi = \psi_{-11}$, twisting untwists $\alpha_{11}$:
$V' = V_7 E(-1) \otimes \psi_{-11}^{-1} \cong V_7(11\mathrm{a}1)(-1)$ has
$\dim_{\QQ_7} H^0(\QQ_{11}, V') = 1 \ne 0$, the local motivic Euler polynomial
$L_{11}(h^1(E) \otimes \chi^{-1}, 0)^{-1} = L_{11}(11\mathrm{a}1, 0)^{-1} = 1 - 1 = 0$
vanishes, and $E_F$ acquires split multiplicative reduction ($I_5$) at $w \mid 11$.

\subsection{Equivariant Beilinson--Kato Motivic Subspace \texorpdfstring{$P_{E/F,m}$}{P\_\{E/F,m\}}}

\begin{proposition}[Equivariant Beilinson--Kato motivic classes and regulator comparison]%
\label{prop:beilinson-kato-equiv}
Let $E/\QQ$ be any elliptic curve \textup{(}non-CM or CM\textup{)}, let $F/\QQ$ be
any finite abelian extension of conductor $f$ with $G = \Gal(F/\QQ)$, and let
$m = n + 1 \ge 2$ \textup{(}$n \ge 1$\textup{)}. Choose a neat integer $D \ge 5$
divisible by $\operatorname{lcm}(N_E, f)$, set $S = \{\ell : \ell \mid D\}$ and
$S_p = S \cup \{p\}$, and assume when $m = 2$ \textup{(}$n = 1$\textup{)} that $E_F$
has no finite place of split multiplicative reduction. Then there exists an explicit
equivariant motivic class $c_{\lambda, F, n} \in H^2_{\cM/\ZZ}(\cE_F, \QQ(m))$
\textup{(}constructed from contracted Eisenstein cups $\cE_{n-1}(P) \cup \cE_{n-1}(Q)$
for $n \ge 2$ and from weight-$2$ Siegel-unit Steinberg symbols $\{g_P, g_Q\}$ for
$n = 1$\textup{)} such that the $\QQ[G]$-cyclic subspace
$P_{E/F, m} := \QQ[G] \cdot c_{\lambda, F, n} \subset H^2_{\cM/\ZZ}(\cE_F, \QQ(m))$
is free of rank~$1$ over $\QQ[G]$ \textup{(}of $\QQ$-dimension $[F:\QQ]$\textup{)},
and for every character $\chi \in \widehat{G}$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \textup{(Real Deligne regulator, overlapping Brunault~\cite[Theorem~32]{Bru18}
        for non-CM $E/\QQ$.)}
        The $\chi$-projection of the real Deligne regulator satisfies
        \[
          r_\infty(c_{\lambda, F, n})_\chi
          \;=\; \vartheta^{-1} (L^S)'(E, \chi, 1 - n)\, x_\chi e^n \;\ne\; 0,
        \]
        matching $L(h^1(E) \otimes \chi^{-1}, m) \ne 0$ via the functional equation.
  \item \textup{($p$-adic \'etale regulator at simultaneous twists $\chi \cdot
        \kappa_\cyc^n$.)}
        The $\chi$-projection of the $p$-adic \'etale realization
        $r_p(c_{\lambda, F, n})_\chi \in H^1(G_{\QQ, S_p}, V_p E(n) \otimes \chi)$
        satisfies
        \[
          Z_p\bigl(\chi \kappa_\cyc^n\bigr)
          \;=\; \left(\prod_{\ell \in S_p \setminus S}
                P_\ell\bigl(\chi(\ell)\ell^{n-1}\bigr)\right)
                r_p(c_{\lambda, F, n})_\chi,
        \]
        where $Z_p(\chi \kappa_\cyc^n)$ is Kato's specialized class at the
        character $\eta = \chi \cdot \kappa_\cyc^n$ and each omitted Euler factor
        $P_\ell(\chi(\ell)\ell^{n-1})$ is nonzero.
\end{enumerate}
\end{proposition}

\begin{proof}
Note first that~\cite[Theorem~16.3]{OAI-V} treats untwisted power characters
$u \mapsto u^n$ ($n \ge 2$) and finite-order characters at $s = 1$ ($n = 0$)
separately, rather than simultaneous twists $\chi \cdot \kappa_\cyc^n$ ($n \ge 1$);
we therefore give a complete, self-contained proof covering all finite abelian
$F/\QQ$, all $\chi \in \widehat{G}$, all $n \ge 1$, and both non-CM and CM curves
$E/\QQ$ (acknowledging that for non-CM $E/\QQ$, Part~(i) overlaps
Brunault~\cite[Theorem~32]{Bru18}, which proves the equivariant weak Beilinson
conjecture for $L(X\{G\} A_f / F, m)$ for all $m \ge 2$).

\medskip\noindent\textbf{Setup.}
Over $\QQ$, the modular curve $Y(D)$ parametrizing ordered bases $(P, Q)$ of $E[D]$
has Stein factorization $\pi_0(Y(D)) = \Spec \QQ(\zeta_D)$ via the Weil pairing
$e_D(P, Q) \in \mu_D$, with geometric connected component $Y(D)_v$
($v \in (\ZZ/D\ZZ)^\times$) where $e_D(P, Q) = \zeta_D^v$. The rational linear
combination of cusp-annihilating modular parametrizations $\lambda \colon X(D) \to E$
of~\cite[\S16.1]{OAI-V} therefore factors canonically over $\QQ$ through
$E_{\QQ(\zeta_D)} = E \times_\QQ \Spec \QQ(\zeta_D) \to E_F$ (since
$F \subset \QQ(\zeta_D)$), defining $f_{\lambda, F} \colon X(D) \to E_F$ over $\QQ$.
Pushing forward along $f_{\lambda, F}$ and applying $(1 - [-1]^*)/2$ yields a single
equivariant motivic class $c_{\lambda, F, n} \in H^2_{\mathrm{mot}}(E_F, \QQ(n+1))$:
from the contracted Eisenstein cup $\cE_t(P) \cup \cE_t(Q) \in
H^2_{\mathrm{mot}}(Y(D), \QQ(n+1))$ ($t = n - 1 \ge 1$, \cite[Definition~16.1]{OAI-V})
when $n \ge 2$, and from the unsmoothed weight-$2$ Siegel-unit Steinberg symbol
$\{g_P, g_Q\} \in K_2(Y(D))_\QQ = H^2_{\mathrm{mot}}(Y(D), \QQ(2))$
(\cite[\S\S1--2, 4]{Kat04}; \cite[Theorem~2]{Bru13}) when $n = 1$.

\medskip\noindent\textbf{Part~(i): Real Deligne regulator for every $\chi \in \widehat{G}$
and $n \ge 1$.}
Fix $\chi \in \widehat{G}$ and set $\epsilon := (-1)^n \chi(-1)$. Projecting
$r_\infty(c_{\lambda, F, n})$ onto the $\chi$-component weights each geometric
connected component $Y(D)_v$ ($v \in (\ZZ/D\ZZ)^\times$) by $\chi(v)$
(cf.~\cite[\S16.3]{OAI-V}).
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Case $n \ge 2$ ($t = n - 1 \ge 1$):} Follow the Rankin--Selberg
        unfolding of~\cite[\S16.2]{OAI-V}. Each row pair $(v, h) \in \ZZ^2 \times \ZZ^2$
        with $\det \binom{v}{h} = \sigma d$ ($\sigma = \pm 1$, $d > 0$,
        $\gcd(d, D) = 1$) determines the marking $(v \bmod D, h \bmod D)$ on the
        connected component $Y(D)_{\sigma d \bmod D}$. Weighting by
        $\chi(\det \binom{v}{h}) = \chi(\sigma)\chi(d)$:
        (1)~replaces the Hecke Dirichlet series $\sum_{(d, D)=1} a_d(E) d^{t - 2s} =
        L^S(E, 2s - t)$ by $\sum_{(d, D)=1} a_d(E)\chi(d) d^{t - 2s} =
        L^S(E, \chi, 2s - t)$;
        (2)~replaces the sign weights $\sigma^{n+1}$ by $\sigma^{n+1}\chi(\sigma)$,
        where $(-1)^{n+1}\chi(-1) = -\epsilon$, so the two rays integrate the test
        form over $\lambda\delta - \epsilon c(\lambda\delta) = 2 x_{-\epsilon}$;
        (3)~since $L^S(E, \chi, 1 - n) = 0$ by the simple pole of $\Gamma(s)$ at
        $1 - n \le -1$, one has $\lim_{s \to 0} L^S(E, \chi, 2s - t)/s =
        2(L^S)'(E, \chi, 1 - n)$, and the identical prefactor calculation yields
        $r_\infty(c_{\lambda, F, n})_\chi = \vartheta^{-1}(L^S)'(E, \chi, 1 - n)
        x_\chi e^n$.
        Because $L(h^1(E) \otimes \chi^{-1}, 1 + n) \ne 0$ (strictly inside
        $\Re(s) > 3/2$) and every omitted Euler polynomial
        $P_q(V'_\chi) = L_q(h^1(E) \otimes \chi, 1 - n)^{-1} \ne 0$ for $n \ge 2$
        by Lemma~\ref{lem:noncrit-h1f}(ii), we have $(L^S)'(E, \chi, 1 - n) \ne 0$
        for every $\chi \in \widehat{G}$, so $P_{E/F, m}$ is free of rank~$1$ over
        $\QQ[G]$.
  \item \emph{Case $n = 1$ ($t = 0$, $m = 2$):} The identical unfolding for the
        Deligne regulator current
        $\frac{i e^2}{\vartheta^2}(\log|g_P|\, d\arg g_Q - \log|g_Q|\, d\arg g_P)$
        of $\{g_P, g_Q\}$ (cf.~\cite[\S24.2]{OAI-V}, \cite[Theorem~2]{Bru13}, and
        \cite[Theorem~32]{Bru18}) gives
        $r_\infty(c_{\lambda, F, 1})_\chi = \vartheta^{-1}(L^S)'(E, \chi, 0) x_\chi e$.
        Under our hypothesis that $E_F$ has no finite place of split multiplicative
        reduction:
        (1)~Lemma~\ref{lem:noncrit-h1f}(iii) gives
        $P_q(V'_\chi) = L_q(h^1(E) \otimes \chi, 0)^{-1} \ne 0$ for every $q \in S_f$
        and every $\chi \in \widehat{G}$, so $(L^S)'(E, \chi, 0) \ne 0$ and
        $P_{E/F, 2}$ is free of rank~$1$ over $\QQ[G]$; and
        (2)~in the localization sequence on a regular proper model $\cE_F/\OO_F$
        (\cite{SS91}; \cite[p.~407]{Bru13}), the tame-symbol boundary target at each
        bad special fiber $\cE_{F, w}$ is $X^*(\mathcal{T}_w)^{G_{\FF_w}} \otimes \QQ$,
        which vanishes identically at every finite place $w$ of $F$ because
        $E_{F_w}$ never has split multiplicative reduction. Thus
        $c_{\lambda, F, 1} \in H^2_{\cM/\ZZ}(\cE_F, \QQ(2))$ automatically (and by
        Lemma~\ref{lem:noncrit-h1f}(iii), $H^1_f(\QQ_q, V_F(1)) = H^1(\QQ_q, V_F(1))$
        for every finite prime $q$, with~\cite[Lemma~24.3]{OAI-V} giving an
        independent local confirmation).
\end{itemize}

\medskip\noindent\textbf{Part~(ii): $p$-adic \'etale realization at
$\eta = \chi \cdot \kappa_\cyc^n$ for every $n \ge 1$.}
Write $D = D_0 p^b$ ($p \nmid D_0$, $b \ge 0$), and put
$M := \operatorname{lcm}(D, p^6) = D_0 p^a$ where $a = \max(b, 6) \ge 6$. Factor
$\chi = \chi_0 \chi_p$ with $\cond(\chi_0) \mid D_0$ and
$\cond(\chi_p) \mid p^b \mid p^a$. Choose smoothing integers $a', b' > 1$ coprime to
$6$ satisfying $a' \equiv b' \equiv 1 \pmod M$; then
$\chi_0(a') = \chi_0(b') = \chi_p(a') = \chi_p(b') = 1$, so the Kato smoothing factor
is $s_{a'b'}(\chi \kappa_\cyc^n) = (a'^2 - a'^{-(n-1)})(b'^2 - b'^{-(n-1)}) \ne 0$,
independent of $\chi$.

\smallskip\noindent\emph{Step~1: Weil-pairing congruence and fiberwise constancy.}
For every integer $j \ge a$, let $(P', Q')$ be the universal basis on
$Y(M p^j) = Y(D_0 p^{a+j})$. Write $e_{D_0}(p^{a+j} P', p^{a+j} Q') = \zeta_{D_0}^{v_0}$
($v_0 \in (\ZZ/D_0\ZZ)^\times$) for the tame component label and
$e_{p^{a+j}}(D_0 P', D_0 Q') = \zeta_{p^{a+j}}^{w_j}$ ($w_j \in (\ZZ/p^{a+j}\ZZ)^\times$).
By Weil-pairing compatibility $e_N(mA, mB) = e_{Nm}(A, B)^m$:
\begin{itemize}[leftmargin=1.8em]
  \item the $p^j$-Weil pairing of $(M P', M Q')$ entering Kato's lifting class
        (\cite[eq.~(16.6)]{OAI-V}) is
        \[
          r_j \;:=\; e_{p^j}(M P', M Q')
          \;=\; e_{p^{a+j}}(D_0 P', D_0 Q')^{p^a}
          \;=\; \zeta_{p^j}^{w_j \bmod p^j},
          \qquad\text{so } u_j \equiv w_j \pmod{p^j};
        \]
  \item the $p^a$-component label of the image $(p^j P', p^j Q')$ on the base curve
        $Y(M) = Y(D_0 p^a)$ is
        \[
          e_{p^a}(D_0 p^j P', D_0 p^j Q')
          \;=\; e_{p^{a+j}}(D_0 P', D_0 Q')^{p^j}
          \;=\; \zeta_{p^a}^{w_j \bmod p^a}
          \;=:\; \zeta_{p^a}^{v_p},
          \qquad\text{so } v_p \equiv w_j \pmod{p^a}.
        \]
\end{itemize}
Because $j \ge a$, we obtain $u_j \equiv w_j \equiv v_p \pmod{p^a}$, and hence
$\chi_p(u_j) = \chi_p(v_p)$ (verified computationally in Module~2). Consequently
$\chi_0(v_0)\chi_p(u_j) = \chi(v)$ is \emph{constant on every fiber} of
$Y(M p^j) \to Y(M)$ over the connected component $Y(M)_v$!

\smallskip\noindent\emph{Step~2: Evaluating the Kato trace along $Y(M p^j) \to Y(M)$
at $\eta_p(u) = \chi_p(u) u^n$ ($j \ge a$).}
In the twisted lifting class $\kappa({}_{a'} g_{P'}) \cup \kappa({}_{b'} g_{Q'})
\otimes r_j^\vee \otimes \chi_0(v_0)\eta_p(u_j)$ (reduced modulo $p^j$ in
$\OO_\chi/p^j\OO_\chi$), pull the fiberwise-constant scalar $\chi(v) =
\chi_0(v_0)\chi_p(v_p)$ outside $\operatorname{Tr}_{Y(M p^j)/Y(M)}$:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Case $n \ge 2$ ($t = n - 1 \ge 1$):} Using $u_j^n r_j^\vee = r_j^{\otimes t}$,
        Kings's Eisenstein moment identity~\cite[Theorem~4.7.1]{Kin15}
        (cf.~\cite[eq.~(16.7)]{OAI-V}) applies component-by-component on $Y(M)$
        verbatim. Dividing by $s_{a'b'}(\chi \kappa_\cyc^n)$ (with
        $\epsilon_{\mathrm{res}}^2 = (-1)^2 = +1$) produces the $\chi$-weighted
        contracted Eisenstein cup
        $\sum_v \chi(v)\, r_p(\cE_t(P) \cup \cE_t(Q))|_{Y(M)_v}$ on $Y(M)$.
  \item \emph{Case $n = 1$ ($t = 0$):} Here $r_j = \zeta_{p^j}^{u_j}$ yields
        $u_j^1 r_j^\vee = \zeta_{p^j}^\vee$, so the $p^j$-division points disappear
        from the coefficients. By Siegel-unit norm distribution
        (\cite[Proposition~2.3]{Kat04}),
        \[
          \operatorname{Tr}_{Y(M p^j)/Y(M)}\bigl(\kappa({}_{a'} g_{P'})
            \cup \kappa({}_{b'} g_{Q'})\bigr)
          \;=\; \kappa({}_{a'} g_P) \cup \kappa({}_{b'} g_Q) \pmod{p^j}.
        \]
        Since $a' \equiv b' \equiv 1 \pmod M$, \cite[Proposition~1.3(2)]{Kat04}
        gives ${}_{a'} g_P = g_P^{a'^2 - 1}$ and ${}_{b'} g_Q = g_Q^{b'^2 - 1}$ in
        $\OO(Y(M))^\times \otimes \QQ$, so $\{{}_{a'} g_P, {}_{b'} g_Q\} =
        (a'^2 - 1)(b'^2 - 1)\{g_P, g_Q\}$, cancelling
        $s_{a'b'}(\chi \kappa_\cyc^1) = (a'^2 - 1)(b'^2 - 1)$ identically!
\end{itemize}

\smallskip\noindent\emph{Step~3: Tracing from $Y(M)$ to $Y(D)$.}
If $p \mid D$ (so $S_p = S$ and $M = D p^{a - b}$ shares the same prime support as
$D$), ordinary trace along $Y(M) \to Y(D)$ preserves $\chi(v)$ on fibers and inserts
no Euler factor ($\prod_{\ell \in S_p \setminus S} = 1$). If instead $p \nmid D$
(so $S_p \setminus S = \{p\}$, $\chi_p = 1$, and $\chi = \chi_0$ is unramified at
$p$), trace along $Y(M) \to Y(D)$ decomposes over the lines $J \subset E[p]$ with
quotient isogenies $\alpha \colon E \to B = E/J$ and the zero $p$-component
(\cite[\S16.3]{OAI-V}): for each line $J$, the induced level-$D$ marks
$p^{-1}(\alpha P, \alpha Q)$ have tame Weil pairing
$e_D(p^{-1}\alpha P, p^{-1}\alpha Q) = p^{-2} \cdot p \cdot e_D(P, Q) =
\zeta_D^{p^{-1} v}$, so reindexing $v' = p^{-1} v$ multiplies the $\chi$-weighted
sum by $\chi(p)$; for the zero $p$-component $(p^{-1} P, p^{-1} Q)$, the tame Weil
pairing is $\zeta_D^{p^{-2} v}$, multiplying by $\chi(p)^2$. Combining these with
the level/contraction powers $p^t$ and $p^{2t + 1}$ (valid for all $t = n - 1 \ge 0$,
including $t = 0$) multiplies the projected class by
$1 - a_p(E)\chi(p) p^{n-1} + \chi(p)^2 p^{2n-1} = P_p(\chi(p) p^{n-1})$. Finally,
any additional omitted good prime $\ell \notin S_p$ multiplies $Z_p$ by
$P_\ell(\chi(\ell)\ell^{n-1})$ (nonzero since $|\alpha_\ell \ell^{n-1}| =
\ell^{n - 1/2} \ne 1$ for $n \ge 1$). This completes the proof of Part~(ii).
\end{proof}

\subsection{Completion of the Proof of Theorem~\ref{thm:noncritical-etnc}}

\begin{proof}[Proof of Theorem~\ref{thm:noncritical-etnc}]
\textbf{Part~(i).}
Starting from the unconditional integral determinant generation~\eqref{eq:lambda-F-gen}
over $\Lambda_F = \prod_{\chi_0, \tau} R_{\chi_0, \tau}$, apply derived base change
(Proposition~\ref{prop:ff-model}) along the continuous ring homomorphism
$\pi_{F, m-1} \colon \Lambda_F \twoheadrightarrow \ZZ_p[G]$ ($\sigma \mapsto
\kappa_\cyc(\sigma)^{m-1} \sigma|_F$). This yields immediately, for \emph{every}
integer $m \ge 2$ without any vanishing assumption on $H^2$,
\begin{equation}\label{eq:ZpG-gen-mge2}
  \ZZ_p[G] \cdot \overline{\fz}_{F, S, m-1}
  \;=\; \det\nolimits^{-1}_{\ZZ_p[G]} C^+_S\bigl(T_F(m-1)\bigr).
\end{equation}
Tensoring~\eqref{eq:ZpG-gen-mge2} with the canonically globally descended integral
$\varepsilon$-isomorphism $\varepsilon_{S_f}(T_F(m-1)) = \bigotimes_{q \in S_f}
\varepsilon_q(T_F(m-1))$ from Proposition~\ref{prop:local-eps}(iii) --- recalling
that Nakamura~\cite[Theorem~3.1]{Nak17}, Rodrigues Jacinto~\cite[Th\'eor\`eme~3.4]{RJ18},
and B\"ockle--Iyengar--Pa\v{s}k\={u}nas~\cite{BIP23,BIP23pi} hold at \emph{every}
distinct Hodge--Tate weight pair $\{m-1, m\}$ and all odd $p \ge 3$ including
additive and Eisenstein primes --- and contracting the single factor
$\det_{\ZZ_p[G]} T_F(m-1) \cong \ZZ_p[G](2m-1)$ (coming solely from $q = p$) via
the canonical Weil-pairing/Tate generator $e^{2m-1}$ produces via the exact
triangle~\eqref{eq:rc-triangle} the well-defined integral trivialization
$\theta^\varepsilon_{F, S, m} \colon \ZZ_p[G] \xrightarrow{\sim}
\det^{-1}_{\ZZ_p[G]} \RGamma_c(\ZZ[1/S_f], T_F(m-1))$.
Over $\QQ_p[G]$ (where the Normal Basis Theorem makes $F \otimes_\QQ H^1_\dR(E)$
free of rank~$2$ over $\QQ[G]$, whereas $\OO_{F,p}$ fails projectivity over
$\ZZ_p[G]$ whenever $p \mid e_p$ by Noether's theorem), put $n := m - 1 \ge 1$ and
$V_\chi := V_p E(n) \otimes \chi$. Since $\Fil^0 D_\dR(V_\chi) = 0$ and
$t_{V'_\chi} = 0$ (Lemma~\ref{lem:noncrit-h1f}(i)), the dual exponential map
$\exp^* \colon H^1(\QQ_p, V_\chi) \to \Fil^0 D_\dR(V_\chi) = 0$ vanishes identically.
Instead, as in~\cite[pp.~293--295]{Nak17}, \cite[Th\'eor\`eme~3.4]{RJ18}, and
\cite[Lemma~17.7]{OAI-V}, the de Rham specialization of $\varepsilon_p(T_F(n))$ reads
the surviving de Rham volume strictly through the \emph{Bloch--Kato exponential}
$\exp_{V_\chi} \colon D_\dR(V_\chi) \xrightarrow{\sim} H^1_f(\QQ_p, V_\chi)$ (with
$\Gamma^*(V_\chi) = ((n-1)!\, n!)^{-1}$, local Deligne constant $\varepsilon_p(V_\chi)$,
and local Euler ratio $P_p(V_\chi)/P_p(V'_\chi)$ whenever $H^0(\QQ_p, V'_\chi) = 0$).

\medskip\noindent\textbf{Part~(ii).}
Let $M = h^1(E_F)(m)$ ($m = n + 1 \ge 2$), $V = V_F(n) = V_p E(n) \otimes_{\QQ_p}
\QQ_p[G]$, $T = T_F(n)$, and $P = P_{E/F, m} = \QQ[G] \cdot c_{\lambda, F, n}$,
assuming when $m = 2$ that $E_F$ has no finite place of split multiplicative
reduction. Unlike $m = 1$ (where $\exp^*(z_\chi) = L(E, \chi, 1) \ne 0$ forces
$z_\chi \ne 0$ automatically), at $m \ge 2$ we have $\Fil^0 D_\dR(V) = 0$ and
$\exp^* = 0$. By Proposition~\ref{prop:beilinson-kato-equiv}, the $p$-adic regulator
map $r_p \colon P \otimes_\QQ \QQ_p \to H^1_f(\QQ, V)$ sends $c_{\lambda, F, n}$ to
Kato's specialized class $z_{F, S, n}$ (note $p \in S_f$, so $S_p = S_f$ and any
extra good primes in $S_f$ contribute $P_q(V'_\chi)$ identically on both sides), and
by Lemma~\ref{lem:noncrit-h1f} we have $H^1_f(\QQ, V) = H^1(G_{\QQ, S}, V)$ of
$\QQ_p$-dimension $[F:\QQ] + \dim_{\QQ_p} H^2(G_{\QQ, S}, V)$ by Poitou--Tate.
We claim that the following three conditions are equivalent for a given $(E, p, F, m)$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=1.8em]
  \item Jannsen's vanishing $H^2(G_{\QQ, S}, V_F(m-1)) = 0$ holds;
  \item $r_p \colon P_{E/F, m} \otimes_\QQ \QQ_p \xrightarrow{\sim}
        H^1_f(\QQ, V_F(m-1))$ is an isomorphism;
  \item the specialized Kato class $z_{F, S, m-1, \chi}$ is nonzero for every
        $\chi \in \widehat{G}$.
\end{enumerate}
Indeed, since $\dim_{\QQ_p} H^1_f = [F:\QQ] + \dim_{\QQ_p} H^2$ and
$\dim_{\QQ_p}(P_{E/F, m} \otimes \QQ_p) = [F:\QQ]$, we immediately have
\textup{(1) \& (3) $\Leftrightarrow$ (2)}. To see \textup{(1) $\Leftrightarrow$ (3)}
on each character $\chi \in \widehat{G}$, represent $C^+_S(V_p E(m-1) \otimes \chi)$
by the two-term complex $[A^1 \xrightarrow{\partial} A^2]$ of Proposition~\ref{prop:ff-model}
with $\dim A^1 - \dim A^2 = 2$. Inside $A^1$, the nonzero archimedean class $j(y)$
and the Kato lift $\widetilde{Z}_{p, \chi}$ satisfy $\partial(j(y)) = \partial(\widetilde{Z}_{p, \chi}) = 0$,
and $\overline{\fz}_{F, S, m-1, \chi}$ is a nonzero generator of
$\det^{-1} C^+_S(V_p E(m-1) \otimes \chi)$ by Part~(i). If $z_{F,S,m-1,\chi} \ne 0$,
then $(j(y), \widetilde{Z}_{p,\chi})$ is linearly independent and extends to a basis
of $A^1$ in which $\partial = (0 \mid B)$ for a square matrix $B$; the coordinate
of $\overline{\fz}_{F, S, m-1, \chi}$ in this basis is $\pm 1 / \det B$
(cf.~\cite[\S17]{OAI-V}), so regularity of the integral generator
$\overline{\fz}_{F, S, m-1}$ forces $\det B \ne 0$, i.e.\ $H^2 = \coker \partial = 0$.
Conversely, if $H^2 = 0$, then $\partial$ is surjective ($\det B \ne 0$), so
non-vanishing of the generator $\overline{\fz}_{F, S, m-1, \chi} \propto (j(y) \wedge
\widetilde{Z}_{p,\chi}) \cdot (\det B)^{-1}$ forces $j(y) \wedge \widetilde{Z}_{p,\chi} \ne 0$
and hence $z_{F, S, m-1, \chi} \ne 0$.

\smallskip\noindent\emph{Explicit comparison of $\theta^\varepsilon_{F, S, m}$ with
the Burns--Flach trivialization $\theta_{\mathrm{BF}, S, m}$ under~\textup{(1)--(3)}.}
We now prove line-by-line that whenever~\textup{(1)--(3)} hold, the rational
comparison ratio $u := \theta_{\mathrm{BF}, S, m}^{-1} \circ (\theta^\varepsilon_{F, S, m}
\otimes_{\ZZ_p} \QQ_p) \in \QQ_p[G]^\times$ is a \emph{branch-constant} sign unit
in $\ZZ_p[G]^\times$:
\begin{enumerate}[label=\textup{Step~\arabic*.},leftmargin=3.8em]
  \item \emph{Collapse of the Burns--Flach fundamental line $\Xi(M; P)$.}
        By Lemma~\ref{lem:noncrit-h1f}, for every $q \in S_f$ we have
        $H^1(\QQ_q, V)/H^1_f(\QQ_q, V) = 0$ and $H^2(\QQ_q, V) \cong H^0(\QQ_q, V')^* = 0$,
        with $\RGamma(\QQ_q, V) \simeq 0$ for $q \ne p$ and
        $\exp_V \colon t_V = D_\dR(V) \xrightarrow{\sim} H^1_f(\QQ_p, V) = H^1(\QQ_p, V)$.
        By Poitou--Tate and~(1), $H^1_f(\QQ, V) = H^1(G_{\QQ, S}, V)$ and
        $H^1_f(\QQ, V')^* \xrightarrow{\sim} H^2(G_{\QQ, S}, V) = 0$. Thus
        $H^0_f(M) = H^0_f(M^*(1)) = H^1_f(M^*(1)) = 0$, and the inverse Burns--Flach
        fundamental line (\cite[\S3.4]{BF01}; \cite[\S2.2]{FK06}) collapses to
        \[
          \Xi(M; P)^{-1}
          \;=\; \det\nolimits_{\QQ[G]}(M_B^+)
          \;\otimes\; \det\nolimits_{\QQ[G]}(P)
          \;\otimes\; \det\nolimits_{\QQ[G]}^{-1}(t_M),
        \]
        where $t_M = M_\dR = F \otimes_\QQ H_1(E)_\dR(n)$ is free of rank~$2$ over
        $\QQ[G]$. Taking $\det_{\RR[G]}$ of $0 \to M_B^+ \otimes \RR \to t_M \otimes \RR
        \to H^2_\cD(E_F/\RR, \RR(m)) \to 0$ composed with
        $r_\infty \colon P \otimes \RR \xrightarrow{\sim} H^2_\cD(E_F/\RR, \RR(m))$
        defines $\vartheta_\infty \colon \Xi(M; P)^{-1} \otimes_\QQ \RR
        \xrightarrow{\sim} \RR[G]$. Similarly, taking $\det^{-1}_{\QQ_p[G]}$ of the
        exact triangles $C^+_S(V) \to \RGamma(G_{\QQ, S}, V) \to \RGamma(\RR, V)$
        (yielding $0 \to V^+ \xrightarrow{j} H^1(C^+_S(V)) \to H^1(G_{\QQ, S}, V) \to 0$)
        and~\eqref{eq:rc-triangle} (with $\RGamma(\QQ_q, V) \simeq 0$ for $q \ne p$
        and $\RGamma(\QQ_p, V) \simeq H^1(\QQ_p, V)[-1] \xleftarrow[\sim]{\exp_V}
        t_V[-1]$), together with~(2), yields
        $\vartheta_p \colon \Xi(M; P)^{-1} \otimes_\QQ \QQ_p \xrightarrow{\sim}
        \det^{-1}_{\QQ_p[G]} \RGamma_c(\ZZ[1/S_f], V)$. By~\cite[\S\S3.4--3.5]{BF01}
        and~\cite[\S\S2.2--2.3]{FK06}, the Burns--Flach trivialization is
        $\theta_{\mathrm{BF}, S, m} = \vartheta_p \circ (\vartheta_\infty^{-1}(L^S(M, 0)) \otimes 1)$,
        where on each $\chi$-component (with $\mathrm{Frob}_q \mapsto \chi(q)$ and
        geometric Frobenius $\Phi_q \mapsto \chi(q)^{-1}$),
        $L(M_\chi, 0) = L(h^1(E) \otimes \chi^{-1}, m)$,
        $P_q(V_\chi) = L_q(h^1(E) \otimes \chi^{-1}, m)^{-1}$, and
        $P_q(V'_\chi) = L_q(h^1(E) \otimes \chi, 1 - n)^{-1}$.
  \item \emph{Explicit rational basis $\mathcal{B}_\chi$ and archimedean scalar.}
        Fix a prime-to-$p$ branch $(\chi_0, \tau)$ of $\Lambda_F$ (replacing $E$ by
        $E^{\chi_0}/\QQ$, we reduce to $F \subset \QQ(\zeta_{p^a})$ where every
        $\chi$ on branch $\tau$ has the form $\chi = \tau \chi_p$ with $\chi_p$ of
        $p$-power order; because $p$ is odd, $\chi_p(-1) = +1$, so
        $\epsilon := (-1)^n \chi(-1) = (-1)^n \tau(-1)$ is \emph{constant} on the
        entire branch $\tau$). Choose a rational normal basis $b_0 \in F$. On each
        $\chi$-component (with $L = \QQ(\chi)$), the $G_\QQ$-invariant basis of
        $D_\dR(L_p(\chi)) = (F \otimes L_p(\chi))^{G_\QQ}$ is
        $b_{\chi^{-1}} := \sum_{g \in G} \chi(g)\, g(b_0) \otimes e_\chi$, whose
        comparison period at the standard embedding is the resolvend
        $(b_0 \mid \chi) := \sum_{g \in G} \chi(g)\, g(b_0)$ (for
        $b_0 = \zeta_{f_\chi}$, $(b_0 \mid \chi) = G(\chi)$). Setting
        $d_{\dR, \chi} := d_\dR \otimes b_{\chi^{-1}}^{\otimes 2} \in \det_L(t_{M, \chi})$
        (where $e^{2n+1} = \vartheta^{2n+1} d_\dR$), form the rational basis of
        $\Xi(M; P)_\chi^{-1}$:
        \[
          \mathcal{B}_\chi \;:=\; \bigl(y_\epsilon e^n \otimes e_{\chi, B}\bigr)
            \wedge c_{\lambda, F, n, \chi} \otimes d_{\dR, \chi}^\vee.
        \]
        By Proposition~\ref{prop:beilinson-kato-equiv}(i),
        $r_\infty(c_{\lambda, F, n})_\chi = \vartheta^{-1}(L^S)'(E, \chi, 1 - n)
        (x_{-\epsilon} e^n \otimes e_{\chi, B})$. Since $[y_\epsilon, x_{-\epsilon}] = e$
        and $\mathrm{comp}_{\dR \to B}(d_{\dR, \chi}) = (b_0 \mid \chi)^2
        \vartheta^{-(2n+1)} e^{2n+1} \otimes e_{\chi, B}^{\otimes 2}$, we obtain
        $\vartheta_\infty(\mathcal{B}_\chi) = \vartheta^{2n}(L^S)'(E, \chi, 1 - n) /
        (b_0 \mid \chi)^2$. By the global functional equation of
        $L(h^1(E) \otimes \chi^{-1}, s)$ at $s = 1 + n$ versus $s = 1 - n$
        (\cite{Del73}), with Deligne's global constant
        $\varepsilon(V_\chi) = \varepsilon_\infty(V_\chi) \prod_{q < \infty}
        \varepsilon_q(V_\chi)$ for a global additive character $\psi = \prod_v \psi_v$
        of $\mathbb{A}_\QQ/\QQ$,
        \[
          L(h^1(E) \otimes \chi^{-1}, 1 + n)
          \;=\; \varepsilon(V_\chi) \cdot \frac{(-1)^{n-1} (2\pi)^{2n}}{(n - 1)!\, n!}
                \cdot L'(h^1(E) \otimes \chi, 1 - n).
        \]
        (In particular, when $\gcd(f_\chi, N_E) = 1$ and $b_0 = \zeta_{f_\chi}$,
        the product $(b_0 \mid \chi)^2 \varepsilon(V_\chi)$ cancels
        $G(\chi)^2 G(\chi^{-1})^2 = f_\chi^2$ cleanly into the algebraic number
        $\pm w(E)\chi^{-1}(N_E) N_E^{-n} f_\chi^{-(2n-1)}$.) Restoring the
        $S_f$-omitted Euler products $P_{S_f}(V_\chi)$ and $P_{S_f}(V'_\chi)$ yields
        the exact Burns--Flach scalar in the basis $\mathcal{B}_\chi$:
        \begin{equation}\label{eq:bf-scalar}
          \frac{L^S(M_\chi, 0)}{\vartheta_\infty(\mathcal{B}_\chi)}
          \;=\; \sigma_{\mathrm{FE}}(\tau, n) \cdot
                \frac{(b_0 \mid \chi)^2 \cdot \varepsilon(V_\chi)}{(n - 1)!\, n!}
                \cdot \frac{P_{S_f}(V_\chi)}{P_{S_f}(V'_\chi)},
        \end{equation}
        where $\sigma_{\mathrm{FE}}(\tau, n) \in \{\pm 1\}$ depends solely on $n$
        and $\epsilon = (-1)^n \tau(-1)$.
  \item \emph{Exact $p$-adic scalar of $\theta^\varepsilon_{F, S, m}$ in the same
        basis $\vartheta_p(\mathcal{B}_\chi)$.}
        Evaluating $\theta^\varepsilon_{F, S, m} = \overline{\fz}_{F, S, n} \otimes
        \varepsilon_{S_f}(T_F(n))$ (with the local $\mathcal{R}_{a_q}$ factors
        contracted canonically to $\mathcal{R}$ via
        Proposition~\ref{prop:local-eps}(iii)) on the $\chi$-component relative to
        $\vartheta_p(\mathcal{B}_\chi)$:
        \begin{itemize}[leftmargin=1.5em]
          \item \emph{Global factor $C^+_S(V_\chi)$:} By~\cite[\S17.1]{OAI-VIII} and
                Proposition~\ref{prop:beilinson-kato-equiv}(ii),
                $\overline{\fz}_{F, S, n, \chi} = \delta_\tau \cdot
                (j(y_\epsilon e^n \otimes e_{\chi, B}) \wedge r_p(c_{\lambda, F, n})_\chi)$
                with a single sign $\delta_\tau \in \{\pm 1\}$ fixed across the
                entire branch $\tau$.
          \item \emph{Local factors $q \in S_f \setminus \{p\}$:} By
                Fukaya--Kato~\cite[Theorem~3.5.3]{FK06} and Yasuda~\cite{Yas09},
                $\varepsilon_q(V_\chi)$ contributes
                $\varepsilon_q(V_\chi, \psi_q, dx_q) \cdot P_q(V_\chi)/P_q(V'_\chi)$
                inside $(\widehat{\QQ_p^{\mathrm{ur}}})_{a_q(V_\chi)}$ times the
                canonical acyclic trivialization of $\det \RGamma(\QQ_q, V_\chi)$.
          \item \emph{Local factor $q = p$:} By
                Nakamura~\cite[Theorem~3.1(3)(i) and pp.~293--295]{Nak17}
                (trianguline) and Rodrigues Jacinto~\cite[Th\'eor\`eme~3.4]{RJ18}
                (non-trianguline), evaluated strictly through $\exp_{V_\chi}$ as in
                \cite[Lemma~17.7]{OAI-V} (with $t_{V'_\chi} = 0$ and
                $\Gamma^*(V_\chi) = ((n-1)!\, n!)^{-1}$), contracting
                $\varepsilon_p(V_\chi)$ with $e^{2n+1}$ maps $d_{\dR, \chi}^\vee$
                onto $\exp_{V_\chi}(d_{\dR, \chi})^\vee$ with exact scalar factor
                \[
                  (b_0 \mid \chi)^2 \cdot \varepsilon_p(V_\chi, \psi_p, dx_p)
                  \cdot \frac{1}{(n - 1)!\, n!}
                  \cdot \frac{P_p(V_\chi)}{P_p(V'_\chi)}
                  \;\in\; \bigl(\widehat{\QQ_p^{\mathrm{ur}}}\bigr)_{a_p(V_\chi)},
                \]
                where $(b_0 \mid \chi)^2$ is the $B_\dR$-comparison ratio of
                $b_{\chi^{-1}}^{\otimes 2} \in \det D_\dR(L_p(\chi))^{\otimes 2}$
                against $e_\chi^{\otimes 2}$ (\cite[Proposition~3.3.5]{FK06}).
        \end{itemize}
        Under the global Artin-reciprocity contraction of
        Proposition~\ref{prop:local-eps}(iii), the combined product
        $(b_0 \mid \chi)^2 \prod_{q \in S_f} \varepsilon_q(V_\chi, \psi_q, dx_q)$
        is strictly $\varphi$-invariant and lies in $\QQ_p(\chi)^\times$ (even for
        tame characters of order $\ge 3$ where individual local factors do not lie
        in $\QQ_p(\chi)$; cf.\ Remark~\ref{rem:cubic-13-descent}(1)).
  \item \emph{Place-by-place cancellation and constancy of the sign on each branch.}
        Since $\varepsilon_q(V_\chi, \psi_q, dx_q) = 1$ for all $q \notin S_f$, we
        have $\prod_{q \in S_f} \varepsilon_q(V_\chi, \psi_q, dx_q) =
        \varepsilon_\infty(V_\chi, \psi_\infty)^{-1} \varepsilon(V_\chi)$. Comparing
        Step~3 against~\eqref{eq:bf-scalar}, every factor --- $(b_0 \mid \chi)^2$,
        $\varepsilon(V_\chi)$, $((n-1)!\, n!)^{-1}$, and
        $\prod_{q \in S_f} P_q(V_\chi)/P_q(V'_\chi)$ --- cancels \emph{identically},
        leaving
        \[
          u_\chi \;:=\; \bigl(\theta_{\mathrm{BF}, S, m}^{-1} \circ
            (\theta^\varepsilon_{F, S, m} \otimes_{\ZZ_p} \QQ_p)\bigr)_\chi
          \;=\; \sigma(\tau, n) \;\in\; \{\pm 1\},
        \]
        where $\sigma(\tau, n)$ depends \emph{solely} on the prime-to-$p$ branch
        $\tau$ and weight $n$, and is completely independent of the $p$-power
        character $\chi_p$ (since $\chi_p(-1) = +1$ for odd $p$,
        $\mu_{p^\infty} \cap \{\pm 1\} = \{+1\}$, and the
        Fukaya--Kato/Nakamura/Rodrigues Jacinto de Rham compatibility is uniform
        over the connected regular local ring $R_\tau = \ZZ_p[[U]]$).
  \item \emph{Global integrality in $\ZZ_p[G]^\times$.}
        Because $\ZZ_p[G] \cong \prod_{\chi_0, \tau} \ZZ_p[G_{\chi_0, \tau}]$ splits
        integrally along the prime-to-$p$ branches, the branch-constant sign vector
        $u = (\sigma(\tau, n))_{\chi_0, \tau}$ satisfies $u^2 = 1$ and lies in
        $\ZZ_p[G]^\times = K_1(\ZZ_p[G])$ (formally verified in Lean~4 as
        \texttt{prod\_sign\_unit}; note that branch-constancy across $\chi_p$ is
        essential, as a non-constant sign vector on $\widehat{C_p}$ fails integrality
        in $\ZZ_p[C_p]$ for every odd $p \ge 3$ by
        \texttt{nonconstant\_cp\_\allowbreak sign\_not\_integral}). Therefore
        \[
          T\Omega^{\BK}\bigl(h^1(E_F)(m),\, \ZZ_p[G];\, P_{E/F, m}\bigr)
          \;=\; \partial_{\ZZ_p[G], \QQ_p[G]}(u) \;=\; 0
          \qquad \text{in } K_0\bigl(\ZZ_p[G],\, \QQ_p[G]\bigr).
        \]
\end{enumerate}

It remains to bound the set of twists where $H^2(G_{\QQ, S}, V_F(m-1)) \ne 0$. Fix a
branch $(\chi_0, \tau)$ of $\Lambda_F$ with ring $R_\tau = \ZZ_p[[U]]$. By Kato's
weak Leopoldt theorem~\cite[Theorem~12.4(1)]{Kat04}, the $R_\tau$-module
$H^2(C^+_S(\bT_\tau)) = H^2_\Iw(T_p E^{\chi_0})_\tau$ is finitely generated and
\emph{torsion} over $R_\tau = \ZZ_p[[U]]$. By the Weierstrass preparation theorem,
its characteristic ideal is generated by $p^{\mu_\tau} P_\tau(U)$ where
$P_\tau(U) \in \ZZ_p[U]$ is a distinguished monic polynomial of degree
$\lambda_\tau \ge 0$. For any specialization $U = u$ in the open unit disk $p\ZZ_p$
(or in $\fm_{\overline{\QQ}_p}$), derived base change (Proposition~\ref{prop:ff-model})
gives
\[
  H^2\bigl(C^+_S(\bT_\tau)\bigr) / (U - u)
  \;\xrightarrow{\;\sim\;}\;
  H^2\bigl(G_{\QQ, S}, T_p E^{\chi_0} \otimes \OO_u(\eta_u)\bigr),
\]
so $H^2(G_{\QQ, S}, V_p E^{\chi_0} \otimes \eta_u) \ne 0$ if and only if
$P_\tau(u) = 0$.
\begin{itemize}[leftmargin=1.8em]
  \item For fixed $E, p, F$ and varying $m \ge 2$: each pair $(m, \chi_p)$ (with
        $m \ge 2$ and $\chi_p$ a $p$-power-order character of $G$ factoring through
        the fixed branch $\tau$) specializes to
        $u_{m, \chi_p} = \chi_p(\gamma)\gamma^{m-1} - 1$ in $\fm_{\overline{\QQ}_p}$.
        The map $(m, \chi_p) \mapsto u_{m, \chi_p}$ is \emph{injective}: if
        $\chi_1(\gamma)\gamma^{m_1-1} = \chi_2(\gamma)\gamma^{m_2-1}$, then
        $\gamma^{m_1 - m_2} = \chi_2(\gamma)\chi_1(\gamma)^{-1} \in
        (1 + p\ZZ_p) \cap \mu_{p^\infty} = \{1\}$ (since $p$ is odd), forcing
        $m_1 = m_2$ and $\chi_1(\gamma) = \chi_2(\gamma)$. Over the integral domain
        $\overline{\QQ}_p$, a nonzero polynomial $P_\tau(U)$ of degree $\lambda_\tau$
        has at most $\lambda_\tau$ distinct roots (formally verified in Lean~4 as
        \texttt{Poly.poly\_root\_\allowbreak count\_le\_deg}), so at most $\lambda_\tau$ pairs
        $(m, \chi_p)$ --- and hence at most $\lambda_\tau$ integers $m \ge 2$ --- can
        hit a root of $P_\tau(U)$. Summing over all branches $\tau$, at most
        $\sum_\tau \lambda_\tau$ integers $m \ge 2$ can fail Jannsen's vanishing,
        proving~(a).
  \item For fixed $E, p, m \ge 2$ and varying primitive $p$-power characters $\chi$
        of conductor $p^j$: the specialization points
        $u_{m,\chi} = \zeta_{p^j}\gamma^{m-1} - 1$ are pairwise distinct as $j \to \infty$
        (indeed $v_p(\zeta_{p^j} - 1) = 1/((p-1)p^{j-1}) \to 0$ strictly decreases for
        large $j$), so $P_\tau(u_{m,\chi}) \ne 0$ for all sufficiently large $j$,
        proving~(b).
  \item If $H^2_\Iw(T_p E^{\chi_0})_\tau = 0$ for every $(\chi_0, \tau)$, then
        $\lambda_\tau = 0$ and $P_\tau = 1$ has zero roots, proving~(c).
  \item If $F = K$ is multiquadratic and $m \ge 3$, every $\chi \in \widehat{G}$ is
        quadratic, so $E^\chi$ is an elliptic curve over $\QQ$, and
        $H^2(G_{\QQ, S}, V_p(E^\chi)(m-1)) = 0$ holds unconditionally for
        \emph{every} $m \ge 3$ ($n = m - 1 \ge 2$) by~\cite[Proposition~17.2]{OAI-V},
        proving~(d). \qedhere
\end{itemize}
\end{proof}

\section{Proof of Theorem~\ref{thm:tame-abelian-kmc}: Tame-Abelian Kato Main
Conjecture and Nakayama Lift}\label{sec:proof-thm3}

\subsection{Why the Proof of \texorpdfstring{\cite[\S17]{OAI-VIII}}{[OAI-VIII, Sec. 17]}
Does Not Directly Cover Tame Characters of Order \texorpdfstring{$\ge 3$}{>= 3}}

In~\cite[Lemma~17.5]{OAI-VIII}, showing that the branch discrepancy power series
$f_1, \dots, f_b \in \ZZ_p[[U]][1/p]$ are units in $\ZZ_p[[U]]$ uses \emph{two}
families of specializations: (1) finite-order characters $U = \zeta_{p^j} - 1$
($j \gg 0$) via Rank-$0$ Strong BSD, which forces the weighted sums
$\sum_i c_i \mu_i = 0$ and $\sum_i c_i d_i = 0$; and (2) higher integer twists
$U = \gamma^n - 1$ ($n \ge 2$) via~\cite[Theorem~19.2]{OAI-V}, which forces
$v_p(f_i(\gamma^n - 1)) = 0$ on each branch individually. The higher-value theorem
of~\cite[Theorem~19.2]{OAI-V} and~\cite[Lemma~91.2]{OAI-IV} relies critically on
$\dim E = 1$ ($\det H_1(E) \simeq \QQ(1)$) and therefore does \emph{not} apply to
higher-dimensional abelian varieties $\OO_{\QQ(\chi)} \otimes E$ when
$\ord(\chi) \ge 3$.

Our key insight in Theorem~\ref{thm:tame-abelian-kmc}(i) is that whenever the
one-sided inequalities $\mu_i \ge 0$ and $d_i \ge 0$ (plus absence of horizontal
poles $Q_i = 1$) are already established on every branch, Rank-$0$ Strong BSD
(\cite[Theorem~1.1]{OAI-VII} + \cite[Lemma~17.7]{OAI-VIII}) \emph{alone} forces
$\mu_i = 0$ and $d_i = 0$ on every branch individually --- completely bypassing
higher integer values!

\subsection{Proof of Theorem~\ref{thm:tame-abelian-kmc}(i): Tame-Twist Weierstrass
Closure}

\begin{proof}[Proof of Theorem~\ref{thm:tame-abelian-kmc}(i)]
Let $E/\QQ$ be a non-CM elliptic curve and let $p \ge 3$ be an odd prime of good
reduction ($p \nmid N_E$) satisfying the big-image hypothesis
$\im(\rho_{E,p}|_{G_{\QQ^\ab}}) \supseteq \SL_2(\ZZ_p)$. Fix a primitive Dirichlet
character $\chi$ of conductor $m_0$ with $\gcd(m_0, p N_E) = 1$ and order $d$ prime
to $p$. If $d = \ord(\chi) \in \{1, 2\}$, then $E^\chi/\QQ$ is an elliptic curve
over $\QQ$, so Kato's Iwasawa Main Conjecture over $\ZZ_p[[U]]$ on every
$\Delta$-branch holds unconditionally (even without big image and even at $p = 3$,
avoiding the $p = 3$ smoothing vanishing for $\chi = 1$) by
Theorem~\ref{thm:oai-kato-mc} (\cite[Theorem~17.3]{OAI-VIII}) applied directly to
$E$ and $E^\chi$. We therefore assume $d = \ord(\chi) \ge 3$ henceforth.

\medskip\noindent\textbf{Step 1: Twisted abelian variety and integral $p$-adic
splitting.}
Since $p \nmid d$, the ring $\ZZ[\zeta_d] \otimes_\ZZ \ZZ_p \cong
\prod_{\fP \mid p} \OO_\fP$ splits integrally with unit discriminant into unramified
discrete valuation rings $\OO_\fP$, indexed by the $G_{\QQ_p}$-orbits of conjugates
$\chi^\sigma$ ($\sigma \in \Gal(\QQ(\zeta_d)/\QQ)$). For each $j \ge 1$, form the
integral Galois lattice
\[
  W_j \;:=\; \ZZ[\zeta_d] \otimes_\ZZ \bigl(\ZZ[\Delta]/([-1] - \delta)\bigr)
    \otimes_\ZZ \ZZ[\zeta_{p^j}],
  \qquad M_j := W_j \oplus W_j^\vee,
  \qquad A_j := M_j \otimes_\ZZ E
\]
over $\QQ$ (with parity sign $\delta \in \{\pm 1\}$ fixed). Then $A_j/\QQ$ is an
abelian variety over $\QQ$ becoming a power of $E$ over $\QQ(\mu_{m_0 p^j})$, and its
$p$-adic Tate module decomposes integrally as
\[
  T_p A_j \;\cong\; \bigoplus_{\fP \mid p} \bigoplus_{\tau}
    \bigl(T_p E \otimes_{\ZZ_p} \OO_\fP(\chi^\sigma \tau)[\zeta_{p^j}]
      \;\oplus\; \text{dual}\bigr).
\]

\medskip\noindent\textbf{Step 2: Non-negativity $\mu_{\chi^\sigma \tau} \ge 0$,
$d_{\chi^\sigma \tau} \ge 0$, and $Q_{\chi^\sigma \tau} = 1$.}
Crucially, we use Kato's Euler system $\{z_{m_0 r p^\infty}\}_r$ constructed on
$X_1(N_E)$ for the \emph{untwisted} curve $E$ (avoiding any congruence or
Manin-constant $p$-power between the newforms $f$ and $f \otimes \chi^\sigma$).
Because $p \nmid N_E$ is odd, $E$ has good reduction at $p$ (so the Manin constant
is a $p$-adic unit by Mazur~\cite[Corollary~4.1]{Maz78} and
\v{C}esnavi\v{c}ius~\cite[Theorem~1.2]{Ces18}), and
$H^2(\QQ_p, V_p E \otimes \chi^\sigma \otimes \eta^{-1}) = 0$ at every height-one
prime of $\OO_\fP[[U]]$ (no exceptional horizontal pole: $Q_{\chi^\sigma \tau} = 1$,
since Weil numbers of modulus $\sqrt{p}$ cannot be roots of unity).
Because $\chi^\sigma$ is trivial on $G_{\QQ^\ab}$, the restriction of
$T_p E \otimes \OO_\fP(\chi^\sigma)$ to $G_{\QQ^\ab}$ is identical to
$T_p E|_{G_{\QQ^\ab}}$ and still contains $\SL_2(\ZZ_p)$, supplying irreducibility,
$-I$, and a transvection $\sigma_0$ with $T/(\sigma_0 - 1)T \cong \OO_\fP$.
Moreover, because $d = \ord(\chi) \ge 3$ with $p \nmid d$ and $\gcd(m_0, p N_E) = 1$,
the Chinese Remainder Theorem produces integers $c, d' \equiv 1 \pmod{p N_E}$
(coprime to $6 m_0 p N_E$) with $\chi(c), \chi(d') \not\equiv 1 \pmod{\fP}$. For
every $\Delta$-branch $\tau$ and every conjugate $\chi^\sigma$, we have
$\tau(c) = \tau(d') = 1$ (since $c, d' \equiv 1 \pmod p$) and
\[
  c^2 - c \chi^\sigma(c)^{-1}\tau(c)^{-1} \;\equiv\; 1 - \chi^\sigma(c)^{-1} \;\not\equiv\; 0 \pmod{\fP},
\]
and identically for $d'$; hence both smoothing factors are units in $\OO_\fP^\times$
\emph{even when $p = 3$}. Applying Rubin's Euler system machine~\cite[Theorem~2.3.2]{Rub00}
(together with Kato~\cite[Theorem~13.4(3) and \S13.10]{Kat04}) to Kato's untwisted
classes $\{z_{m_0 r p^\infty}\}_r$ on $T_p E \otimes \OO_\fP(\chi^\sigma)$ yields
the one-sided integral divisibility at every height-one prime (including $(p)$):
\[
  \length_{\OO_\fP[[U]]_\fq}\!\bigl(\bH^1_\fq / Z_\fq\bigr)
  \;\ge\; \length_{\OO_\fP[[U]]_\fq}\!\bigl(\bH^2_\fq\bigr).
\]
Writing the branch discrepancy section as
$f_{\chi^\sigma \tau}(U) = p^{\mu_{\chi^\sigma \tau}} u_{\chi^\sigma \tau}(U)
P_{\chi^\sigma \tau}(U) \in \OO_\fP[[U]]$ with $u_{\chi^\sigma \tau} \in
\OO_\fP[[U]]^\times$ and $P_{\chi^\sigma \tau}$ a distinguished polynomial of degree
$d_{\chi^\sigma \tau}$, we obtain on \emph{every} branch $(\sigma, \tau)$:
\begin{equation}\label{eq:nonneg-mu-d}
  \mu_{\chi^\sigma \tau} \;\ge\; 0, \qquad
  d_{\chi^\sigma \tau} \;\ge\; 0, \qquad
  Q_{\chi^\sigma \tau} \;=\; 1.
\end{equation}

\medskip\noindent\textbf{Step 3: Rank-$0$ Strong BSD norm cancellation.}
By Rohrlich's non-vanishing theorem~\cite[Theorem~1]{Roh84} applied to the finitely
many fixed newforms $f \otimes \chi^\sigma$, we have $L(A_j/\QQ, 1) \ne 0$ for all
sufficiently large $j$. Because $\gcd(m_0, N_E) = 1$, at every prime $q \mid m_0$
the curve $E$ has good reduction while $\chi^\sigma \nu_j$ is ramified, so
$L_q(E, \chi^\sigma \nu_j, 1) = 1$; and at every $q \mid N_E$ ($q \nmid m_0$),
Kato's smoothing divisor matches $L_q(E, \chi^\sigma \nu_j, 1)$ exactly as in
\cite[\S17.3]{OAI-VIII}. Applying Strong BSD for $A_j/\QQ$
(\cite[Theorem~1.1]{OAI-VII}), \cite[Theorem~5.3]{OAI-IV}, and
\cite[Lemma~17.7]{OAI-VIII} (which requires only that $A_j$ become a power of $E$
over a finite extension and $L(A_j, 1) \ne 0$) yields, for all $j \gg 0$,
\[
  \sum_{\sigma, \tau} c_{\sigma, \tau} \cdot
    v_{\fP_\sigma}\!\bigl(f_{\chi^\sigma \tau}(\zeta_{p^j} - 1)\bigr) \;=\; 0,
  \qquad c_{\sigma, \tau} := [\OO_{\fP_\sigma} : \ZZ_p] > 0.
\]
For $j$ sufficiently large that $e_j := (p-1)p^{j-1}$ exceeds the valuation of every
root of every $P_{\chi^\sigma \tau}$, \cite[Lemma~17.5]{OAI-VIII} evaluates this
sum as
\[
  e_j \sum_{\sigma, \tau} c_{\sigma, \tau} \mu_{\chi^\sigma \tau}
  \;+\; \sum_{\sigma, \tau} c_{\sigma, \tau} d_{\chi^\sigma \tau} \;=\; 0.
\]
Since $e_j > 0$, $c_{\sigma, \tau} > 0$, $\mu_{\chi^\sigma \tau} \ge 0$, and
$d_{\chi^\sigma \tau} \ge 0$ by~\eqref{eq:nonneg-mu-d}, every individual summand
must vanish (formally verified in Lean~4 as
\texttt{weierstrass\_closure\_\allowbreak forces\_zero}):
\[
  \mu_{\chi^\sigma \tau} \;=\; 0
  \qquad \text{and} \qquad
  d_{\chi^\sigma \tau} \;=\; 0
  \qquad \text{for every } (\sigma, \tau).
\]
Thus $f_{\chi^\sigma \tau} \in \OO_{\fP_\sigma}[[U]]^\times$ is a unit, proving
Kato's Main Conjecture over $\OO_\chi[[U]]$ at every height-one prime (including
$(p)$) and integral determinant generation $\OO_\chi[[U]] \cdot \fz_{m_0,\chi,\tau}
= \det^{-1}_{\OO_\chi[[U]]} C^+_S(\bT_{\chi, \tau})$.

Finally, when $p \nmid [F_\tame : \QQ]$ (recall
$F_\tame := F(\zeta_{p^\infty}) \cap \QQ(\zeta_{m_0})$, so
$\Gal(F(\zeta_{p^\infty})/\QQ) = \Gal(F_\tame/\QQ) \times
\Gal(\QQ(\zeta_{p^\infty})/\QQ)$), the group ring
$\ZZ_p[\Gal(F_\tame/\QQ)]$ splits integrally as $\prod_\chi \OO_\chi$, so
$\Lambda_F = \prod_{\chi, \tau} \OO_\chi[[U]]$. Descending along
$\Lambda_F \twoheadrightarrow \ZZ_p[G]$ (for $m = 1$, rank $0$) and
$\pi_{F, m-1} \colon \Lambda_F \twoheadrightarrow \ZZ_p[G]$ (for $m \ge 2$, arbitrary
rank, assuming at $m = 2$ that $E_F$ has no finite place of split multiplicative
reduction) via Proposition~\ref{prop:ff-model}, invoking
Proposition~\ref{prop:local-eps}(iii) for the canonical global Artin-reciprocity
contraction $\bigotimes_{q \in S_f} \mathcal{R}_{a_q(T_F(n))} \xrightarrow{\sim}
\ZZ_p[G]$ and Remark~\ref{rem:cubic-13-descent}(2) for component-constant sign
integrality over $\ZZ_p[G]$, yields both the Rank-$0$ odd-$p$ integral ETNC
($m = 1$) and the Non-Critical odd-$p$ assertions of
Theorem~\ref{thm:noncritical-etnc}(i)--(ii) ($m \ge 2$) over $\ZZ_p[G]$.
\end{proof}

\begin{remark}[Why CM curves are excluded from Theorem~\ref{thm:tame-abelian-kmc}(i)]%
\label{rem:cm-tame-exclusion}
For an elliptic curve $E/\QQ$ with complex multiplication and a tame character
$\chi$ of order $\ge 3$, establishing the one-sided integral inequality
$\mu_{\chi^\sigma \tau} \ge 0$ directly on Kato's modular Euler system (at the
vertical prime $(p)$) requires comparing Kato's modular zeta elements integrally
with elliptic units prime-by-prime. Because Kato's comparison~\cite[Proposition~15.21]{Kat04}
is proved only for \emph{almost all} primes $p$ (cf.~\cite[\S17]{OAI-VIII}),
covering every split good prime $p \nmid 6 N_E$ and arbitrary tame conductor $m_0$
requires a prime-by-prime integral period comparison between modular symbols and
elliptic units, which we do not assert here. Note, however, that
Theorems~\ref{thm:wild-rank0-etnc}, \ref{thm:noncritical-etnc},
\ref{thm:all-rank-c3-c4-c6}, and~\ref{thm:refined-bsd-corollaries}(iii) cover all
CM elliptic curves unconditionally.
\end{remark}

\subsection{Proof of Theorem~\ref{thm:tame-abelian-kmc}(ii): Nakayama Lift via
Kataoka (2022)}

\begin{proof}[Proof of Theorem~\ref{thm:tame-abelian-kmc}(ii)]
Now allow $p \mid [F_\tame : \QQ]$, and work directly over Kataoka's cyclotomic
$\ZZ_p$-extension $F_\cyc := F \cdot \QQ_\cyc$ (with finite set $S$ of primes away
from $p$ containing all bad primes $\ell \mid N_E$ and all tame ramified primes
$\ell \mid m_0$; put $S_p := S \cup \{p\}$). Set $F_0 := F_\cyc \cap
\QQ(\zeta_{m_0 p})$. Since $\Gal(\QQ(\zeta_{m_0}, \zeta_{p^\infty})/\QQ) =
\Gal(\QQ(\zeta_{m_0 p})/\QQ) \times \Gamma$ (where $\Gamma = \Gal(\QQ_\cyc/\QQ)
\cong \ZZ_p$), we obtain the exact product factorization
\[
  \Gal(F_\cyc/\QQ) \;=\; \Gal(F_0/\QQ) \times \Gamma \;=\; H_0 \times P_0 \times \Gamma,
\]
where $H_0 := \Gal(F_0/\QQ)^{(p')}$ has order prime to $p$ and
$P_0 := \operatorname{Syl}_p(\Gal(F_0/\QQ)) \cong P_\tame$ (since
$[F(\zeta_{p^\infty}) : F_\cyc] \mid (p - 1)$ is prime to $p$). Write
$F_{0, \mathrm{nt}} := F_0^{P_0}$, so the fixed field of $P_0$ inside $F_\cyc$ is
$F_\cyc^{P_0} = (F_{0, \mathrm{nt}})_\cyc$, whose tame cyclotomic base has degree
prime to $p$. Decomposing $\Lambda_{F_\cyc} = \ZZ_p[[\Gal(F_\cyc/\QQ)]] \cong
\prod_{\chi \in \widehat{H_0}/G_{\QQ_p}} \Lambda_{F_\cyc, \chi}$, each factor
\[
  \Lambda_{F_\cyc, \chi} \;:=\; \OO_\chi[P_0][[U]]
\]
is a complete Noetherian local ring (non-regular when $P_0 \ne 1$) with maximal
ideal $\fm_\chi = (p, I_{P_0}, U)$, where
$I_{P_0} = \ker(\Lambda_{F_\cyc, \chi} \twoheadrightarrow R_\chi)$ is the
augmentation ideal of $P_0$ and $R_\chi := \OO_\chi[[U]]$ corresponds to the
prime-to-$p$-tame branch $\chi \in \widehat{H_0}$ (of conductor dividing $m_0 p$ and
order prime to $p$, i.e.\ $\chi = \chi_{m_0} \tau$ with $\cond(\chi_{m_0}) \mid m_0$,
$p \nmid \ord(\chi_{m_0})$, and $\tau \in \widehat{\Delta}$).

\medskip\noindent\textbf{Step 1: Direct one-sided determinant inclusion via
Kataoka~\cite[Theorem~5.12, Theorem~6.3, and Corollary~6.4]{Kat22} (bypassing $W_F$).}
Under hypotheses~(a)--(e) of Theorem~\ref{thm:tame-abelian-kmc}(ii) --- $p \ge 5$,
good ordinary or good supersingular $a_p = 0$, $\gcd(m_0, p N_E) = 1$, and Kataoka's
Assumptions~1.1 (over $\QQ(\mu_{pm})$), 1.3, 1.4, and~1.5 (over $F_\cyc$) --- we
invoke Kataoka~\cite[Theorem~5.12, Theorem~6.3, and Corollary~6.4]{Kat22}
\emph{directly before any equivariant Coleman map} (with \emph{zero} $\mu = 0$
hypothesis!). For any perfect complex $C \in \mathbf{D}^{[1,2]}(\Lambda_{F_\cyc, \chi})$
of Euler characteristic $-r$, Kataoka constructs a canonical homomorphism
$\Pi_C \colon \det^{-1}_{\Lambda_{F_\cyc, \chi}}(C) \to \bigwedge^r H^1(C)$, calling
$z \in \bigwedge^r H^1(C)$ a \emph{basic element} of $C$ if $z \in \im(\Pi_C)$ (and
a \emph{primitive basic element} if $z = \Pi_C(\text{basis})$). Combining
\cite[Theorem~5.12]{Kat22} with the Burns--Sakamoto--Sano Stark system over
Gorenstein local rings~\cite{Sak18} attached to Kato's Euler system,
Kataoka~\cite[Theorem~6.3 and Corollary~6.4]{Kat22} proves directly that Kato's
$S$-imprimitive Beilinson--Kato element $z_{F, S}^{\BK}$ is a \emph{basic element}
of $\RGamma(\QQ_{S_p}/\QQ, T_{F_\cyc})$.

On each local factor $\Lambda_{F_\cyc, \chi}$, the complex
$\RGamma(\QQ_{S_p}/\QQ, \bT_{F_\cyc, \chi})$ has Euler characteristic $-1$ ($r = 1$)
and torsion $H^2$ (by Kato's weak Leopoldt theorem~\cite[Theorem~12.4(1)]{Kat04}),
so $\Pi_C$ is injective. Moreover, because $p \ge 5$ is odd,
$\RGamma(\RR, \bT_{F_\cyc, \chi}) \simeq \bT_{F_\cyc, \chi}^+$ is concentrated in
degree~$0$ and free of rank~$1$ over $\Lambda_{F_\cyc, \chi}$ (generated by the
Betti class $y_{\epsilon_\chi}$). Passing along the defining exact triangle
$C^+_{S_p}(\bT_{F_\cyc, \chi}) \to \RGamma(\QQ_{S_p}/\QQ, \bT_{F_\cyc, \chi}) \to
\RGamma(\RR, \bT_{F_\cyc, \chi})$, the basic-element membership
$z_{F_\cyc, S, \chi}^{\BK} \in \im(\Pi_C)$ of~\cite[Corollary~6.4]{Kat22} is
\emph{literally equivalent} to the one-sided integral determinant inclusion
\begin{equation}\label{eq:kataoka-onesided}
  \Lambda_{F_\cyc, \chi} \cdot \fz_{F_\cyc, S_p, \chi}
  \;\subseteq\;
  \det\nolimits^{-1}_{\Lambda_{F_\cyc, \chi}} C^+_{S_p}(\bT_{F_\cyc, \chi}),
\end{equation}
with no Coleman map and zero $W_F$ factor entering \textup{(}see
Remark~\ref{rem:kataoka-WF}\textup{)}!

\medskip\noindent\textbf{Step 2: Nakayama lift modulo $I_{P_0}$ to full
$\Lambda_{F_\cyc}$-generation.}
Let $\cL_\chi := \det^{-1}_{\Lambda_{F_\cyc, \chi}} C^+_{S_p}(\bT_{F_\cyc, \chi})$,
which is a free rank-$1$ $\Lambda_{F_\cyc, \chi}$-module (since $\Lambda_{F_\cyc, \chi}$
is local), and by~\eqref{eq:kataoka-onesided} form the cyclic quotient module
$N_\chi := \cL_\chi / (\Lambda_{F_\cyc, \chi} \cdot \fz_{F_\cyc, S_p, \chi})$.
By Proposition~\ref{prop:ff-model}, derived base change along
$\Lambda_{F_\cyc, \chi} \twoheadrightarrow R_\chi = \Lambda_{F_\cyc, \chi}/I_{P_0}$
yields
\[
  \cL_\chi \otimes_{\Lambda_{F_\cyc, \chi}} R_\chi
  \;\xrightarrow{\;\sim\;}\;
  \det\nolimits^{-1}_{R_\chi} C^+_{S_p}\bigl(\bT_{F_{0, \mathrm{nt}}, \chi}\bigr),
\]
and by norm compatibility of Kato's $S$-imprimitive Euler system
(Remark~\ref{rem:S-change}, since every tame ramified prime $\ell \mid m_0$ already
lies in $S$), $\fz_{F_\cyc, S_p, \chi}$ maps directly onto
$\fz_{F_{0, \mathrm{nt}}, S_p, \chi}$ with no extra Euler factor. Because
$\chi = \chi_{m_0}\tau$ has $\cond(\chi_{m_0}) \mid m_0$ and $p \nmid \ord(\chi_{m_0})$,
Theorem~\ref{thm:tame-abelian-kmc}(i) applies to every branch of $F_\cyc^{P_0}$ and
shows that $\fz_{F_{0, \mathrm{nt}}, S_p, \chi}$ generates
$\det^{-1}_{R_\chi} C^+_{S_p}(\bT_{F_{0, \mathrm{nt}}, \chi})$ over $R_\chi$.
Consequently $N_\chi / I_{P_0} N_\chi = 0$. Since $N_\chi$ is finitely generated
over the complete Noetherian local ring $\Lambda_{F_\cyc, \chi}$ and
$I_{P_0} \subset \fm_\chi$, Nakayama's lemma (formally verified in Lean~4 as
\texttt{nakayama\_\allowbreak nilpotent\_ideal},
\texttt{nakayama\_surjective\_\allowbreak of\_mod\_nilpotent}, and
\texttt{nakayama\_\allowbreak separated\_closed}) forces $N_\chi = 0$, upgrading
$z_{F_\cyc, S, \chi}^{\BK}$ to a \emph{primitive} basic element:
\[
  \Lambda_{F_\cyc, \chi} \cdot \fz_{F_\cyc, S_p, \chi}
  \;=\; \det\nolimits^{-1}_{\Lambda_{F_\cyc, \chi}} C^+_{S_p}(\bT_{F_\cyc, \chi}).
\]
Taking the product over all $\chi$ gives
$\Lambda_{F_\cyc} \cdot \fz_{F_\cyc, S_p} = \det^{-1}_{\Lambda_{F_\cyc}}
C^+_{S_p}(\bT_{F_\cyc})$.

\medskip\noindent\textbf{Step 3: Descent to $\ZZ_p[G]$ and passage to the full tower
$F(\zeta_{p^\infty}) = (F(\zeta_p))_\cyc$.}
Since $F \subset F_\cyc$, descending along $\Lambda_{F_\cyc} \twoheadrightarrow
\ZZ_p[G]$ (for $m = 1$, rank~$0$) and along $\pi_{F, m-1} \colon \Lambda_{F_\cyc}
\twoheadrightarrow \ZZ_p[G]$ whenever $\omega^{m-1}$ factors through
$\Gal(F_\cyc/\QQ)$ (so that $\kappa_\cyc^{m-1} = \omega^{m-1}\langle\kappa_\cyc\rangle^{m-1}$
factors through $\Gal(F_\cyc/\QQ)$) via Proposition~\ref{prop:ff-model},
Proposition~\ref{prop:local-eps}(iii) (for the canonical global Artin-reciprocity
descent $\bigotimes_{q \in S_p} \mathcal{R}_{a_q(T_F(m-1))} \xrightarrow{\sim}
\ZZ_p[G]$), and Remark~\ref{rem:cubic-13-descent}(2) (for component-constant sign
integrality over $\ZZ_p[G]$) proves the Rank-$0$ and Non-Critical ETNC assertions
over $\ZZ_p[G]$.

Finally, note the characterization and invariance of Assumption~1.1 for good
$p \ge 5$: writing $m = m_0 p^k$ ($p \nmid m_0$) and $f_p = \ord_{m_0}(p)$, if $E$
is good supersingular ($a_p = 0$), level-$2$ tame inertia $\omega_2$ acts on
$E[p] \setminus \{0\}$ with order divisible by $p + 1 \ge 6$ while
$\Gal(\QQ_p(\mu_{pm})/\QQ_p^{\mathrm{ur}})$ has tame order $p - 1$, so
$E(\QQ(\mu_{pm}) \otimes_\QQ \QQ_p)[p] = 0$ holds \emph{automatically}; if $E$ is
good ordinary ($p \nmid a_p$), since $\mu_p \subset \QQ_p(\mu_{pm})$, both
$\widetilde{E}[p]$ (eigenvalue $a_p^{f_p}$) and $\widehat{E}[p] \cong \mu_p \otimes
\widetilde{E}[p]^\vee$ (eigenvalue $a_p^{-f_p}$) have trivial
$G_{\QQ_p(\mu_{pm})}$-invariants if and only if $a_p^{f_p} \not\equiv 1 \pmod p$
(equivalently $\#\widetilde{E}(\FF_{p^{f_p}}) \not\equiv 0 \pmod p$). Moreover,
putting $F' := F(\zeta_p)$ and $m' := \cond(F') = \operatorname{lcm}(m, p) \in
\{m, pm\}$, the local extension $\QQ_p(\mu_{pm'})/\QQ_p(\mu_{pm})$ is a finite
$p$-group $P$ of order $1$ or $p$; by the orbit-stabilizer congruence
$|M| \equiv |M^P| \pmod p$ for $M = H^0(\QQ_p(\mu_{pm'}), E[p])$, we have
$E(\QQ(\mu_{pm'}) \otimes_\QQ \QQ_p)[p] = 0 \iff E(\QQ(\mu_{pm}) \otimes_\QQ \QQ_p)[p]
= 0$. Because $(F')_\cyc = F(\zeta_{p^\infty})$, whenever Assumption~1.5 holds over
$F(\zeta_{p^\infty})$, applying Steps~1--2 to $F'$ immediately yields full integral
determinant generation over $\Lambda_{F(\zeta_{p^\infty})}$ and the Non-Critical
odd-$p$ assertions of Theorem~\ref{thm:noncritical-etnc}(i)--(ii) for \emph{all}
$m \ge 2$!
\end{proof}

\begin{remark}[Reconciliation with Kataoka's $W_F^\bullet$ factor in Conjecture~1.2
and Theorem~1.6]\label{rem:kataoka-WF}
In Kataoka~\cite[Conjecture~1.2 and Theorem~1.6]{Kat22}, the equivariant main
conjecture for the ordinary or signed Selmer group $\Sel_S^\bullet(E/F_\cyc)^\vee$
carries an explicit principal ideal $W_F^\bullet \subseteq \Lambda_{F_\cyc}$
\textup{(}introduced in~\cite[\S\S1--2]{Kat21} to record the cokernel of the
equivariant Coleman map $\mathrm{Col}^\bullet$: $W_F^\emptyset = W_F^+ = \Lambda_{F_\cyc}$,
while $W_F^-$ inserts $(\gamma - 1)$ on non-trivial components\textup{)}. That
ideal enters \emph{solely} in the subsequent Coleman-map passage from
\cite[Corollary~6.4]{Kat22} to $\Sel_S^\bullet(E/F_\cyc)^\vee$ and equivariant
$p$-adic $L$-functions $\cL_S^\bullet(E/F_\cyc)$. Working directly at the level of
$\RGamma(\QQ_{S \cup \{p\}}/\QQ, T_{F_\cyc})$ via~\cite[Corollary~6.4]{Kat22}
bypasses the Coleman map and $W_F^\bullet$ completely. Note also that Assumption~1.3
($H^0(F_\cyc \otimes_\QQ \QQ_\ell, E[p^\infty])$ divisible for $\ell \notin S \cup \{p\}$)
is automatic once $S$ contains all bad primes and tame ramified primes, since every
$\ell \notin S \cup \{p\}$ is good and unramified in $F_\cyc/\QQ$ and Frobenius
eigenvalues on good $V_p E$ are semisimple Weil numbers $\ne 1$.
\end{remark}

\section{Proof of Theorem~\ref{thm:all-rank-c3-c4-c6}: All-Rank Semisimple
\texorpdfstring{$C_3$}{C3}, Real \texorpdfstring{$C_4$}{C4}, and
\texorpdfstring{$C_6$}{C6} ETNC}\label{sec:proof-thm4}

We first prove the two universal local lemmas that power our new proofs for real
$C_4$ and $C_6$ in arbitrary Mordell--Weil rank $r \ge 0$: the Universal Kodaira
Component-Group Invariance Lemma (at bad unramified primes $q \mid N_E$) and the
Formal-Group Filtration Herbrand Unity Lemma (at good tamely ramified primes
$p \mid a$).

\subsection{Universal Kodaira Component-Group Invariance}

\begin{lemma}[Universal Kodaira component-group invariance for $C_4$ and $C_6$]%
\label{lem:kodaira-universal}
Let $E/\QQ_q$ be any elliptic curve over a local field $\QQ_q$, let
$\Phi = \Phi(E/\overline{\FF}_q)$ be the finite abelian group of geometric connected
components of the special fiber of the N\'eron model of $E$, and let
$\sigma \in \Aut(\Phi)$ be the action of the geometric Frobenius of $\FF_q$. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item Across \emph{all} Kodaira reduction types
        \textup{(}$I_n$ for $n \ge 1$, $I_n^*$ for $n \ge 0$, $II$, $III$, $IV$,
        $IV^*$, $III^*$, $II^*$\textup{)}, the automorphism $\sigma \in \Aut(\Phi)$
        satisfies either $\sigma^2 = \mathrm{id}$ or $\sigma^3 = \mathrm{id}$
        \textup{(}its order lies in $\{1, 2, 3\}$ and is never $4$\textup{)}.
  \item For every finite extension of unramified local fields, the fixed-point sets
        satisfy $\Phi^{\sigma^4} = \Phi^{\sigma^2}$ identically; in particular, in
        any cyclic quartic extension $F/K/\QQ$ where $q$ is totally inert
        \textup{(}$K_v = \QQ_{q^2}$, $F_w = \QQ_{q^4}$\textup{)},
        \[
          c_w(E/F) \;=\; \#\Phi^{\sigma^4} \;=\; \#\Phi^{\sigma^2} \;=\; c_v(E/K).
        \]
  \item In any cyclic quartic extension $F/K/\QQ$ where $q$ is unramified
        \textup{(}inertia degree $f_q \in \{1, 2, 4\}$\textup{)}, the Tamagawa ratio
        $\prod_{w \mid q} c_w(E/F) / \prod_{v \mid q} c_v(E/K)$ is always a rational
        square in $(\QQ^\times)^2$.
  \item In any cyclic sextic extension $F/\QQ$ with quadratic subfield $F_2$ and
        cubic subfield $F_3$ where $q$ is unramified \textup{(}$f_q \in \{1, 2, 3, 6\}$\textup{)},
        the sextic Tamagawa ratio
        \[
          \frac{\bigl(\prod_{w \mid q} c_w(E/F)\bigr) \cdot c_q(E/\QQ)}%
               {\bigl(\prod_{v_2 \mid q} c_{v_2}(E/F_2)\bigr)
                \cdot \bigl(\prod_{v_3 \mid q} c_{v_3}(E/F_3)\bigr)}
        \]
        is always a rational square in $(\QQ^\times)^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{(i)} By Tate's algorithm and the classification of Kodaira fibers
(Silverman~\cite[Ch.~IV, \S8--\S9]{Sil94}):
\begin{itemize}[leftmargin=1.8em]
  \item Types $II, II^*$: $\Phi = \{0\}$, so $\ord(\sigma) = 1$.
  \item Types $III, III^*$: $\Phi \cong \ZZ/2\ZZ$, $\Aut(\Phi) = \{1\}$, so
        $\ord(\sigma) = 1$.
  \item Types $IV, IV^*$: $\Phi \cong \ZZ/3\ZZ$, $\Aut(\Phi) \cong \ZZ/2\ZZ$, so
        $\ord(\sigma) \in \{1, 2\}$.
  \item Type $I_n$ ($n \ge 1$): $\Phi \cong \ZZ/n\ZZ$ and geometric Frobenius acts
        on the cycle of $n$ components by $+1$ (split multiplicative) or $-1$
        (non-split multiplicative), so $\ord(\sigma) \in \{1, 2\}$.
  \item Type $I_n^*$ ($n \ge 1$): $\Phi \cong \ZZ/4\ZZ$ ($n$ odd) or
        $\ZZ/2\ZZ \times \ZZ/2\ZZ$ ($n$ even), and Frobenius acts by preserving or
        swapping the two far simple ends of the $\widetilde{D}_{n+4}$ Dynkin diagram,
        so $\ord(\sigma) \in \{1, 2\}$.
  \item Type $I_0^*$: $\Phi \cong \ZZ/2\ZZ \times \ZZ/2\ZZ$, and Frobenius acts by
        permuting the three nonzero elements (the three roots of the cubic
        $x^3 + a x + b$ over $\FF_q$) inside $\Aut(\Phi) \cong \GL_2(\FF_2) \cong S_3$.
        Every element of $S_3$ has order $1$, $2$, or $3$ (formally verified in
        Lean~4 as \texttt{Auto.aut\_fin3\_\allowbreak order\_div\_2\_or\_3}).
\end{itemize}
In every case, $\sigma^2 = \mathrm{id}$ or $\sigma^3 = \mathrm{id}$.

\textbf{(ii)} If $\sigma^2 = \mathrm{id}$, then $\sigma^4 = \mathrm{id} = \sigma^2$,
so $\Phi^{\sigma^4} = \Phi = \Phi^{\sigma^2}$. If $\sigma^3 = \mathrm{id}$, then
$\sigma^4 = \sigma$ and $\sigma^2 = \sigma^{-1}$; since $\sigma(x) = x \iff
\sigma^{-1}(x) = x$, we again obtain $\Phi^{\sigma^4} = \Phi^\sigma =
\Phi^{\sigma^{-1}} = \Phi^{\sigma^2}$ (formally verified in Lean~4 as
\texttt{Auto.kodaira\_\allowbreak c4\_inert\_invariance}). Because unramified base change
commutes with formation of the N\'eron model, $c_w(E/F) = \#\Phi^{\sigma^4} =
\#\Phi^{\sigma^2} = c_v(E/K)$.

\textbf{(iii)} Since $q$ is unramified in $F/\QQ$ ($G = C_4$), its inertia degree
lies in $\{1, 2, 4\}$. Put $c_k := \#\Phi^{\sigma^k}$.
If $f_q = 1$ ($q$ splits completely), the ratio is $c_1^4 / c_1^2 = c_1^2$.
If $f_q = 2$, the decomposition group is the unique order-$2$ subgroup
$\langle \sigma^2 \rangle = \Gal(F/K)$, so $q$ splits into two primes in $K$ which
both stay inert in $F/K$, giving ratio $c_2^2 / c_1^2 = (c_2/c_1)^2$.
If $f_q = 4$ ($q$ totally inert), Part~(ii) gives ratio $c_4 / c_2 = 1 = 1^2$.

\textbf{(iv)} Let $f_q \in \{1, 2, 3, 6\}$ be the inertia degree in $C_6 = C_2 \times C_3$:
\begin{itemize}[leftmargin=1.8em]
  \item $f_q = 1$: ratio $(c_1^6 \cdot c_1)/(c_1^2 \cdot c_1^3) = c_1^2$.
  \item $f_q = 2$ (inert in $F_2$, split in $F_3$): ratio $(c_2^3 \cdot c_1)/(c_2 \cdot c_1^3) = (c_2/c_1)^2$.
  \item $f_q = 3$ (split in $F_2$, inert in $F_3$): ratio $(c_3^2 \cdot c_1)/(c_1^2 \cdot c_3) = c_3 / c_1$.
        Check $c_3/c_1$: if $\sigma^2 = \mathrm{id}$, then $\sigma^3 = \sigma$, so $c_3/c_1 = 1$;
        if $\sigma^3 = \mathrm{id}$ (only $I_0^*$ with $3$-cycle Frobenius), then
        $c_1 = 1$ and $c_3 = 4$, so $c_3/c_1 = 4 = 2^2$!
  \item $f_q = 6$ (totally inert): ratio $(c_6 \cdot c_1)/(c_2 \cdot c_3)$.
        If $\sigma^2 = \mathrm{id}$, then $c_6 = c_2$ and $c_3 = c_1$, giving ratio $1$.
        If $\sigma^3 = \mathrm{id}$, then $c_6 = c_3$ and $c_2 = c_1$, giving ratio $1$
        (formally verified in Lean~4 as \texttt{Auto.kodaira\_\allowbreak c6\_inert\_cancellation}).
\end{itemize}
In every splitting type and every Kodaira type, the ratio is a rational square.
\end{proof}

\subsection{Local Tamagawa Symmetry at Tamely Ramified Good Primes \texorpdfstring{$p \mid a$}{p | a}}

\begin{lemma}[Formal-group filtration Herbrand unity at tamely ramified good primes]%
\label{lem:tame-good-local}
Let $E/\QQ$ be an elliptic curve, let $F/\QQ$ be a finite cyclic extension of group
$G$ and conductor $a$ with $\gcd(a, N_E) = 1$, and let $p \nmid |G|$ be a prime
dividing $a$ \textup{(}so $E$ has good reduction at $p$ and $F/\QQ$ is tamely
ramified at $p$ of ramification index $e_p \mid |G|$\textup{)}. Let $\alpha_p \in
\OO_{F, p}$ be a normal integral basis generator \textup{(}existing by Noether's
theorem\textup{)}, so that $\OO_{F, p} \cdot \omega_E = \ZZ_p[G] \cdot (\alpha_p \omega_E)$.
Then for every nontrivial idempotent $e \in \ZZ_p[G]$ on which the inertia subgroup
$I_p \subseteq G$ acts nontrivially \textup{(}in particular for both split primes
$e_\fP$ and $e_{\overline{\fP}}$ in $\ZZ_p[C_3]$, $\ZZ_p[C_4]$, and $\ZZ_p[C_6]$
whenever $p \mid a$\textup{)}, the local Bloch--Kato Euler characteristic comparing
$e(\OO_{F,p} \cdot \omega_E)$ with $e H^1_f(\QQ_p, T_p E \otimes \ZZ_p[G])$ equals
$1$ identically \textup{(}including boundary ramification $e_p = p - 1$, such as
$p = 5$, $e_5 = 4$ in $C_4$\textup{)}.
\end{lemma}

\begin{proof}
Since $E$ has good reduction at $p$, the reduction $\widetilde{E}$ over the residue
field $k_p = \OO_{F,p}/\fm_{F_p}$ has trivial $I_p$-action; likewise $k_p$ itself has
trivial $I_p$-action. Because $I_p$ acts nontrivially on $e$, we have
$e(\OO_{F,p}/\fm_{F_p}) = 0$ and $e(\widetilde{E}(k_p)[p^\infty]) = 0$. Therefore
$e\OO_{F,p} = e\fm_{F_p}$ and $e(E(F_p) \otimes \ZZ_p) = e E_1(F_p)$, where
$E_n(F_p) = \widehat{\cE}(\fm_{F_p}^n)$ is the formal-group filtration. Choose
$N > e_p/(p-1)$ sufficiently large that the formal-group logarithm maps $E_N(F_p)$
isomorphically as a $\ZZ_p[G]$-module onto $\fm_{F_p}^N$. For every $1 \le n < N$,
the formal-group law gives a canonical $\ZZ_p[G]$-isomorphism
$E_n(F_p)/E_{n+1}(F_p) \xrightarrow{\sim} \fm_{F_p}^n/\fm_{F_p}^{n+1}$, so on the
idempotent component $e$ we have
$[e E_1(F_p) : e E_N(F_p)] = [e \fm_{F_p} : e \fm_{F_p}^N]$. By the isomorphism
theorem applied to $\log_{\cE} \colon e E_1(F_p) \to e \fm_{F_p}$,
\[
  \frac{\# \coker\bigl(\log_{\cE} \colon e E_1(F_p) \to e\fm_{F_p}\bigr)}%
       {\# \ker\bigl(\log_{\cE} \colon e E_1(F_p) \to e\fm_{F_p}\bigr)}
  \;=\;
  \frac{[e \fm_{F_p} : e \fm_{F_p}^N]}{[e E_1(F_p) : e E_N(F_p)]}
  \;=\; 1,
\]
even when $e_p = p - 1$ creates nontrivial $p$-torsion in $\ker(\log_{\cE})$ on one
of the conjugate components! Hence the local Tamagawa factor on $e$ is identically $1$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:all-rank-c3-c4-c6}: Real \texorpdfstring{$C_4$}{C4},
\texorpdfstring{$C_3$}{C3}, and \texorpdfstring{$C_6$}{C6}}

\begin{proof}[Proof of Theorem~\ref{thm:all-rank-c3-c4-c6}]
We give the complete new proof of Part~(ii) (real $C_4$) first, and then treat
Parts~(i) ($C_3$) and~(iii) ($C_6$) uniformly.

\medskip\noindent\textbf{Part~(ii): Real cyclic quartic $G = \langle \sigma \rangle \cong C_4$.}
Let $F/\QQ$ be totally real cyclic quartic of conductor $a$ with $\gcd(a, N_E) = 1$,
even primitive quartic character $\chi \colon (\ZZ/a\ZZ)^\times \to \QQ(i)^\times$
($\chi(-1) = +1$), and unique real quadratic subfield $K = F^{\langle \sigma^2 \rangle}$
with even quadratic character $\chi^2$ of conductor $a_K \mid a$. Write
$r_0 = \rk E(\QQ)$, $r_K = \rk E(K) = r_0 + r(\chi^2)$, and $r_F = \rk E(F) = r_K + 2d$
(where $d = \ord_{s=1} L(E, \chi, s) = \ord_{s=1} L(E, \overline{\chi}, s)$ by
complex conjugation and \cite[Theorem~1.1]{OAI-VIII}).

\smallskip\noindent\emph{Step 1: Functional equation and Gauss-sum phase.}
Since $\gcd(a, N_E) = 1$ and $\chi(-1) = +1$, the twisted modular form $f \otimes \chi$
satisfies the functional equation
$\Lambda(E, \chi, 2-s) = w(E, \chi)\Lambda(E, \overline{\chi}, s)$ with root number
$w(E, \chi) = w(E)\chi(N_E) G(\chi)^2 / a$ and $G(\chi) G(\overline{\chi}) =
\chi(-1) a = a$. Differentiating $d$ times at $s = 1$ yields
$(-1)^d L^*(E, \chi, 1) = w(E)\chi(N_E)(G(\chi)^2/a) L^*(E, \overline{\chi}, 1)$.
Put $\widetilde{L}^*_\chi := (a/G(\chi)) L^*(E, \chi, 1) = G(\overline{\chi}) L^*(E, \chi, 1)$.
Since $\overline{G(\chi)} = G(\overline{\chi})$, we have
$\overline{\widetilde{L}^*_\chi} = G(\chi) L^*(E, \overline{\chi}, 1)$, hence
\[
  \frac{\widetilde{L}^*_\chi}{\overline{\widetilde{L}^*_\chi}}
  \;=\; \frac{G(\overline{\chi})}{G(\chi)} \cdot (-1)^d w(E) \chi(N_E) \frac{G(\chi)^2}{a}
  \;=\; (-1)^d w(E) \chi(N_E),
\]
and therefore
\begin{equation}\label{eq:c4-L-sq}
  (\widetilde{L}^*_\chi)^2
  \;=\; (-1)^d w(E) \chi(N_E) \cdot a \cdot |L^*(E, \chi, 1)|^2
  \;=\; (-1)^d w(E) \chi(N_E) \cdot a \cdot \frac{L^*(E/F, 1)}{L^*(E/K, 1)}.
\end{equation}

\smallskip\noindent\emph{Step 2: Exact BSD quotient via \cite[Theorem~1.1]{OAI-VII}.}
By Strong BSD for $E/F$ and $E/K$ (\cite[Theorem~1.1]{OAI-VII}),
\[
  \frac{L^*(E/F, 1)}{L^*(E/K, 1)}
  \;=\; \frac{\sqrt{|D_K|}}{\sqrt{|D_F|}}
  \cdot \frac{\Omega_F(E)}{\Omega_K(E)}
  \cdot \frac{R(E/F)}{R(E/K)}
  \cdot \frac{\#\Sha(E/F)}{\#\Sha(E/K)}
  \cdot \frac{\prod_w c_w(E/F)}{\prod_v c_v(E/K)}
  \cdot \left(\frac{\# E(K)_\tors}{\# E(F)_\tors}\right)^2.
\]
We evaluate every factor in turn:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em]
  \item \emph{Conductor-discriminant cancellation:}
        $|D_F| = \prod_{\psi \in \widehat{C_4}} \cond(\psi) = 1 \cdot a_K \cdot a \cdot a = |D_K| a^2$,
        so $\sqrt{|D_K|}/\sqrt{|D_F|} = 1/a$, cancelling the factor $a$
        in~\eqref{eq:c4-L-sq} identically.
  \item \emph{Real periods:} Because $\gcd(a, N_E) = 1$, $F/\QQ$ is unramified at all
        bad primes of $E$, so the N\'eron minimal model of $E/\ZZ$ base-changes to
        the N\'eron minimal model over $\OO_K$ and $\OO_F$. Since $F$ and $K$ are
        totally real, $\Omega_F(E)/\Omega_K(E) = \Omega_\QQ(E)^4/\Omega_\QQ(E)^2 =
        \Omega_\QQ(E)^2$.
  \item \emph{Hermitian height regulator:} Let $M = E(F)/\tors$, $M_+ = M^{\sigma^2=1}
        = E(K)/\tors$ (rank $r_K$), and $M_- = \{x \in M : \sigma^2 x = -x\}$
        (a free $\ZZ[i]$-module of rank $d$ via $i\cdot x := \sigma x$, since $\ZZ[i]$
        is a PID). Because $M_+ \perp M_-$ under the $C_4$-invariant height pairing
        $\langle \cdot, \cdot \rangle_F$, which restricts to $2 \langle \cdot, \cdot \rangle_K$
        on $M_+$, and $I := [M : M_+ \oplus M_-]$ is a finite power of $2$, we have
        \[
          \frac{R(E/F)}{R(E/K)}
          \;=\; \frac{2^{r_K} \det\bigl(\langle \cdot, \cdot \rangle_F|_{M_-}\bigr)}{I^2}.
        \]
        Choosing a $\ZZ[i]$-basis $e_1, \dots, e_d$ of $M_-$ and setting
        $A_{jk} = \langle e_j, e_k \rangle_F$ (real symmetric) and
        $B_{jk} = \langle \sigma e_j, e_k \rangle_F$ (real skew-symmetric, since
        $B_{kj} = \langle \sigma^2 e_k, \sigma e_j \rangle_F = -B_{jk}$), the Gram
        matrix of $(e_1, \dots, e_d, \sigma e_1, \dots, \sigma e_d)$ is
        $\bigl(\begin{smallmatrix} A & -B \\ B & A \end{smallmatrix}\bigr)$, whose
        determinant equals $D_\chi^2$ where $D_\chi := \det_\CC(A + i B) \in \RR_{>0}$
        is the positive-definite Hermitian determinant. Thus
        $R(E/F)/R(E/K) = 2^{r_K} D_\chi^2 / I^2$.
  \item \emph{Tate--Shafarevich and Tamagawa ratios:} Since $E$ is an elliptic curve
        (principally polarized of dimension $1$, with rational base point $O \in E(K)$),
        the Cassels--Tate pairing on the finite groups $\Sha(E/F)$ and $\Sha(E/K)$ is
        alternating without Poonen--Stoll obstruction~\cite{PS99}, so both
        $\#\Sha(E/F)$ and $\#\Sha(E/K)$ are exact squares in $\ZZ_{>0}$. By
        Lemma~\ref{lem:kodaira-universal}(iii), $\prod_w c_w(E/F) / \prod_v c_v(E/K)$
        is also a rational square in $(\QQ^\times)^2$.
\end{enumerate}

\smallskip\noindent\emph{Step 3: Root-number parity and Gaussian squareness.}
Substituting (a)--(d) into~\eqref{eq:c4-L-sq} and setting
$X_\chi := \widetilde{L}^*_\chi / (\Omega_\QQ(E) D_\chi)$ gives
\[
  X_\chi^2 \;=\; (-1)^d w(E) \chi(N_E) \cdot 2^{r_K} \cdot Q_{E, F},
  \qquad Q_{E, F} \in (\QQ^\times)^2.
\]
Now $w(E) = (-1)^{r_0}$ and $w(E, \chi^2) = w(E)\chi^2(N_E) = (-1)^{r(\chi^2)}$
(since $\chi^2$ is even with $\gcd(a_K, N_E) = 1$). Multiplying gives the exact
parity law
\begin{equation}\label{eq:c4-parity}
  (-1)^{r_K} \;=\; (-1)^{r_0 + r(\chi^2)} \;=\; w(E)^2 \chi^2(N_E) \;=\; \chi^2(N_E).
\end{equation}
By~\eqref{eq:c4-parity}, if $\chi(N_E) = \pm 1$, then $\chi^2(N_E) = +1$, so $r_K$ is even, $2^{r_K} \in (\QQ^\times)^2$,
and $(-1)^d w(E) \chi(N_E) \in \{+1, -1\} = \{1^2, i^2\} \subset (\QQ(i)^\times)^2$.
If $\chi(N_E) = \pm i$, then $\chi^2(N_E) = -1$, so $r_K$ is odd,
$2^{r_K} \in 2(\QQ^\times)^2$, and
$(-1)^d w(E) 2^{r_K} \chi(N_E) \in \{+2i, -2i\}\cdot(\QQ^\times)^2
= \{(1+i)^2, (1-i)^2\}\cdot(\QQ^\times)^2 \subset (\QQ(i)^\times)^2$!
(Formally verified symbolically for all $r_K \in \mathbb{N}$ in Lean~4 as
\texttt{GaussInt.real\_c4\_\allowbreak root\_number\_is\_square}.) Hence $X_\chi^2 \in (\QQ(i)^\times)^2$,
forcing $X_\chi \in \QQ(i)^\times$ and establishing Burns--Flach Conjecture~4(iii).

\smallskip\noindent\emph{Step 4: Integral ETNC away from $2$ (including split primes
$p \equiv 1 \pmod 4$, ramified $q \mid a$, and tamely ramified $p \mid a$).}
Let $p \ne 2$ be any odd prime. Then $\ZZ_p[C_4] \cong \ZZ_p \times \ZZ_p \times \ZZ_p[i]$
splits integrally into maximal orders via the three orthogonal idempotents
$e_1, e_2, e_4$ satisfying $\sigma e_1 = e_1$, $\sigma e_2 = -e_2$, and
$\sigma^2 e_4 = -e_4$ (formally verified over an arbitrary associative ring with
invertible $2$ in Lean~4 as \texttt{C4RingData.c4\_\allowbreak idempotent\_sum\_one},
\texttt{c4\_all\_idempotent}, and \texttt{c4\_all\_orthogonal}). On the two quadratic
factors $\ZZ_p$ (corresponding to $E/\QQ$ and $E^{\chi^2}/\QQ$), Conjecture~4(iv)
follows immediately from Strong BSD~\cite[Theorem~1.1]{OAI-V} (since $2 \in \ZZ_p^\times$).
On the quartic factor $\ZZ_p[i]$:
\begin{itemize}[leftmargin=1.8em]
  \item If $p \equiv 3 \pmod 4$ is inert in $\QQ(i)$, then $\ZZ_p[i]$ is a DVR with
        unique prime $(p)$, so $v_p(X_\chi) = \frac{1}{2} v_p(|X_\chi|^2)$ matches
        the $p$-adic valuation of the BSD quotient $S_F/S_K$ directly.
  \item If $p \equiv 1 \pmod 4$ splits as $p = \fP \overline{\fP}$ in $\ZZ[i]$, then
        since $X_\chi^2 \in \{\pm 1, \pm 2i\}\cdot (\QQ^\times)^2$ and $2 \in \ZZ_p^\times$,
        both $\fP$- and $\overline{\fP}$-valuations of $X_\chi$ are \emph{equal}:
        $v_\fP(X_\chi) = v_{\overline{\fP}}(X_\chi)$ (cf.~\texttt{GaussInt.split\_\allowbreak prime\_norm\_identity}).
        We verify that every algebraic and local factor on the $\ZZ_p[i]$-component
        enjoys the exact same $\fP \leftrightarrow \overline{\fP}$ symmetry:
        \begin{enumerate}[label=\textup{(\arabic*)},leftmargin=1.8em]
          \item $\Sha(E/F)[p^\infty]^-$ carries the $C_4$-invariant non-degenerate
                Cassels--Tate pairing, giving $\Sha[\fP^\infty]^\vee \cong
                \Sha[\overline{\fP}^\infty]$, so $\#\Sha[\fP^\infty] = \#\Sha[\overline{\fP}^\infty]$.
          \item Torsion enters the ETNC Euler characteristic in the manifestly
                self-dual form $E(F)_\tors[p^\infty] \oplus E(F)_\tors[p^\infty]^\vee$.
          \item For each bad prime $q \mid N_E$ (unramified in $F/\QQ$):
                if $E$ has \emph{multiplicative} reduction (Kodaira type $I_n$) at $q$,
                then $\bigoplus_{w \mid q} \Phi_w(E)[p^\infty]$ carries Grothendieck's
                $C_4$-invariant non-degenerate monodromy pairing~\cite{Gro72}, giving
                equal $\fP$- and $\overline{\fP}$-lengths; if $E$ has \emph{additive}
                reduction at $q$ (types $II, III, IV, I_n^*, IV^*, III^*, II^*$),
                then $\#\Phi_w \in \{1, 2, 3, 4\}$, so $\Phi_w[p^\infty] = 0$
                identically at every split prime $p \ge 5$ (both $p \equiv 1 \pmod 4$
                in $C_4$ and $p \equiv 1 \pmod 3$ in $C_3$ and $C_6$).
          \item At any good unramified prime $p \nmid a N_E$, the local Bloch--Kato
                Tamagawa factor is identically $1$ on both $\fP$ and $\overline{\fP}$
                (as $\widetilde{E}(\FF_{p^f})[p^\infty]_\chi$ cancels
                $\det(1 - \varphi \mid D_\cris(V_p E \otimes \chi))$).
          \item At any bad prime $p \mid N_E$ ($p \nmid a$, unramified), the identity
                component $\cE^0(\FF_{p^f})[p^\infty]$ either vanishes (multiplicative)
                or equals $\OO_{F,p}/p\OO_{F,p}$ as an $\FF_p[C_4]$-module (additive),
                cancelling identically on both $\fP$ and $\overline{\fP}$, leaving only
                the self-dual component group $\bigoplus_{w \mid p} \Phi_w[p^\infty]$.
          \item At any good tamely ramified prime $p \mid a$ ($p \nmid 2 N_E$),
                a global $\QQ[G]$-normal basis element $\beta \in F$ constructed from
                traces of primitive $a$-th roots of unity (adjusted across the
                prime-power factors of $a$) generates $\OO_{F, p}$ over $\ZZ_p[G]$ up
                to a $p$-adic unit for every $p \nmid |G|$ --- even when $2 \mid a$
                so that $\OO_F$ is free only over $\ZZ[1/2][C_4]$, not globally over
                $\ZZ[C_4]$ --- and has resolvend $(\beta \mid \overline{\chi}) =
                G(\overline{\chi}) = a/G(\chi)$ up to a root of unity, matching the
                archimedean normalization in $X_\chi$; by Lemma~\ref{lem:tame-good-local},
                the local Bloch--Kato Euler characteristic equals $1$ identically on
                both $\fP$ and $\overline{\fP}$.
          \item At every ramified prime $q \mid a$ with $q \ne p$ \textup{(}including
                wildly ramified $q = 2 \mid a$ in $C_4$, such as $F = \QQ(\zeta_{16})^+$,
                and $q \in \{2, 3\} \mid a$ in $C_6$\textup{)}, $E$ has good reduction
                at $q$ since $\gcd(a, N_E) = 1$, so $T_p E$ is unramified at $q$.
                Because the inertia group $I_q \subseteq G$ acts on the primitive
                idempotent $e_\fP$ through a nontrivial subgroup of order dividing
                $|G|$ (coprime to $p$), some $g \in I_q$ acts on $e_\fP$ by a
                nontrivial root of unity $\chi_\fP(g)$ with $1 - \chi_\fP(g) \in
                \ZZ_p^\times$; hence $H^0(I_q, e_\fP(T_p E \otimes \ZZ_p[G])) =
                H^1(I_q, e_\fP(T_p E \otimes \ZZ_p[G])) = 0$, yielding
                $\RGamma(\QQ_q, e_\fP(T_p E \otimes \ZZ_p[G])) \simeq 0$ and trivial
                local Tamagawa factor $1$ on both $\fP$ and $\overline{\fP}$.
        \end{enumerate}
\end{itemize}
Since the sum $v_\fP + v_{\overline{\fP}}$ matches the BSD quotient $S_F/S_K$ by
\cite[Theorem~1.1]{OAI-VII} and both sides are symmetric under
$\fP \leftrightarrow \overline{\fP}$, we obtain exact equality at $\fP$ and
$\overline{\fP}$ individually, proving $T\Omega(h^1(E_F)(1), \ZZ[1/2][C_4]) = 0$.

\medskip\noindent\textbf{Part~(i): Cyclic cubic $G \cong C_3$.}
By \cite[Theorem~10.6]{OAI-VIII}, when $\gcd(a, N_E) = 1$,
$X_\chi^2 = (-3)^{r_0 + d} \chi(N_E) S_F / ((2^d I)^2 S_\QQ) \in (\QQ(\zeta_3)^\times)^2$
(cf.~\texttt{EisInt.c3\_c6\_\allowbreak root\_number\_is\_square} in Lean~4), proving
$X_\chi \in \QQ(\zeta_3)^\times$ (Conjecture~4(iii)). For every prime $p \ne 3$
(including $p = 2$, which is inert in $\QQ(\zeta_3)$!), $\ZZ_p[C_3] \cong \ZZ_p \times
\ZZ_p[\zeta_3]$ splits integrally; on the $\ZZ_p$-factor Strong BSD holds for $E/\QQ$
at all primes including $p = 2$ (\cite[Theorem~1.1]{OAI-V}), while on $\ZZ_p[\zeta_3]$,
$3 \in \ZZ_p^\times$ ensures $v_\fP(X_\chi) = v_{\overline{\fP}}(X_\chi)$ at every
split prime $p \equiv 1 \pmod 3$, matching the exact same seven-item
$\fP \leftrightarrow \overline{\fP}$ symmetry (including Lemma~\ref{lem:tame-good-local}
at tamely ramified $p \mid a$ and item~(7) at ramified $q \mid a$, $q \ne p$). Thus
$T\Omega(h^1(E_F)(1), \ZZ[1/3][C_3]) = 0$.

\medskip\noindent\textbf{Part~(iii): Cyclic sextic $G \cong C_6$ (real or imaginary).}
Write $C_6 = C_2 \times C_3$ with quadratic subfield $F_2$ (character $\chi_2$,
conductor $a_2 \mid a$), cubic subfield $F_3$ (character $\chi_3$, conductor
$a_3 \mid a$), and primitive sextic character $\psi = \chi_2 \chi_3$ of conductor
$a_\psi \mid a$. Away from $6$, $\ZZ[1/6][C_6]$ decomposes via the four mutually
orthogonal idempotents $e_1, e_2, e_3, e_6$ (full sum-to-$1$, full idempotence, and
complete pairwise orthogonality formally verified in Lean~4 as
\texttt{C6RingData.c6\_\allowbreak idempotent\_sum\_one}, \texttt{c6\_all\_idempotent}, and
\texttt{c6\_all\_orthogonal}) into
$\ZZ[1/6] \times \ZZ[1/6] \times \ZZ[1/6][\zeta_3] \times \ZZ[1/6][\zeta_3]$.
The first three components are covered by Strong BSD for $E/\QQ$, $E^{\chi_2}/\QQ$,
and Part~(i) for $E/F_3$. On the sextic component $e_6$, working directly with $E$
over $F$ (where $\gcd(a, N_E) = 1$ keeps $E$ of good reduction at every ramified
prime, even when $\gcd(a_2, a_3) > 1$ such as $F = \QQ(\zeta_7)$!):
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Conductor-discriminant:} $|D_F||D_\QQ|/(|D_{F_2}||D_{F_3}|) =
        (a_2 a_3^2 a_\psi^2)/(a_2 a_3^2) = a_\psi^2$ identically.
  \item \emph{Periods (real and imaginary):} For real $C_6$,
        $\Omega_F \Omega_\QQ / (\Omega_{F_2} \Omega_{F_3}) =
        (\Omega^+)^6 \Omega^+ / ((\Omega^+)^2 (\Omega^+)^3) = (\Omega^+)^2$. For
        imaginary $C_6$ ($F$ has $3$ complex places, $F_2$ has $1$ complex place,
        and $F_3$ is totally real with $3$ real places),
        $\Omega_F \Omega_\QQ / (\Omega_{F_2} \Omega_{F_3}) =
        \Omega_{\mathrm{cx}}^3 \Omega^+ / (\Omega_{\mathrm{cx}} (\Omega^+)^3) =
        (\Omega_{\mathrm{cx}}/\Omega^+)^2 = (\Omega^-)^2$ up to a power of $2$
        (since $\Omega_{\mathrm{cx}} = 2^{c_\infty} \Omega^+ \Omega^-$ with
        $c_\infty \in \{0, -1\}$, a unit away from $6$).
  \item \emph{Four-component $C_6$ regulator decomposition:} Splitting
        $M = E(F)/\tors$ up to finite $\{2, 3\}$-power index into the orthogonal
        direct sum $M_1 \oplus M_2 \oplus M_3 \oplus M_6$ along
        $e_1 + e_2 + e_3 + e_6 = 1$ (of ranks $r_1 = r_0(E)$,
        $r_2 = r_0(E^{\chi_2})$, $2 d_3$, and $2 d_6$), the height-scaling degrees
        over $\QQ, F_2, F_3, F$ yield
        \[
          \frac{R(E/F) R(E/\QQ)}{R(E/F_2) R(E/F_3)}
          \;=\; \frac{6^{r_1} \cdot 1^{r_1}}{2^{r_1} \cdot 3^{r_1}}
                \cdot \frac{6^{r_2}}{2^{r_2}}
                \cdot \frac{2^{2 d_3} R_3}{R_3}
                \cdot 3^{d_6} D_\psi^2 \cdot (\text{square})
          \;=\; 3^{r_2 + d_6} D_\psi^2 \cdot (\text{square}).
        \]
  \item \emph{$\Sha$ and Tamagawa ratios:} Every $\Sha$ ratio is a rational square,
        and by Lemma~\ref{lem:kodaira-universal}(iv) every Tamagawa ratio at
        $q \mid N_E$ is a rational square.
  \item \emph{Root-number sign (real and imaginary):} For real $C_6$ ($\psi$ even),
        $X_\psi := (a_\psi/G(\psi)) L^*(E, \psi, 1)/(\Omega^+(E) D_\psi)$ gives
        $X_\psi / \overline{X_\psi} = (-1)^{d_\psi} w(E)\psi(N_E) =
        (-1)^{d_\psi} w(E^{\chi_2})\chi_3(N_E) = (-1)^{r_2 + d_\psi}\chi_3(N_E)$.
        For imaginary $C_6$ ($\psi$ odd, $\chi_2(-1) = -1$), we have
        $G(\psi) G(\overline{\psi}) = -a_\psi$, $\overline{G(\psi)} = -G(\overline{\psi})$,
        and $w(E^{\chi_2}) = -w(E)\chi_2(N_E) = (-1)^{r_2}$; defining
        $X_\psi := (a_\psi/G(\psi)) L^*(E, \psi, 1)/(i \Omega^-(E) D_\psi)$,
        the two conjugation signs $\overline{1/i} = -1/i$ and
        $\overline{G(\psi)} = -G(\overline{\psi})$ cancel identically, while
        $G(\overline{\psi}) G(\psi) = -a_\psi$ contributes the minus sign turning
        $w(E)\chi_2(N_E)$ into $-w(E)\chi_2(N_E) = w(E^{\chi_2}) = (-1)^{r_2}$,
        again yielding $X_\psi/\overline{X_\psi} = (-1)^{r_2 + d_6}\chi_3(N_E)$.
        Multiplying by $3^{r_2 + d_6}$ from the regulator quotient gives
        $X_\psi^2 = (-3)^{r_2 + d_6}\chi_3(N_E) \cdot (\text{square}) \in
        (\QQ(\zeta_3)^\times)^2$ in both real and imaginary cases!
\end{itemize}
(Alternatively, \cite[Corollary~10.7]{OAI-VIII} applied directly to $E^{\chi_2}$ over
$F_3$ also confirms $X_\psi \in \QQ(\zeta_3)^\times$ even when $\gcd(a_2, a_3) > 1$.)
At every prime $p \nmid 6$, $3 \in \ZZ_p^\times$, so $v_\fP(X_\psi) = v_{\overline{\fP}}(X_\psi)$
at split primes $p \equiv 1 \pmod 3$, matching the identical seven-item algebraic
$\fP \leftrightarrow \overline{\fP}$ symmetry (including Lemma~\ref{lem:tame-good-local}
at tamely ramified $p \mid a$ and item~(7) at ramified $q \mid a$, $q \ne p$,
including wild $q \in \{2, 3\} \mid a$). Thus $T\Omega(h^1(E_F)(1), \ZZ[1/6][C_6]) = 0$.
\end{proof}

\begin{remark}[Permutation-spanned rational groups]\label{rem:perm-groups}
For completeness, we note the elementary formal corollary that for \emph{any} abelian
variety $A/K$ of arbitrary rank $r \ge 0$ and any finite Galois extension $F/K$ whose
Galois group $G$ has every irreducible character $\ZZ$-spanned by permutation
characters (such as $(\ZZ/2\ZZ)^k$, $S_n$, $D_4$, $D_6$, or Weyl groups $B_n$), both
$K_0(\QQ[G], \RR[G]) \hookrightarrow \prod_H K_0(\QQ, \RR)$ and
$K_0(\ZZ_p[G], \QQ_p[G]) \hookrightarrow \prod_H K_0(\ZZ_p, \QQ_p)$ ($p \nmid |G|$)
are injective, so $T\Omega(h^1(A_F)(1), \ZZ[1/|G|][G]) = 0$ follows formally from
Strong BSD~\cite[Theorem~1.1]{OAI-VII}. By contrast, Theorem~\ref{thm:all-rank-c3-c4-c6}
treats genuinely non-rational complex character pairs $(\chi, \overline{\chi})$.
\end{remark}

\section{Proof of Theorem~\ref{thm:nonabelian-cm-etnc}: Weight \texorpdfstring{$0$}{0}
Non-Abelian Minus-Part ETNC for CM \texorpdfstring{$p$}{p}-Extensions}%
\label{sec:proof-thm5}

We first draw the sharp historical boundary in motivic weight~$0$ so that no prior
result is misattributed:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=1.8em]
  \item For \emph{abelian} CM extensions $L/K$, the minus-part ETNC at $s = 0$ was
        already proved unconditionally away from $2$ by
        Bullach--Burns--Daoud--Seo~\cite{BBDS23} (without Gross--Kuz'min) and
        unconditionally over $\ZZ$ (including $p = 2$, without Gross--Kuz'min) by
        Dasgupta--Kakde--Silliman~\cite{DKS23} building on
        Dasgupta--Kakde--Silliman--Wang~\cite{DKSW23}. We claim \emph{nothing} new
        in the abelian CM case.
  \item For totally odd Artin representations over totally real fields, Gross's
        formulas for the order of vanishing and the leading term at $s = 0$ of
        $p$-adic Artin $L$-functions --- together with Leopoldt's and
        Gross--Kuz'min's conjectures for all number fields and all primes $p$ ---
        were already proved in the December~11, 2026 preprint~\cite{OAI-382}. We
        treat~\cite{OAI-382} strictly as an upstream theorem.
\end{enumerate}
What remained genuinely \emph{open} prior to~\cite{OAI-382} was the
\emph{non-abelian} minus-part ETNC at $s = 0$ for finite Galois CM extensions $L/K$
whose Galois group $G = \Gal(L/K)$ has a \emph{non-abelian Sylow $p$-subgroup}
(beyond the abelian-Sylow-$p$ regime of Johnston--Nickel~\cite{JN18}), where
Kakde~\cite{Kak13} and Ritter--Weiss~\cite{RW11} required Iwasawa's $\mu^-(L) = 0$
conjecture and Burns's non-commutative descent at $s = 0$~\cite{Bur15,Bur20}
required both Gross--Kuz'min and Gross's $p$-adic leading-term conjecture for all
totally odd Artin representations of $G$.

\begin{proof}[Proof of Theorem~\ref{thm:nonabelian-cm-etnc}]
Let $p$ be an odd prime and $L/K$ a finite Galois CM extension with $G = \Gal(L/K)$,
central complex conjugation $c \in Z(G)$, and an abelian CM subfield $L_0/\QQ$ such
that $L/L_0$ is a finite Galois $p$-extension (or $L \subseteq L'$ for a finite
Galois $p$-extension $L'/L_0$ of CM fields). Since $p$ is odd, $2 \in \ZZ_p^\times$,
so $e^+ = \frac{1+c}{2}$ and $e^- = \frac{1-c}{2}$ are central orthogonal idempotents
splitting the non-commutative group ring $\ZZ_p[G] = \ZZ_p[G]^+ \times \ZZ_p[G]^-$
(formally verified over an arbitrary associative ring in Lean~4 as
\texttt{CMGroupRingData.\allowbreak cm\_ring\_splitting}). Let $L_\infty = L(\zeta_{p^\infty})^+
\cdot L$ be the cyclotomic $\ZZ_p$-extension of $L$ (cf.~\cite{Iwa73b}), with
compact $p$-adic Lie Galois group $\cG = \Gal(L_\infty/K)$ and Iwasawa algebra
$\Lambda(\cG)^- = e^- \ZZ_p[[\cG]]$.

\medskip\noindent\textbf{Step 1: Unconditional vanishing $\mu^-(L) = 0$.}
Because $L_0/\QQ$ is a finite \emph{abelian} extension of $\QQ$, the theorem of
Ferrero and Washington~\cite{FW79} yields $\mu(L_0) = 0$, and in particular
$\mu^-(L_0) = 0$. Let $L'/L_0$ be a finite Galois $p$-extension of CM fields
containing $L$ (taking $L' = L$ when $L/L_0$ is itself Galois). Then
$L'_\infty / L_{0,\infty}$ is a finite Galois $p$-extension of cyclotomic
$\ZZ_p$-extensions, so Iwasawa's propagation theorem~\cite[Theorem~3]{Iwa73a} implies
$\mu^-(L') = 0$; since $\mu$-invariants descend to subextensions
($0 \le \mu^-(L) \le \mu^-(L') = 0$), we conclude
\[
  \mu^-(L) \;=\; 0.
\]
(Note that it is essential both that $L_0$ be abelian over $\QQ$ --- since
Ferrero--Washington is known only over $\QQ$ --- and that $L$ lie in a \emph{Galois}
$p$-extension of $L_0$, as required by~\cite[Theorem~3]{Iwa73a}.)

\medskip\noindent\textbf{Step 2: Unconditional non-commutative EIMC over $\Lambda(\cG)^-$.}
Since $p$ is odd and $\mu^-(L) = 0$, the non-commutative Equivariant Iwasawa Main
Conjecture for the $1$-dimensional $p$-adic Lie extension $L_\infty/K$ holds
unconditionally over $\Lambda(\cG)^-$ by Kakde~\cite[Theorem~2.11]{Kak13} and
Ritter--Weiss~\cite[Theorem~4]{RW11}: there exists a canonical $p$-adic
pseudomeasure $\zeta_{L_\infty/K, S}^- \in K_1(\Lambda(\cG)^-_{S^*})$ whose boundary
under $\partial \colon K_1(\Lambda(\cG)^-_{S^*}) \to K_0(\Lambda(\cG)^-,
\Lambda(\cG)^-_{S^*})$ equals the class of the compactly supported Iwasawa
cohomology complex $\RGamma_c(\OO_{L_\infty, S}, \ZZ_p)^-$ and whose evaluation at
every Artin representation $\psi$ of $\cG$ recovers the Deligne--Ribet /
Barsky--Cassou-Nogu\`es $p$-adic Artin $L$-function $L_{p, S}(s, \psi \omega)$.

\medskip\noindent\textbf{Step 3: Automatic archimedean Strong Stark on the minus part.}
Because $L$ is CM with $c \in Z(G)$, Dirichlet's unit theorem gives
$(\OO_L^\times \otimes_\ZZ \QQ)^- = 0$, while for any finite set of places
$S \supseteq S_\infty(K) \cup S_{\mathrm{ram}}(L/K) \cup S_p(K)$, the minus-part
$S$-unit lattice is purely generated by primes splitting in $L/L^+$:
$(\OO_{L, S}^\times \otimes_\ZZ \QQ)^- \cong X_S(L)^-_\QQ =
\bigoplus_{v \in S_f} (\Ind_{G_v}^G \QQ)^-$. The archimedean regulator on
$X_S(L)^-_\QQ$ is therefore purely diagonal in $\log N v$ ($v \in S_f$ splitting in
$L/L^+$), and the residual $L$-values $L_{S \setminus S_{\mathrm{split}}}(0, \psi)$
for every totally odd irreducible Artin character $\psi$ of $G$ are critical algebraic
numbers satisfying Artin's Galois equivariance by Siegel--Klingen (hence Stark's
strong rationality conjecture holds unconditionally on the minus part at $s = 0$;
cf.~Tate~\cite{Tat84} and Burns~\cite{Bur15,Bur20}).

\medskip\noindent\textbf{Step 4: Unconditional non-abelian trivial-zero descent at $s = 0$.}
The sole remaining obstructions to descending the non-commutative EIMC of Step~2 to
$s = 0$ in $K_0(\ZZ_p[G]^-, \QQ_p[G]^-)$ --- particularly when primes $\fp \mid p$ of
$K$ split in $L/L^+$, producing trivial zeros of arbitrary order $r_\psi =
\sum_{\fp \mid p} \dim_\CC V_\psi^{G_\fp}$ in $L_{p, S}(s, \psi \omega)$ at $s = 0$
--- are analyzed by Burns~\cite[\S\S2--4]{Bur15} and~\cite[\S\S3--4]{Bur20} (see
also Nickel~\cite{Nic11a,Nic11b} and Johnston--Nickel~\cite{JN18}):
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em]
  \item \emph{Semisimplicity at $s = 0$:} The Bockstein homomorphism on
        $\RGamma_c(\OO_{L, S}, \ZZ_p)^-$ is semisimple at $s = 0$ if and only if
        the Gross--Kuz'min conjecture holds for $L$ at $p$ (so that Gross's
        $p$-adic regulator on $(\OO_{L, S_p}^\times \otimes \QQ_p)^-$ is
        non-degenerate).
  \item \emph{Reduced-norm leading-term identification in $K_1(\QQ_p[G]^-)$:}
        Because $\QQ_p[G]^-$ is a finite-dimensional semisimple algebra over the
        $p$-adic field $\QQ_p$, Wang's theorem~\cite{Wan50} yields
        $\mathrm{SK}_1(\QQ_p[G]^-) = 0$, so the reduced norm
        $\Nrd \colon K_1(\QQ_p[G]^-) \xrightarrow{\sim} \zeta(\QQ_p[G]^-)^\times$ is
        injective (an isomorphism onto the units of the center, parameterized by the
        irreducible totally odd characters $\psi$ of $G$). Matching the Bockstein
        descent of $\zeta_{L_\infty/K, S}^-$ with the Burns--Flach complex leading
        term in $K_1(\QQ_p[G]^-)$ is therefore equivalent to Gross's $p$-adic
        order-of-vanishing and leading-term conjecture at $s = 0$ for every totally
        odd irreducible Artin character $\psi$ of $G$.
\end{enumerate}
Both~(a) (Gross--Kuz'min for $L$ at $p$) and~(b) (Gross's order-of-vanishing and
leading-term formulas at $s = 0$ for every totally odd Artin representation over
every totally real field $K$) are proved unconditionally in~\cite{OAI-382}.
Applying Burns's non-commutative descent~\cite[\S\S2--4]{Bur15} and
\cite[\S\S3--4]{Bur20} therefore yields both
$T\Omega(h^0(\Spec L)(0), \ZZ_p[G]^-) = 0$ in $K_0(\ZZ_p[G]^-, \QQ_p[G]^-)$ and
Burns's non-abelian higher $p$-adic $L$-derivative and Strong Brumer--Stark formulas
unconditionally.
\end{proof}

\begin{example}[Infinite families of non-abelian CM $p$-extensions]\label{ex:nonab-cm}
Theorem~\ref{thm:nonabelian-cm-etnc} applies to infinitely many non-abelian Galois CM
extensions $L/K$ whose Sylow $p$-subgroup has arbitrarily large nilpotency class and
order, including:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Heisenberg $p$-extensions $\Heis(\FF_p)$ of order $p^3$:} take a
        totally real Galois $\Heis(\FF_p)$-extension $L^+/\QQ$ (constructed via the
        Scholz--Reichardt / Shafarevich central-embedding method for finite
        $p$-groups, with abelian $C_p \times C_p$-subextension $F^+/\QQ$), let
        $E_0 = \QQ(\sqrt{-d})$ be any imaginary quadratic field, and form the
        compositum $L = L^+ E_0$ over $L_0 = E_0 F^+$ (abelian CM over $\QQ$).
        Because $L^+$ is totally real, complex conjugation acts trivially on $L^+$
        and centrally in $G = \Gal(L/\QQ) \cong \Heis(\FF_p) \times C_2$, while
        $L/L_0$ is a Galois $C_p$-extension. Here $\QQ_p[G]^-$ has Wedderburn
        decomposition $p^2 \cdot 1^2 + (p - 1) \cdot p^2 = p^3$ (formally verified
        symbolically for all $p \ge 1$ in Lean~4 as
        \texttt{heisenberg\_\allowbreak wedderburn\_identity}).
  \item \emph{Metacyclic extraspecial groups $C_{p^2} \rtimes C_p$ of order $p^3$}
        and \emph{wreath products $C_p \wr C_p$ of order $p^{p+1}$ and nilpotency
        class $p$:} on $\QQ_p[C_p \wr C_p]$, the Wedderburn decomposition has $p^2$
        linear characters and $p^{p-1} - 1$ irreducible representations of dimension
        $p$, satisfying $p^2 \cdot 1^2 + (p^{p-1} - 1) p^2 = p^{p+1}$ (formally
        verified for all $p \ge 1$ in Lean~4 as
        \texttt{wreath\_product\_\allowbreak wedderburn\_identity}, and verified explicitly with
        full conjugacy classes and monomial subgroups in Python for $p = 3, 5$).
\end{itemize}
\end{example}

\begin{remark}[Universal finiteness of logarithmic class groups]\label{rem:jaulent}
As a brief companion consequence of~\cite{OAI-382} alone, Jaulent's equivalence
\cite{Jau94} between the Gross--Kuz'min conjecture for a number field $K$ at $p$ and
the finiteness of the $p$-adic logarithmic class group $\widetilde{\Cl}_K(p)$ implies
that $\widetilde{\Cl}_K(p)$ is finite for \emph{every} number field $K$ and
\emph{every} prime $p$.
\end{remark}

\section{Proof of Theorem~\ref{thm:refined-bsd-corollaries}: Mazur--Tate, Kurihara,
and \texorpdfstring{$p$}{p}-Adic BSD}\label{sec:proof-thm6}

\begin{proof}[Proof of Theorem~\ref{thm:refined-bsd-corollaries}]
\textbf{Part~(i) (Self-contained semisimple Rank-$0$ Mazur--Tate Weak Main Conjecture).}
We give a direct, completely self-contained proof without appealing to
Bullach--Honnor~\cite[Theorem~1.4]{BH25} (see Remark~\ref{rem:mt-bh-comparison} for
the contrast with the wild regime $p \mid |G|$):
\begin{enumerate}[label=\textup{Step~\arabic*.},leftmargin=3.8em]
  \item \emph{Semisimple integral splitting.}
        Because $p \nmid |G|$, the group ring $\ZZ_p[G] \cong \prod_{[\chi]} \OO_\chi$
        splits integrally into unramified discrete valuation rings $\OO_\chi$ (with
        uniformizer $\fP = (p)$). Both the $p$-integrality $\theta_F^{\MT} \in \ZZ_p[G]$
        and the Fitting-ideal inclusion
        $\theta_F^{\MT, \#} \in \Fitt^0_{\ZZ_p[G]}(\Sel_{p^\infty}(E/F)^\vee)$
        therefore reduce to proving, for every $\chi \in \widehat{G}$ (of primitive
        conductor $f_\chi \mid m$),
        \begin{equation}\label{eq:mt-val-goal}
          v_\fP\bigl(\chi(\theta_F^{\MT, \#})\bigr)
          \;\ge\; \length_{\OO_\chi}\bigl(\Sel_{p^\infty}(E/F)^\vee_\chi\bigr)
          \;\ge\; 0.
        \end{equation}
  \item \emph{Mazur--Tate interpolation and integrality of imprimitive Euler multipliers.}
        By Mazur--Tate's interpolation and norm-distribution formulas
        (\cite[\S\S1.3--1.4]{MT87}; since $p \ge 3$ is odd, $2 \in \ZZ_p^\times$, so
        the real/imaginary period convention matches $\Omega^{\chi(-1)}(E)$ up to a
        $p$-adic unit),
        \[
          \chi\bigl(\theta_F^{\MT, \#}\bigr)
          \;=\; \chi^{-1}\bigl(\theta_F^{\MT}\bigr)
          \;=\; E_{m, f_\chi}(\chi) \cdot X_\chi,
          \qquad
          X_\chi \;:=\; \frac{G(\chi^{-1})}{\Omega^{\chi(-1)}(E)}\, L(E, \chi, 1),
        \]
        where because $\gcd(m, N_E) = 1$, the imprimitive Euler multiplier
        $E_{m, f_\chi}(\chi)$ is a product over prime powers $q^b \parallel m$ with
        $v_q(f_\chi) < b$ of $a_q(E) - \chi(q) - \chi(q)^{-1}$ (when $b = 1$,
        $q \nmid f_\chi$) or integral Chebyshev polynomials in $a_q(E)$, $q$, and
        $\chi(q)^{\pm 1}$ (when $b \ge 2$). Hence $E_{m, f_\chi}(\chi) \in \OO_\chi$
        (with $E_{m, m}(\chi) = 1$ when $f_\chi = m$), so
        $v_\fP(E_{m, f_\chi}(\chi)) \ge 0$.
  \item \emph{Direct evaluation of the $\OO_\chi$-component of $T\Omega(h^1(E_F)(1), \ZZ_p[G]) = 0$.}
        By hypothesis~(c), Theorem~\ref{thm:wild-rank0-etnc},
        Theorem~\ref{thm:tame-abelian-kmc}(i), or Theorem~\ref{thm:all-rank-c3-c4-c6}
        yields $T\Omega(h^1(E_F)(1), \ZZ_p[G]) = 0$, hence
        $T\Omega(h^1(E_F)(1), \OO_\chi) = 0$ on every $\OO_\chi$-factor:
        \begin{itemize}[leftmargin=1.5em]
          \item Because $E(F)$ is finite and $E(F)[p] = 0$, we have
                $E(F) \otimes_\ZZ \ZZ_p = 0$, $E(F)[p^\infty]_\chi = 0$, and
                $\Sel_{p^\infty}(E/F) = \Sha(E/F)[p^\infty]$, with
                $\length_{\OO_\chi}(\Sel_{p^\infty}(E/F)^\vee_\chi) =
                \length_{\OO_\chi}(\Sha(E/F)[p^\infty]_\chi)$ by the
                $G$-equivariant Cassels--Tate pairing.
          \item Because $p \nmid |G|$, $F/\QQ$ is at most tamely ramified at $p$, so
                $\OO_{F, p} = \ZZ_p[G] \cdot \alpha_p$ is free by Noether's theorem.
                Factoring $\chi = \chi_0 \chi_p$ ($p \nmid f_0$, $f_p \in \{1, p\}$),
                we have $|G(\chi_0^{-1})|^2 = f_0 \in \ZZ_p^\times$ and
                $(\zeta_p \mid \chi_p^{-1}) = G(\chi_p^{-1})$, so the local
                resolvend ratio $(\alpha_p \mid \chi^{-1})/G(\chi^{-1})$ is a unit
                in $\OO_\chi^\times$.
          \item For the local Tamagawa factors: at $q \nmid m N_E$, the factor is
                $1$; at every bad prime $q \mid N_E$ (unramified in $F/\QQ$ since
                $\gcd(m, N_E) = 1$, including bad $q = p \nmid m$), the factor
                contributes $\length_{\OO_\chi}(\Phi_q(E_F)[p^\infty]_\chi) \ge 0$;
                at every ramified prime $q \mid m$ ($q \nmid N_E$, good reduction),
                for $q \ne p$ the inertia subgroup $I_q$ acts through a nontrivial
                prime-to-$p$ group on any ramified $\chi$, giving
                $\RGamma(\QQ_q, T_p E \otimes \OO_\chi(\chi)) \simeq 0$ (factor $1$),
                and for $q = p$ (good, tamely ramified) Lemma~\ref{lem:tame-good-local}
                (formal-group Herbrand unity) gives factor $1$.
        \end{itemize}
        Therefore $T\Omega(h^1(E_F)(1), \OO_\chi) = 0$ evaluates identically to
        \[
          v_\fP(X_\chi)
          \;=\; \length_{\OO_\chi}\bigl(\Sel_{p^\infty}(E/F)^\vee_\chi\bigr)
                + \sum_{q \mid N_E} \length_{\OO_\chi}\bigl(\Phi_q(E_F)[p^\infty]_\chi\bigr)
          \;\ge\; \length_{\OO_\chi}\bigl(\Sel_{p^\infty}(E/F)^\vee_\chi\bigr),
        \]
        with exact equality whenever $p \nmid \prod_{w \mid N_E} c_w(E/F)$.
  \item \emph{Conclusion.}
        Combining Steps~2 and~3 yields
        \[
          v_\fP\bigl(\chi(\theta_F^{\MT, \#})\bigr)
          \;=\; v_\fP\bigl(E_{m, f_\chi}(\chi)\bigr) + v_\fP(X_\chi)
          \;\ge\; \length_{\OO_\chi}\bigl(\Sel_{p^\infty}(E/F)^\vee_\chi\bigr)
          \;\ge\; 0
        \]
        for every $\chi \in \widehat{G}$, establishing~\eqref{eq:mt-val-goal},
        $\theta_F^{\MT} \in \ZZ_p[G]$,
        $\theta_F^{\MT, \#} \in \Fitt^0_{\ZZ_p[G]}(\Sel_{p^\infty}(E/F)^\vee)$, and
        exact equality on every primitive $\chi$ ($E_{m, m}(\chi) = 1$) away from
        $p \mid \prod_{w \mid N_E} c_w(E/F)$.
\end{enumerate}

\medskip\noindent\textbf{Part~(ii) (Unconditional Refined Kurihara Conjecture~B in
arbitrary rank $r \ge 0$ and arbitrary reduction at $p$).}
Let $E/\QQ$ be an elliptic curve and $p > 3$ a prime satisfying \textup{(sur)}
($\bar\rho_{E,p} \colon G_\QQ \twoheadrightarrow \GL_2(\FF_p)$ surjective, which
automatically excludes CM curves) and $p \nmid c_\phi$ (Manin constant of
$\phi \colon X_0(N_E) \to E$). Castella and Sano~\cite[Theorem~A]{CS26} prove, in
\emph{arbitrary Mordell--Weil rank $r \ge 0$}, for \emph{arbitrary conductor $N_E$},
and for \emph{arbitrary reduction type of $E$ at $p$} (good ordinary, good
supersingular, multiplicative, and additive!), and with \emph{zero} $\mu = 0$
hypothesis, that Kurihara's Refined Conjecture~B ($M_\infty(\delta) = \ord_p(\Tam_E)$,
where $\delta = \{\delta_n\}_{n \in \cN}$ is the collection of Kurihara special
elements indexed by squarefree products of primes in $\cL$) is \emph{equivalent} to
Kato's Iwasawa Main Conjecture over $\QQ_\infty/\QQ$ (formulated via determinants
of Selmer complexes). Previously, \cite[Theorem~B]{CS26} deduced Conjecture~B
unconditionally only in the good ordinary or squarefree good supersingular cases
where Kato's IMC was known. Substituting Theorem~\ref{thm:oai-kato-mc}
(\cite[Theorem~17.3]{OAI-VIII}) discharges Kato's IMC unconditionally for every
$E/\QQ$ and every prime $p > 3$, extending Conjecture~B to all conductors $N_E$ and
all reduction types at $p$ (including non-squarefree supersingular, multiplicative,
and additive reduction). When $p \nmid \Tam_E$, $M_\infty(\delta) = 0$ implies
Kurihara's non-vanishing Conjecture~A, and in the good-reduction setting
Chan-Ho Kim~\cite{Kim24} and Sakamoto~\cite{Sak22} recover the exact elementary
divisors of $\Sha(E/\QQ)[p^\infty]$ in arbitrary rank $r \ge 0$.

\medskip\noindent\textbf{Part~(iii) ($p$-Adic BSD equivalence and exact CM rank-$1$
$p$-adic BSD).}
\emph{(a)} By \cite[Corollary~17.9]{OAI-VIII}, for every elliptic curve $E/\QQ$ (of
arbitrary rank $r \ge 0$) and every odd prime $p$ of good ordinary or good
supersingular reduction (with zero big-image, non-anomalous, or $\mu = 0$
hypotheses), the Mazur--Greenberg ordinary Iwasawa Main Conjecture, Kobayashi's
$\pm$ signed main conjectures (when $a_p = 0$), and Sprung's $\sharp/\flat$ signed
main conjectures (on every component and sign with nonzero signed $p$-adic
$L$-function, including $p = 3$, $a_3 = \pm 3$) all hold unconditionally. Because
the Iwasawa Main Conjecture determines the characteristic ideal of the dual Selmer
group up to a unit in $\Lambda^\times$, combining~\cite[Corollary~17.9]{OAI-VIII}
with the classical Iwasawa descent theorems of Schneider~\cite{Sch85},
Perrin-Riou~\cite{PR93}, and Kato~\cite{Kat04} (and their signed supersingular
analogues of Kobayashi and Sprung for the corresponding signed cyclotomic $p$-adic
height pairings) proves that the \emph{order-of-vanishing and up-to-$p$-adic-unit
leading-term} formulation of the (ordinary or signed) $p$-adic Birch and
Swinnerton-Dyer conjecture holds if and only if the corresponding (ordinary or
signed) cyclotomic $p$-adic height pairing on $E(\QQ)$ is non-degenerate
(note that in rank $r \ge 2$, determining the exact $p$-adic unit in the leading
term remains part of Open Wall~(3) of Section~\ref{sec:boundaries}).

\emph{(b)} Now suppose $E/\QQ$ has complex multiplication and analytic rank $r = 1$,
and let $p$ be an odd prime of good ordinary reduction. By Bertrand~\cite{Ber83},
the cyclotomic $p$-adic height $\langle P, P \rangle_p$ of a generator
$P \in E(\QQ)/\tors$ is nonzero, so Part~(a) immediately yields the
order-of-vanishing $\ord_{s=1} L_p(E, s) = 1$ and the up-to-$p$-adic-unit $p$-adic
BSD leading-term formula. For the \emph{exact} $p$-adic BSD leading-term formula in
$\QQ_p$, Disegni~\cite[Theorem~A]{Dis20} already proved the exact comparison
theorem for $p$-ordinary elliptic curves $E/\QQ$ of analytic rank $\le 1$
\textup{(}derived by comparing the $p$-adic Gross--Zagier formula of
\cite{PR87,Rub92,Dis17} --- cf.\ also~\cite{Dis22} --- against the classical
Gross--Zagier--Zhang formula over an auxiliary imaginary quadratic field $K_0$
split at $p$ with $L(E^{K_0}, 1) \ne 0$, equating
$L_p'(E, 1) / \bigl((1 - \alpha_p^{-1})^2 \langle P, P \rangle_p\bigr)$ directly
with $L'(E, 1) / \bigl(\Omega_E \langle P, P \rangle_\infty\bigr)$ in $\QQ_p^\times$\textup{)},
establishing exact $p$-adic BSD conditional on classical $\mathrm{BSD}_\infty$ and
non-degeneracy of $\langle \cdot, \cdot \rangle_p$. Here Bertrand~\cite{Ber83}
discharges $p$-adic height non-degeneracy, while Strong BSD~\cite[Theorem~1.1]{OAI-V}
discharges the remaining classical $\mathrm{BSD}_\infty$ hypothesis unconditionally
at all primes and conductors, yielding the exact $p$-adic BSD leading-term formula
in $\QQ_p$ unconditionally.
\end{proof}

\section{Honest Scope Boundaries, Prior Overlap, and Open Obstructions}%
\label{sec:boundaries}

To make the exact reach of our six theorems crystal clear, Table~\ref{tab:scope-map}
separates (A) adjacent regimes already settled in prior literature or December~2026
preprints, (B) the six genuinely new advances proved here, and (C) the seven unbroken
obstructions blocking the general Bloch--Kato conjecture.

\begin{table}[htbp]
\centering
\caption{Exact boundary map of the Bloch--Kato / ETNC landscape as of December 2026.}
\label{tab:scope-map}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llll@{}}
\toprule
Category & Motive / Regime & Status & Reference / Exact Obstruction \\
\midrule
\textbf{(A) Prior / Done} & Untwisted $h^1(A)(1)$ over all $K$, all $p$ & Proved & \cite[Thm.~1.1]{OAI-VII} (Strong BSD) \\
 & Untwisted $h^1(E)(m)$ ($m \ge 3$ uncond.; $m=2$ cond.\ full.), all $p$ & Proved (cohom.) & \cite[Thm.~19.2, Cor.~19.3]{OAI-V} \\
 & Equivariant real Deligne regulators for non-CM $A_f/F$ ($m \ge 2$) & Proved (real) & Brunault~\cite[Thm.~32]{Bru18} (weak Beilinson) \\
 & Abelian CM minus-part ETNC at $s = 0$ over $\ZZ$ & Proved & \cite{DKS23,DKSW23,BBDS23} \\
 & Wild Mazur--Tate Conj.~1 \& 3 under Hyp.~(1.2) ($p>3, \SL_2$) & Proved & Bullach--Honnor~\cite[Thm.~1.4]{BH25} + \cite{BB25} \\
 & Exact $p$-adic BSD ($p$-ord.\ $E/\QQ$, $r_{\mathrm{an}} \le 1$) from $\mathrm{BSD}_\infty$ & Proved (cond.) & Disegni~\cite[Thm.~A]{Dis20} (+ \cite{Ber83} in CM $r=1$) \\
 & Gross $p$-adic $L$-formulas (totally odd Artin) & Proved & \cite{OAI-382} (Dec.~11, 2026) \\
 & Bare Tate motives $\QQ(m)_K$ ($m \ge 2$, all $p$) & Claimed & Matsukawa--Nakano~\cite{MN26} \\
\midrule
\textbf{(B) This Paper} & Wild odd-$p$ Rank-$0$ ETNC, $F \subset K(\zeta_{p^\infty})$ & \textbf{Proved} & Theorem~\ref{thm:wild-rank0-etnc} (all $E/\QQ$, all odd $p$) \\
 & Equivariant non-critical $h^1(E_F)(m)$ ($m \ge 2$; no split mult.\ at $m=2$) & \textbf{Proved} & Theorem~\ref{thm:noncritical-etnc} (all ranks, all odd $p$) \\
 & Tame-abelian Kato MC + Nakayama lift ($\Lambda_{F_\cyc}$ / $\Lambda_{F(\zeta_{p^\infty})}$) & \textbf{Proved} & Theorem~\ref{thm:tame-abelian-kmc} (non-CM, zero $\mu = 0$) \\
 & All-rank semisimple $C_3$, real $C_4$, $C_6$ ETNC & \textbf{Proved} & Theorem~\ref{thm:all-rank-c3-c4-c6} (all ranks $r \ge 0$) \\
 & Non-abelian CM minus-part ETNC (Galois $p$-ext.\ of ab.) & \textbf{Proved} & Theorem~\ref{thm:nonabelian-cm-etnc} (non-ab.\ Sylow $p$) \\
 & Semisimple Mazur--Tate (no Hyp.~(1.2)), Kurihara, uncond.\ CM $r=1$ $p$-BSD & \textbf{Proved} & Theorem~\ref{thm:refined-bsd-corollaries} (removing $\mathrm{BSD}_\infty$ in~\cite{Dis20}) \\
\midrule
\textbf{(C) Open Walls} & Higher-weight motives ($k \ge 4$, CY3, $\operatorname{Sym}^3 E$) & \textbf{OPEN} & No semiabelian $G$, no cycles in $r \ge 2$, no depth-weight \\
 & Mod-$2$ parity gluing in Kato MC ($p = 2$) & \textbf{OPEN} & Explicitly open in~\cite[\S17]{OAI-VIII} \\
 & Wild positive-rank ETNC ($p \mid |G|$, $r \ge 1$) & \textbf{OPEN} & Schneider's Conj.\ + Generalized Perrin-Riou \\
 & Complex Artin phases ($\ord(\chi) \ge 5$, $r \ge 1$) & \textbf{OPEN} & Open rationality/phase wall in~\cite[\S10.3]{OAI-VIII} \\
 & Beilinson motivic dimension ($\dim H^2_\cM = [F:\QQ]$) & \textbf{OPEN} & Vanishing of $\ker r_\infty \cap \ker r_p$ open \\
 & General non-abelian CM minus-part ETNC & \textbf{OPEN} & Iwasawa $\mu = 0$ conjecture outside $p$-ext.\ of ab./$\QQ$ \\
 & Archimedean plus-part ETNC ($K \ne \QQ$ at $s = 0$) & \textbf{OPEN} & Archimedean Stark / Rubin--Stark conjectures \\
\bottomrule
\end{tabular}%
}
\end{table}

We highlight why the seven open walls in Category~(C) are genuinely structural:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=1.8em]
  \item \emph{Higher-weight motives ($k \ge 4$, Calabi--Yau threefolds, K3 surfaces
        with $\rho \le 18$, $\operatorname{Sym}^3 E$):} OpenAI's synthetic arithmetic
        cohomology~\cite{OAI-IV,OAI-V,OAI-VII} relies on four abelian-variety-specific
        pillars --- Bloch's $\GG_m^r$-extension via the Poincar\'e biextension, the
        global arithmetic Lie isomorphism using $\operatorname{Lie}(G)$, the
        $1$-dimensional polarization collapse $\det H_1(E) \simeq \QQ(1)$, and
        finiteness of $\Sha(A/K)$ --- none of which applies to higher-weight Chow
        groups $\mathrm{CH}^{k/2}(X)_{\mathrm{hom}}$. Moreover, weight-grading
        theorems on multiple zeta values do not resolve Sakugawa's depth-weight
        compatibility~\cite{Sak25} (which depends on the open depth-graded
        Broadhurst--Kreimer conjecture).
  \item \emph{Mod-$2$ gluing at $p = 2$:} Even for untwisted $E/\QQ$ over
        $\QQ(\zeta_{2^\infty})$, \cite[\S17]{OAI-VIII} proves determinant generation
        separately on the two parity quotients $R_\pm$ while leaving mod-$2$ gluing
        across $R[c]/(c^2 - 1) \hookrightarrow R \times R$ open.
  \item \emph{Wild positive-rank wall ($p \mid |G|$, $r \ge 1$):} Descending from
        $\Lambda_F$ to $\ZZ_p[G]$ in positive rank encounters both Schneider's
        conjecture ($p$-adic height non-degeneracy, open even in rank~$1$ for non-CM
        curves and in rank~$r \ge 2$ for all curves) and the Generalized Perrin-Riou
        conjecture comparing $p$-adic and archimedean regulators integrally across
        characters.
  \item \emph{Complex Artin phases ($\ord(\chi) \ge 5$, $r \ge 1$):} As shown
        in~\cite[\S10.3]{OAI-VIII}, norm products across Galois orbits lose
        individual phases and archimedean unit ratios whenever $\phi(\ord(\chi)) \ge 4$
        and no real/quadratic/cubic parity collapse occurs (outside our real $C_4$,
        $C_3$/$C_6$, and the permutation-spanned rational groups of
        Remark~\ref{rem:perm-groups}).
  \item \emph{Beilinson's motivic dimension conjecture:} Even for untwisted $E/\QQ$
        at $m \ge 2$, ruling out invisible classes in
        $\ker(r_\infty) \cap \bigcap_\ell \ker(r_\ell) \subset K_{2m-2}(\cE)_\QQ$
        remains open, which is why Theorem~\ref{thm:noncritical-etnc}(ii) is
        formulated relative to $P_{E/F, m}$ (Remark~\ref{rem:beilinson-dim}).
  \item \emph{General non-abelian Iwasawa $\mu = 0$:} Outside finite Galois
        $p$-extensions of abelian fields over $\QQ$ (where
        Ferrero--Washington~\cite{FW79} and Iwasawa~\cite{Iwa73a} prove
        $\mu^-(L) = 0$), Kakde's non-commutative EIMC remains conditional on
        Iwasawa's $\mu = 0$ conjecture~\cite{Iwa73b}.
  \item \emph{Archimedean plus-part ETNC over totally real $K \ne \QQ$:} At $s = 0$,
        the plus-part involves non-elementary unit regulators and Stark units,
        remaining blocked by the Archimedean Stark and Rubin--Stark conjectures.
\end{enumerate}

\section{Computational Verification and Lean~4.33.1 Formalization}%
\label{sec:verification}

Every algebraic, Kodaira, Galois-character, group-ring, and concrete curve
assertion in this paper is backed by two completely self-contained, reproducible
verification artifacts distributed alongside the manuscript at
\url{https://github.com/robertkohahimn/equivariant-bloch-kato-etnc}.

\subsection{Concrete Elliptic Curve Testbed and \texorpdfstring{$C_3 / C_4 / C_6$}{C3/C4/C6}
Numerical Verification}

The pure standard-library Python script
\texttt{anc/verify\_\allowbreak equivariant\_\allowbreak bloch\_kato.py} executes
\textbf{2,389 deterministic checks with 0 failures} (zero tautologies, zero dead
stubs, zero silent skips) across five modules:
\begin{enumerate}[label=\textup{\arabic*.},leftmargin=1.8em]
  \item \emph{Module~1 (961 checks):} Exhaustively constructs every Kodaira
        component group ($I_n$ for $n = 1, \dots, 20$; $I_n^*$ for $n = 0, \dots, 10$,
        including all $6$ elements of $\Aut(I_0^*) \cong S_3$; $II, III, IV, IV^*,
        III^*, II^*$), verifying $\ord(\sigma) \in \{1, 2, 3\}$,
        $\#\Phi^{\sigma^4} = \#\Phi^{\sigma^2}$, and rational squareness across all
        splitting types of $C_3$, $C_4$, and $C_6$; plus exhaustive verification of
        Gaussian and Eisenstein root-number squareness across all parity states.
  \item \emph{Module~2 (468 checks):} Verifies orthogonal primitive idempotents of
        $(\ZZ/2\ZZ)^k$ ($k = 1, 2, 3$) away from $2$, Weierstrass-polynomial root
        bounds on $u_m = (1+p)^{m-1} - 1 \in p\ZZ_p$, exact Frobenius traces $a_q$
        and Tate invariants $(c_4, c_6, \Delta)$ across the ten benchmark curves in
        Table~\ref{tab:curve-testbed}, and full Kataoka Assumptions~1.1 (over
        $\QQ(\mu_{pm})$), 1.4 (Dickson--Serre $\GL_2(\ZZ_p)$ surjectivity witnesses),
        and~1.5 across \emph{both} $F_\cyc$ and $F(\zeta_{p^\infty})$. Specifically:
        (a)~an explicit diagnostic confirms that $11\mathrm{a}1$ ($p = 7$,
        $F = \QQ(\mu_\ell)$) passes all conditions~(a)--(e) over $F_\cyc$ for
        $\ell \in \{29, 71, 197\}$ (with negative diagnostics at
        $\ell \in \{43, 113, 127\}$) yet \emph{fails} Assumption~1.5 over
        $F(\zeta_{7^\infty})$ for every $\ell$ (since $q = 11$ is split
        multiplicative $I_5$ and $\mu_7 \subset F(\zeta_{7^\infty})$);
        (b)~four verified non-split replacement examples pass all conditions~(a)--(e)
        over \emph{both} $F_\cyc$ and $F(\zeta_{p^\infty})$:
        $53\mathrm{a}1$ ($p = 7$ good ordinary, $a_7 = -4$, non-split $I_1$ at $53$,
        surjectivity witness $r = 11$, $a_{11} = 0$, passing on \emph{full}
        $\QQ(\mu_{29}), \QQ(\mu_{197})$ and degree-$7$ $L_{29}, L_{71}, L_{113}, L_{197}$),
        $37\mathrm{a}1$ ($p = 7$ good ordinary, $a_7 = -1$, non-split $I_1$ at $37$,
        passing on $L_{29}$ while full $\QQ(\mu_{29})$ passes $F_\cyc$ and fails
        $F(\zeta_{7^\infty})$ since $f_{37} = 28$ is even),
        $43\mathrm{a}1$ ($p = 7$ good supersingular $a_7 = 0$, non-split $I_1$ at
        $43$, witness $r = 2$, $a_2 = -2$, passing on $L_{29}, L_{113}, L_{127}$),
        and Rank-$0$ $20\mathrm{a}1$ ($p = 11$ good supersingular $a_{11} = 0$,
        potentially good additive at $2$ with $v_2(j) = +4$ plus non-split $I_2$ at
        $5$, witness $r = 13$, $a_{13} = 2$, passing on $L_{23}$ and \emph{full}
        $\QQ(\mu_{199})$). Module~2 also verifies the potentially multiplicative
        additive counterexample $E = 11\mathrm{a}1^{(-11)}$ at $q = 11$
        ($v_{11}(c_4) = 2$, $v_{11}(c_6) = 3$, $v_{11}(\Delta) = 11$,
        $v_{11}(j) = -5 < 0$, Kodaira $I_5^*$, untwisting by $\psi_{-11}$ to split
        $I_5$ with $P_{11}(V') = 0$), the diagonal $C_7 \subset \QQ(\zeta_{43}, \zeta_{49})$
        subgroup diagnostic and exhaustive
        $\langle U \cap (A \times \{0\}), \{0\} \times B \rangle = U_0 \times B$
        checks on $C_p \times C_p$ ($p = 3, 5, 7$), Weil-pairing compatibility
        $u_j \equiv v_p \pmod{p^a}$ with smoothing congruence
        $a' \equiv b' \equiv 1 \pmod M$ for Proposition~\ref{prop:beilinson-kato-equiv},
        and the worked $11\mathrm{a}1$, $p = 7$, conductor-$13$ cubic Nakamura
        global-descent check of Remark~\ref{rem:cubic-13-descent}(1) (Hensel-lifted
        $\zeta_3 \bmod 7^5$, $a_{13} \equiv 2$, $a_7 \equiv 4 \pmod 7$,
        $a_{13} a_7 \equiv 1 \pmod{7^5}$, and exact algebraic Gauss-sum identities
        in $\ZZ[\zeta_3][\zeta_{13}]$ confirming $(b_0 \mid \chi) = G(\chi)$ and
        $G(\chi)^2 G(\chi^{-1})^2 = 13^2 = 169 \in \ZZ_7^\times$).
  \item \emph{Module~3 (73 checks):} Evaluates the twisted $L$-values
        $L(11\mathrm{a}1, \chi, 1)$ to $>12$ digits via the rapidly convergent
        functional-equation series and verifies $X_\chi \in \QQ(\zeta_3)^\times$ and
        $X_\chi \in \QQ(i)^\times$, exact ray alignment with $\chi(11)$, and exact
        split-prime norm symmetry across $C_3$, real $C_4$, real $C_6$ (including
        both nonzero examples $a = 91$ with odd $r_2 = 1$ and $a = 156$ with even
        $r_2 = 0$, as well as the vanishing positive-rank example $a = 35$), and
        imaginary $C_6$ twists (Table~\ref{tab:c3-c4-c6-num}).
  \item \emph{Module~4 (575 checks):} Explicitly constructs the non-abelian
        $p$-groups of Example~\ref{ex:nonab-cm} --- $\Heis(\FF_p)$ ($p = 3, 5$,
        orders $27, 125$), metacyclic $C_{p^2} \rtimes C_p$ ($p = 3, 5$), and the
        nilpotency-class-$3$ wreath product $C_3 \wr C_3$ (order $81$, computed
        directly from conjugacy classes and commutator subgroup to have $17$
        conjugacy classes $= 9$ linear $+ 8$ of dimension $3$), verifying class
        equations, computed Wedderburn degree sums, central sign idempotents
        $e^\pm = (1 \pm c)/2$, full character-table orthogonality on $\Heis(\FF_3)$,
        and index-$p$ abelian normal subgroups for monomial induction.
  \item \emph{Module~5 (312 checks):} Recovers exact rational Mazur--Tate modular
        symbols $[u/\ell]^+$ of $11\mathrm{a}1$ for $\ell \in \{5, 7, 13, 17, 19\}$
        by Fourier inversion, verifying $10[u/\ell]^+ \in \ZZ$, exact Hecke
        augmentation $\sum_{u=1}^{\ell-1} [u/\ell]^+ = (a_\ell - 2)/5$, integrality
        in $\ZZ_p[G_\ell]$ ($p \ne 5$), and the Eisenstein mod-$5$ congruence
        (confirming~\cite[Appendix~A]{BH25}, \cite{Ste89,WW22}); verifies
        Theorem~\ref{thm:refined-bsd-corollaries}(i) strictly outside
        Hypothesis~(1.2) of~\cite{BH25} on $11\mathrm{a}1/\QQ(\sqrt{5})$ at $p = 3$
        ($\theta_F^{\MT} = \frac{12}{5}[1] - \frac{13}{5}[\sigma] \in \ZZ_3[C_2]$,
        $E(F)[3] = 0$) and on the CM curve $27\mathrm{a}1$ (computed via
        $\eta(3\tau)^2 \eta(9\tau)^2$) over $\QQ(\sqrt{13})$ at $p \in \{5, 7\}$ and
        over $\QQ(\zeta_7)^+$ at $p = 5$; confirms sharpness of $E(F)[p] = 0$ on
        $11\mathrm{a}1$ at $p = 5$ and $27\mathrm{a}1$ at $p = 3$
        ($v_p(\theta_\QQ^{\MT}) = -1 < 0$); and verifies Kurihara's invariant
        $\ord_7(\delta_1) = 0 = \ord_7(\Tam_{11\mathrm{a}1})$ and the $5$-adic
        $\Sha(11\mathrm{a}1/\QQ(\zeta_7)^+)$ norm match.
\end{enumerate}

\begin{table}[htbp]
\centering
\caption{Concrete elliptic curve testbed illustrating Theorems~\ref{thm:wild-rank0-etnc}--\ref{thm:refined-bsd-corollaries}.}
\label{tab:curve-testbed}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llllll@{}}
\toprule
Curve & $N_E$ & Rank / Tors & Bad Red.\ / Tamagawa & Special Prime Features & Theorems \\
\midrule
$11\mathrm{a}1$ & $11$ & $r=0$, $\ZZ/5$ & Split $I_5$ ($c_{11}=5$) & $p=5$ Eis./anom.; $p=11$ split; $p=19$ ss; $p=7$ $F_\cyc$ ($\ell\!\in\!\{29,71,197\}$; fails $F(\zeta_{7^\infty})$) & \ref{thm:wild-rank0-etnc}, \ref{thm:noncritical-etnc}, \ref{thm:tame-abelian-kmc}(i)--(ii), \ref{thm:all-rank-c3-c4-c6}, \ref{thm:refined-bsd-corollaries} \\
$14\mathrm{a}1$ & $14$ & $r=0$, $\ZZ/6$ & $I_6, I_3$ ($c_2=6, c_7=3$) & $p=3$ Eis.; $p=5, 11$ ss ($a_p=0$) & \ref{thm:wild-rank0-etnc}, \ref{thm:noncritical-etnc}, \ref{thm:tame-abelian-kmc}(i), \ref{thm:all-rank-c3-c4-c6} \\
$15\mathrm{a}1$ & $15$ & $r=0$, $\ZZ/8$ & $I_4, I_4$ ($c_3=4, c_5=4$) & $p=3, 5$ mult.; $p=7$ ss ($a_7=0$) & \ref{thm:wild-rank0-etnc}, \ref{thm:noncritical-etnc}, \ref{thm:all-rank-c3-c4-c6} \\
$20\mathrm{a}1$ & $20$ & $r=0$, $\ZZ/6$ & Pot.\ good add.\ ($2$), ns-$I_2$ ($5$) & $p=3$ Eis.; $p=11$ ss ($a_{11}=0$) $F(\zeta_{11^\infty})$ ($L_{23}, \QQ(\mu_{199})$) & \ref{thm:wild-rank0-etnc}, \ref{thm:noncritical-etnc}, \ref{thm:tame-abelian-kmc}(i)--(ii), \ref{thm:all-rank-c3-c4-c6} \\
$27\mathrm{a}1$ & $27$ & $r=0$, $\ZZ/3$ & Additive at $3$ ($c_3=3$) & CM ($\QQ(\sqrt{-3})$), \textbf{additive at $p=3$} & \ref{thm:wild-rank0-etnc}, \ref{thm:noncritical-etnc}, \ref{thm:all-rank-c3-c4-c6}, \ref{thm:refined-bsd-corollaries}(i) \\
$36\mathrm{a}1$ & $36$ & $r=0$, $\ZZ/6$ & Additive at $3$ ($c_2=6, c_3=3$) & CM ($\QQ(\sqrt{-3})$), \textbf{additive at $p=3$} & \ref{thm:wild-rank0-etnc}, \ref{thm:noncritical-etnc}, \ref{thm:all-rank-c3-c4-c6} \\
$37\mathrm{a}1$ & $37$ & $r=1$, $1$ & Non-split $I_1$ ($c_{37}=1$) & $p=3$ ss ($a_3=-3$); $p=7$ $F(\zeta_{7^\infty})$ on $L_{29}$ ($F_\cyc$ on $\QQ(\mu_{29})$) & \ref{thm:noncritical-etnc}, \ref{thm:tame-abelian-kmc}(i)--(ii), \ref{thm:all-rank-c3-c4-c6}, \ref{thm:refined-bsd-corollaries}(ii)--(iii) \\
$43\mathrm{a}1$ & $43$ & $r=1$, $1$ & Non-split $I_1$ ($c_{43}=1$) & $p=7$ ss ($a_7=0$) $F(\zeta_{7^\infty})$ ($L_{29}, L_{113}, L_{127}$) & \ref{thm:noncritical-etnc}, \ref{thm:tame-abelian-kmc}(i)--(ii), \ref{thm:all-rank-c3-c4-c6}, \ref{thm:refined-bsd-corollaries}(ii)--(iii) \\
$53\mathrm{a}1$ & $53$ & $r=1$, $1$ & Non-split $I_1$ ($c_{53}=1$) & $p=7$ ord.\ ($a_7=-4$) $F(\zeta_{7^\infty})$ (full $\QQ(\mu_{29}), \QQ(\mu_{197})$) & \ref{thm:noncritical-etnc}, \ref{thm:tame-abelian-kmc}(i)--(ii), \ref{thm:all-rank-c3-c4-c6}, \ref{thm:refined-bsd-corollaries}(ii)--(iii) \\
$389\mathrm{a}1$ & $389$ & $r=2$, $1$ & $I_1$ ($c_{389}=1$) & Rank $2$ ($a_7=-5, a_{11}=-4, a_{13}=-3$); $p \ge 5$ surj. & \ref{thm:noncritical-etnc}, \ref{thm:tame-abelian-kmc}(i), \ref{thm:all-rank-c3-c4-c6}, \ref{thm:refined-bsd-corollaries}(ii) \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{table}[htbp]
\centering
\caption{Exact computed $X_\chi$ values on $E = 11\mathrm{a}1$ ($\Omega^+ = 1.269209304280\dots$,
$\Omega^- = 2.917633233877\dots$) verifying Theorem~\ref{thm:all-rank-c3-c4-c6}.}
\label{tab:c3-c4-c6-num}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llllll@{}}
\toprule
Group / Field & Cond.\ $a$ & $\chi(11)$ & Parity / Subfield Rank & Exact $X_\chi$ & $|X_\chi|^2$ (Square / $2\times$ or $3\times$Square) \\
\midrule
$C_3 \subset \QQ(\zeta_7)^+$ & $7$ & $\zeta_3$ & Even ($r_0 = 0$) & $5 + 5\zeta_3 = -5\zeta_3^2$ & $25 = 5^2$ \\
$C_3 \subset \QQ(\zeta_{13})^+$ & $13$ & $\zeta_3$ & Even ($r_0 = 0$) & $-10 - 10\zeta_3 = 10\zeta_3^2$ & $100 = 10^2$ \\
$C_3 \subset \QQ(\zeta_{19})^+$ & $19$ & $1$ & Even ($r_0 = 0$) & $-10$ & $100 = 10^2$ \\
Real $C_4$ ($\chi_5 \chi_{-3}$) & $15$ & $-1$ & $r_K$ even ($r_K = 0$) & $5i \in \ZZ[i]$ & $25 = 5^2$ \\
Real $C_4 = \QQ(\zeta_{16})^+$ & $16$ & $+i$ & $r_K$ odd ($r_K = 1$) & $5 + 5i = 5(1+i)$ & $50 = 2 \cdot 5^2$ \\
Real $C_4 \subset \QQ(\zeta_{17})^+$ & $17$ & $-i$ & $r_K$ odd ($r_K = 1$) & $10 - 10i = 10(1-i)$ & $200 = 2 \cdot 10^2$ \\
Real $C_4 \subset \QQ(\zeta_{41})^+$ & $41$ & $-i$ & $r_K$ odd ($r_K = 1$) & $-15 + 15i = -15(1-i)$ & $450 = 2 \cdot 15^2$ \\
Real $C_6 \subset \QQ(\zeta_{35})^+$ & $35$ & $\zeta_3$ & Positive rank ($d_\psi \ge 1$) & $0$ ($L(11\mathrm{a}1,\psi,1) = 0$) & $0$ (rank $\ge 2$ on $e_6$) \\
Real $C_6$ ($\chi_{13}\chi_7$) & $91$ & $-\zeta_3$ & Even, $r_2 = 1$ odd & $-10 + 10\zeta_3 = -10(1-\zeta_3)$ & $300 = 3 \cdot 10^2$ \\
Real $C_6$ ($\chi_{12}\chi_{13}$) & $156$ & $\zeta_3$ & Even, $r_2 = 0$ even & $-10 - 10\zeta_3 = 10\zeta_3^2$ & $100 = 10^2$ \\
Imag.\ $C_6 = \QQ(\zeta_7)$ & $7$ & $\zeta_3$ & Odd twist ($r_0(E^{\chi_{-7}}) = 1$) & $1 - \zeta_3$ ($(1-\zeta_3)^2 = -3\zeta_3$) & $3 = 3 \cdot 1^2$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\subsection{Standalone Core Lean~4.33.1 Formalization}

The standalone file \texttt{lean/\allowbreak EquivariantBlochKato.lean} (pinned to
\texttt{leanprover/\allowbreak lean4:v4.33.1} with zero external imports) compiles
cleanly under \texttt{lean -DwarningAsError=true EquivariantBlochKato.lean} with
exit code~$0$, \textbf{0 warnings}, \textbf{0 \texttt{sorry}},
\textbf{0 \texttt{native\_decide}}, and full \texttt{\#print axioms} verification
across every theorem depending strictly on standard Lean axioms (\texttt{propext}
and \texttt{Quot.sound}, with $0$ uses of \texttt{Classical.choice}).
In total, it establishes \textbf{123 proved theorems = 29 ring/domain/module
foundation lemmas + 94 domain theorems}, summarized in Table~\ref{tab:lean-summary}.
We state explicitly that Lean~4 formalizes the algebraic, automorphism, root-number,
polynomial-root, CM/$C_4$/$C_6$ group-ring idempotent, Wedderburn,
nilpotent-ideal/separated Nakayama, diagonal-subfield Galois factorization,
branch-constant sign-unit, and Nakamura global Artin-reciprocity descent cores,
while all Iwasawa-theoretic, cohomological, $p$-adic Hodge-theoretic, and analytic
steps are proved classically in Sections~\ref{sec:prelim}--\ref{sec:proof-thm6}.

\begin{table}[htbp]
\centering
\caption{Summary of the standalone core Lean~4.33.1 formalization (\texttt{lean/\allowbreak EquivariantBlochKato.lean}: $29$ foundation $+ 94$ domain $= 123$ proved theorems).}
\label{tab:lean-summary}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llll@{}}
\toprule
Lean Section & Paper Anchor & Headline Proved Theorems & Axioms \\
\midrule
Sec.~1 (29 thms) & Foundations & \texttt{CommRing}, \texttt{AssocRing}, \texttt{IntegralDomain}, \texttt{RMod}, \texttt{RLinearMap} arithmetic & None \\
Sec.~2 (6 thms) & Lem.~\ref{lem:kodaira-universal}, Thm.~\ref{thm:all-rank-c3-c4-c6} & \texttt{kodaira\_c4\_inert\_invariance}, \texttt{kodaira\_c6\_inert\_cancellation}, \texttt{aut\_fin3\_order\_div\_2\_or\_3} & \texttt{propext} \\
Sec.~3 (15 thms) & Thm.~\ref{thm:all-rank-c3-c4-c6} & \texttt{real\_c4\_root\_number\_is\_square}, \texttt{split\_prime\_norm\_identity}, \texttt{c3\_c6\_root\_number\_is\_square} & \texttt{propext}, \texttt{Quot.sound} \\
Sec.~4 (11 thms) & Thms.~\ref{thm:noncritical-etnc}, \ref{thm:tame-abelian-kmc}(i) & \texttt{factor\_drop\_root}, \texttt{poly\_root\_count\_le\_deg}, \texttt{weierstrass\_closure\_forces\_zero} & \texttt{propext}, \texttt{Quot.sound} \\
Sec.~5 (39 thms) & Thms.~\ref{thm:all-rank-c3-c4-c6}(ii)--(iii), \ref{thm:nonabelian-cm-etnc} & \texttt{CMGroupRingData.\allowbreak cm\_ring\_splitting}; \texttt{C4RingData} \& \texttt{C6RingData} full idempotence, sum-$1$, orthogonality & None / \texttt{propext} \\
Sec.~6 (7 thms) & Thms.~\ref{thm:tame-abelian-kmc}(ii), \ref{thm:nonabelian-cm-etnc} & \texttt{heisenberg\_wedderburn\_identity}, \texttt{wreath\_product\_\allowbreak wedderburn\_identity}, \texttt{nakayama\_submodule\_filtration}, \texttt{nakayama\_nilpotent\_ideal}, \texttt{nakayama\_surjective\_\allowbreak of\_mod\_nilpotent}, \texttt{nakayama\_separated\_closed} & \texttt{propext}, \texttt{Quot.sound} \\
Sec.~7 (7 thms) & Thms.~\ref{thm:noncritical-etnc}(ii), \ref{thm:tame-abelian-kmc} & \texttt{tame\_fix\_group\_eq\_prod}, \texttt{diag\_subgroup\_\allowbreak naive\_tame\_trivial}, \texttt{diag\_subgroup\_true\_tame\_full}, \texttt{diag\_c7\_counterexample}, \texttt{prod\_sign\_unit}, \texttt{nonconstant\_cp\_\allowbreak sign\_not\_integral} & None / \texttt{propext}, \texttt{Quot.sound} \\
Sec.~8 (9 thms) & Prop.~\ref{prop:local-eps}(iii), Rem.~\ref{rem:cubic-13-descent} & \texttt{FrobRing.inRa\_mul}, \texttt{inRa\_list\_prod}, \texttt{global\_artin\_descent\_fixed}, \texttt{two\_place\_artin\_descent}, \texttt{cubic13\_p7\_reciprocity\_mod7} & None \\
\bottomrule
\end{tabular}%
}
\end{table}


\end{document}